\documentclass[11pt]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[letterpaper,margin=1.13in,headheight=14pt]{geometry}
\usepackage{lmodern,xcolor}
\usepackage[expansion=false]{microtype}
\definecolor{ink}{HTML}{154B62}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Johnny Paglino},pdftitle={No nilpotent Lie algebra of dimension eight to eleven is rigid among nilpotent Lie algebras},pdfsubject={Varieties of nilpotent Lie algebras}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\g}{\mathfrak g}
\newcommand{\m}{\mathfrak m}
\DeclareMathOperator{\Der}{Der}
\DeclareMathOperator{\ad}{ad}

\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\rank}{rank}
\newcommand{\ga}{\gamma}

\title[Nilpotent Lie algebras of dimension eight to eleven]{No nilpotent Lie algebra of dimension eight to eleven is rigid among nilpotent Lie algebras}
\author{Johnny Paglino}
\urladdr{https://github.com/paglijoh-code}
\date{3 January 2027}
\begin{document}
\begin{abstract}
Vergne asked in 1970 whether the variety of nilpotent Lie algebra laws on $\C^n$ can contain an open orbit of $\GL_n(\C)$ for large $n$.
We show that it contains none for $n=8,9,10,11$. We do not classify the algebras. We divide them by the dimensions of the quotients of the lower central series.
For each sequence of dimensions we compare the number of free structure constants with the number of Jacobi equations and with the dimension of the algebra of derivations.
A single count of this kind excludes $49$ of the $387$ sequences that are not covered by an earlier theorem. Some of the others belong to no Lie algebra. The rest need more information on the brackets or an explicit deformation.
Several steps are computations with exact arithmetic. The largest one treats the algebras of class five.
\end{abstract}
\maketitle

\section{Introduction}

Let $N_n$ be the variety of nilpotent Lie algebra laws on $\C^n$. The group $\GL_n(\C)$ acts on it by change of basis, and the orbits are the isomorphism classes.
A nilpotent Lie algebra with an open orbit cannot be deformed into another nilpotent Lie algebra. In dimension at most six there are finitely many isomorphism classes,
so open orbits exist. Vergne \cite[p.~83]{Ve} asked whether $N_n$ can contain an open orbit for large $n$. We always use the reduced structure of $N_n$: an orbit is open if it
contains all laws in a neighborhood of each of its points.

\begin{theorem}\label{thm:main}
Let $n\in\{8,9,10,11\}$. Then no orbit of $\GL_n(\C)$ is open in $N_n$.
\end{theorem}

\emph{What was known.} In dimension eight the statement was made in 1996 by Ancochea-Berm\'udez, G\'omez-Mart\'in, Valeiras and Goze \cite{AGVG}, as a consequence of a list of the irreducible components of $N_8$. One family in that list is not a
component \cite{Pc}. We give a proof that uses no list.

Two other publications say that $N_8$ contains a rigid law. The abstract of \cite{AG} announces one rigid filiform law. The survey \cite{AC} prints a filiform law and calls it rigid.
The law in \cite{AC} is not rigid. In the later list \cite{AGVG} the same law has a parameter $\alpha$, and \cite{AC} prints the case $\alpha=0$. If we replace $[X_1,X_7]=X_6$ in this law by $[X_1,X_7]=X_6+tX_3$, we obtain a nilpotent Lie algebra for
every $t$, and the direction of this line is not tangent to the orbit. We have seen only the abstract of \cite{AG}.

A filiform algebra is one of the largest possible class $n-1$. For these algebras the theorem was known in dimensions nine to eleven. Ancochea-Berm\'udez and G\'omez-Mart\'in announce it for dimension nine in the abstract of \cite{AGo}; see also \cite[II.3]{HAG}.
Tirao and Vera \cite{TV} prove it in dimensions nine to eleven. We know of no earlier proof for all nilpotent Lie algebras of dimension nine, ten or eleven.
The theorem says nothing about $n\ge12$.

\emph{The proof.} Let $\ga_1\g=\g$ and $\ga_{i+1}\g=[\g,\ga_i\g]$. The \emph{type} of $\g$ is the sequence $w_i=\dim\ga_i\g/\ga_{i+1}\g$.
If the derived ideal is abelian, we use the following theorem. It covers all algebras of class at most three.

\begin{theorem}[{\cite{Pa}}]\label{thm:metabelian}
Let $n\ge7$, and let $\g$ be a complex nilpotent Lie algebra of dimension $n$ whose derived ideal is abelian. Then the $\GL_n(\C)$-orbit of $\g$ is not open in $N_n$.
\end{theorem}

For the other types we use three tools, which are described in Section~\ref{sec:tools}. The first one is a count. The laws whose brackets respect a given filtration form an algebraic set, and the number of
equations bounds its dimension from below. An open orbit bounds the same dimension from above by means of $\dim\Der\g$. The second tool compares the ranks of two matrices for a family of laws with
parameters. The third one is an explicit line of laws that leaves the orbit. We use two lower bounds for $\dim\Der\g$, which come from \cite{Pb}.

Section~\ref{sec:types} divides the algebras by their type. Sections~\ref{sec:four} to~\ref{sec:seven} treat the types that are left after the first count, and Section~\ref{sec:final} puts the results together.

\emph{The use of computers.} The proof depends on six programs, which are in the folder \href{https://github.com/paglijoh-code/gap-algebras-three-forms/tree/main/papers/small-dims/ancillary}{\texttt{papers/small-dims/ancillary}} of the public repository \texttt{gap-algebras-three-forms}. They list the types, solve systems of Jacobi equations, and compute ranks of matrices. They use exact arithmetic. Random numbers occur only in the choice of points where one suitable point is enough for the proof. For class four and for the algebras of large class the programs repeat or complete short calculations.
In classes five to eight the systems are too large for a calculation by hand. In class five, for example, the program divides the laws into more than three thousand pieces.

\section{Three tools}\label{sec:tools}

All Lie algebras are complex and of finite dimension. We write $e(\g)=\dim\Der\g-\dim\g$ and $r=\dim\g/[\g,\g]$. A law $\mu$ on $\C^n$ is a bilinear alternating map that satisfies the Jacobi identity. The dimension of an algebraic set at a point is the largest dimension of a component through it.

\subsection{Derivations}
\begin{proposition}[{\cite{Pb}}]\label{prop:der}
Let $\g$ be a nilpotent Lie algebra of dimension $n$ with $2\le n\le13$. Then $e(\g)\ge2$ and $e(\g)\ge r-1$.
\end{proposition}
\begin{proof}
By \cite[Theorem~1.1]{Pb} we have $e(\g)\ge1$ for every $n\ge2$. By \cite[Theorem~1.2]{Pb}, $e(\g)=1$ implies $n\ge14$. So $e(\g)\ge2$.

The second bound holds for every nonzero nilpotent $\g$. It is contained in Section~6 of \cite{Pb}, and we repeat the argument. Let $K=[\g,\g]$, let $C$ be the centralizer of $K$, and let $x_1,\dots,x_r$ be lifts of a basis of $\g/K$. The operators $t_i=\ad(x_i)$ act on $C$. They commute there because $[x_i,x_j]\in K$, they are nilpotent, and their common kernel is the center $Z$ of $\g$. A tuple $(b_1,\dots,b_r)\in C^r$ with $t_ib_j=t_jb_i$ for all $i,j$ defines a derivation that kills $K$ and maps $x_i$ to $b_i$. These tuples are the one-cocycles of the Koszul complex of the operators $t_i$ on $C$. If $h$ is the dimension of the first cohomology, they form a space of dimension $h+\dim C-\dim Z$. The restrictions of the inner derivations to $K$ form a space of dimension $n-\dim C$. Hence $e(\g)\ge h-\dim Z$.

Let $C^*$ be the dual space of $C$, as a module over the local ring of $\C[t_1,\dots,t_r]$ at the origin. By duality $\dim Z$ and $h$ are the numbers of generators and of relations in a minimal presentation of $C^*$. Since $C^*$ is nonzero and has finite length, the ideal of maximal minors of the presentation matrix has height $r$. By the theorem of Eagon and Northcott \cite{EN} this height is at most $h-\dim Z+1$. So $e(\g)\ge r-1$.
\end{proof}

\subsection{The count}
For a subset $Y\subseteq N_n$ and $\mu\in Y$ put $T_Y(\mu)=\{h\in\GL_n(\C):h\cdot\mu\in Y\}$.

\begin{lemma}\label{lem:orbit}
Let $Y\subseteq N_n$ be locally closed and $\mu\in Y$. If the orbit of $\mu$ is open in $N_n$, then
\[ \dim_\mu Y+\dim\Der\mu\le\dim T_Y(\mu). \]
\end{lemma}
\begin{proof}
Let $O$ be the orbit. Then $Y\cap O$ is open in $Y$ and contains $\mu$, so $\dim(Y\cap O)\ge\dim_\mu Y$. The map $T_Y(\mu)\to Y\cap O$, $h\mapsto h\cdot\mu$, is surjective. Its fibers are cosets of the automorphism
group of $\mu$, which has dimension $\dim\Der\mu$.
\end{proof}

We combine this with the height theorem: a set defined by $k$ regular equations in a variety all of whose components have dimension at least $N$, for example in an open subset of an affine space of dimension $N$, has dimension at least $N-k$ at each of its points.

Let $w=(w_1,\dots,w_c)$ be the type of an algebra of dimension $n$. Let $F_1\supset F_2\supset\dots\supset F_c\supset F_{c+1}=0$ be subspaces of $\C^n=F_1$ with $\dim F_i/F_{i+1}=w_i$, and put $F_i=0$ for $i>c$. For $k\ge1$ let $C^k$ be the space of
alternating $k$-linear maps $\varphi$ on $\C^n$ with values in $\C^n$ such that $\varphi(F_{i_1},\dots,F_{i_k})\subseteq F_{i_1+\dots+i_k}$ for all indices. Let $Y_w$ be the set of laws in $C^2$. Every law of type $w$ is isomorphic to one in $Y_w$. All laws in $Y_w$ are nilpotent. For $\mu\in Y_w$ let
\[ d^k_\mu\colon C^k\to C^{k+1} \]
be the restriction of the differential of the cochain complex of $\mu$ with values in the adjoint module. It is defined since $\mu\in C^2$.

\begin{lemma}\label{lem:count}
Let $\mu\in Y_w$ have type $w$ and an open orbit in $N_n$. Then
\begin{equation}\label{eq:count}
 \dim C^2-\dim C^3+\rank d^3_\mu+\dim\Der\mu\le\dim C^1 .
\end{equation}
\end{lemma}
\begin{proof}
We show that $T_{Y_w}(\mu)$ has dimension $\dim C^1$. Let $h\cdot\mu\in Y_w$, and put $F'_i=h^{-1}F_i$. Then $\mu(F'_i,F'_j)\subseteq F'_{i+j}$, so $\ga_i\subseteq F'_i$ by induction on $i$, where $\ga_i$ is the lower central series of $\mu$. Both spaces have dimension $w_i+\dots+w_c$. Hence $F'_i=\ga_i$. The same argument with
$h=1$ gives $F_i=\ga_i$. So $T_{Y_w}(\mu)$ is the group of all $h$ that preserve every $F_i$. This is an open subset of $C^1$.

It remains to bound $\dim_\mu Y_w$. For $\nu\in C^2$ let $J(\nu)(x,y,z)=\nu(\nu(x,y),z)+\nu(\nu(y,z),x)+\nu(\nu(z,x),y)$. This is an element of $C^3$, and $Y_w$ is its zero set. For $\nu\in C^2$ define $d^3_\nu$ by the same formula as for a law. The Bianchi identity
says that $d^3_\nu J(\nu)=0$ for every $\nu\in C^2$. Let $\rho=\rank d^3_\mu$, and choose a linear map $q\colon C^3\to\C^{\dim C^3-\rho}$ that is injective on $\ker d^3_\mu$. Then $(d^3_\nu,q)$ is injective on $C^3$ for $\nu=\mu$, hence for all $\nu$ in a neighborhood of $\mu$. There
$J(\nu)=0$ is equivalent to $q(J(\nu))=0$. These are $\dim C^3-\rho$ equations, so $\dim_\mu Y_w\ge\dim C^2-\dim C^3+\rho$. Now use Lemma~\ref{lem:orbit}.
\end{proof}

The dimensions in \eqref{eq:count} depend only on the type. Let $f_j=w_j+\dots+w_c$, and let $V=\bigoplus V_i$ be a graded vector space with $\dim V_i=w_i$. Then $\dim C^k=\sum_j\dim(\Lambda^kV)_j\,f_j$. With Proposition~\ref{prop:der} we get a test that needs nothing but the type.

\begin{proposition}\label{prop:test}
Let $w$ be a type with $n=\sum w_i\le13$, and put
\[ S(w)=\sum_{j=1}^c\bigl(\dim(\Lambda^2V)_j-\dim(\Lambda^3V)_j-w_j\bigr)f_j+n+\max(2,w_1-1). \]
If $S(w)>0$, then no law of type $w$ has an open orbit in $N_n$.
\end{proposition}

\begin{example}
Let $w=(3,2,3,1)$, so $n=9$ and $(f_1,f_2,f_3,f_4)=(9,6,4,1)$. The dimensions of $(\Lambda^2V)_j$ for $j=2,3,4$ are $3$, $6$ and $10$, and those of $(\Lambda^3V)_j$ are $0$, $1$ and $6$.
Hence $S(w)=-27+(3-2)6+(6-1-3)4+(10-6-1)1+9+2=1$, and no law of this type has an open orbit.
\end{example}

\subsection{Families with parameters}
\begin{lemma}\label{lem:rank}
Let $U$ be an irreducible smooth variety and $\varphi\colon U\to N_n$ a morphism whose image meets the orbit of every law of type $w$. For $u\in U$ let $A(u)\subseteq B(u)$ be the subspaces $\mathfrak{gl}_n\cdot\varphi(u)$ and $\mathfrak{gl}_n\cdot\varphi(u)+d\varphi_u(T_uU)$ of the space of bilinear maps.
If $\dim A(u)<\dim B(u)$ for all $u$ in a nonempty open subset of $U$, then no law of type $w$ has an open orbit in $N_n$.
\end{lemma}
\begin{proof}
Let a law of type $w$ have an open orbit $O$. Then $\varphi^{-1}(O)$ is open and not empty, so it meets the given open set in a nonempty open set $U'$. Since $\varphi(U')\subseteq O$, we have $d\varphi_u(T_uU)\subseteq T_{\varphi(u)}O=A(u)$ for $u\in U'$. So $A(u)=B(u)$, a contradiction.
\end{proof}

In the applications the hypothesis is checked at one point. Let $a$ be an upper bound for $\dim A(u)$ on $U$, for example the rank over the function field. If $\dim B(u_0)>a$ for one $u_0$, then $\dim B(u)>a\ge\dim A(u)$ on an open set.
It is enough that every law of type $w$ \emph{with an open orbit} is isomorphic to a law in $\varphi(U)$.

\subsection{Explicit deformations}
\begin{lemma}\label{lem:edit}
Let $\mu_t$, $t\in\C$, be a polynomial family of nilpotent laws. If $\mu_t$ is not isomorphic to $\mu_0$ for all small $t\ne0$, then the orbit of $\mu_0$ is not open in $N_n$.
\end{lemma}
\begin{proof}
If the orbit is open, it contains $\mu_t$ for all small $t$.
\end{proof}
We usually see that $\mu_t$ is not isomorphic to $\mu_0$ from the dimension of some $\ga_i$ or of the center.
\section{Division into types}\label{sec:types}

Let $w=(w_1,\dots,w_c)$ be the type of a nilpotent Lie algebra $\g$ of dimension $n\ge2$ and class $c$, and let $r=w_1$. Then $\g$ has $r$ generators, so $r\ge2$, and
\begin{equation}\label{eq:bounds}
 w_i\le \ell_r(i),\qquad w_{i+1}\le r\,w_i ,
\end{equation}
where $\ell_r(i)$ is the dimension of the component of degree $i$ of the free Lie algebra on $r$ generators. Indeed the graded Lie algebra $\bigoplus\ga_i/\ga_{i+1}$ is generated by its component of degree one. In particular $w_2\le r(r-1)/2$. We write types without commas and use exponents, so $(3,1^5)=311111$.

\begin{lemma}\label{lem:abelian}
If $c\le3$, or if $c=4$ and $w_2=1$, then the derived ideal is abelian.
\end{lemma}
\begin{proof}
We have $[\ga_2,\ga_2]\subseteq\ga_4$. This is zero if $c\le3$. Let $c=4$ and $w_2=1$. Then $\ga_2=\C u+\ga_3$, so $[\ga_2,\ga_2]=[u,\ga_3]+[\ga_3,\ga_3]\subseteq\ga_5=0$.
\end{proof}

Table~\ref{tab:types} counts the sequences that satisfy \eqref{eq:bounds}. Not all of them are types of Lie algebras. The third column refers to Lemma~\ref{lem:abelian}, and these types are covered by Theorem~\ref{thm:metabelian}. The fifth column is the number of the others with $S(w)>0$. By Proposition~\ref{prop:test} they contain no law with an open orbit.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$&sequences&abelian derived ideal&others&$S(w)>0$&left\\
\midrule
8&38&20&18&0&18\\
9&72&26&46&7&39\\
10&138&35&103&14&89\\
11&264&44&220&28&192\\
\bottomrule
\end{tabular}
\caption{The division into types.}\label{tab:types}
\end{table}

The types with $S(w)>0$ are
\begin{align*}
n=9:\quad&3231,\ 3321,\ 21222,\ 211221,\ 212121,\ 212211,\ 2111211;\\
n=10:\quad&3232,\ 3322,\ 3331,\ 4231,\ 4321,\ 31321,\ 32221,\ 32311,\ 211222,\ 212221,\\
&2111221,\ 2112211,\ 2121211,\ 2122111;\\
n=11:\quad&3233,\ 3242,\ 3323,\ 3332,\ 3341,\ 4232,\ 4241,\ 4331,\ 4421,\ 31232,\ 31322,\ 31331,\\
&32231,\ 32321,\ 32411,\ 33311,\ 211232,\ 212222,\ 212231,\ 212321,\ 2111222,\\
&2112212,\ 2112221,\ 2112311,\ 2121221,\ 2122121,\ 2122211,\ 2123111.
\end{align*}
The program \texttt{division.py} lists all sequences and computes $S(w)$ in two ways.
\section{Class four}\label{sec:four}

In this section the class is four and the type is $w=(r,b,c,d)$ with $b\ge2$. Then $r\ge3$ by \eqref{eq:bounds}. We put $L=\binom r2$. We treat the types that are left by Proposition~\ref{prop:test} for $8\le n\le11$. By Theorem~\ref{thm:metabelian} we may assume that the derived ideal is not abelian. This removes many cases. Subsections \ref{ssec:layers} to \ref{ssec:5321} treat third width $c\ge2$. Subsection~\ref{ssec:cone} treats $c=1$.

\subsection{Layers}\label{ssec:layers}
Let $F_1\supset F_2\supset F_3\supset F_4$ be the fixed filtration of Section~\ref{sec:tools}. Choose subspaces $V,W,X,Y$ of dimensions $r,b,c,d$ with $F_4=Y$, $F_3=X\oplus Y$, $F_2=W\oplus F_3$ and $\C^n=V\oplus F_2$. An element of $C^2$ is given by bilinear maps
\begin{gather*}
 B\colon\Lambda^2V\to W,\quad P\colon\Lambda^2V\to X,\quad Q\colon\Lambda^2V\to Y,\\
 F\colon V\otimes W\to X,\quad U\colon V\otimes W\to Y,\quad G\colon V\otimes X\to Y,\quad R\colon\Lambda^2W\to Y,
\end{gather*}
namely $[v,v']=(B+P+Q)(v,v')$, $[v,\omega]=(F+U)(v,\omega)$, $[v,\zeta]=G(v,\zeta)$ and $[\omega,\omega']=R(\omega,\omega')$ for $v,v'\in V$, $\omega,\omega'\in W$, $\zeta\in X$. Let $\operatorname{cyc}$ denote the sum over the cyclic permutations of $v,v',v''$. The Jacobi identity is equivalent to
\begin{align}
 &\operatorname{cyc}F(v,B(v',v''))=0,\label{eq:J1}\\
 &G(v,F(v',\omega))-G(v',F(v,\omega))=R(B(v,v'),\omega),\label{eq:J2}\\
 &\operatorname{cyc}\bigl(U(v,B(v',v''))+G(v,P(v',v''))\bigr)=0.\label{eq:J3}
\end{align}
We call $(B,F,G,R)$ the \emph{graded data} of the law. If a law in $Y_w$ has type $w$, then $F_i=\ga_i$, as we saw in the proof of Lemma~\ref{lem:count}. Hence $B$, $F$ and $G$ are onto.

The derived ideal is $F_2=W\oplus X\oplus Y$, and $[F_2,F_2]=R(W,W)$. If $R=0$, the derived ideal is abelian, and Theorem~\ref{thm:metabelian} applies. So from now on $\mu$ is a law in $Y_w$ of type $w$ with $R\ne0$. Let $E=\{e\in V:B(e,V)=0\}$, $p=\dim E$ and $a=r-p$. Since $B$ is onto and factors through $\Lambda^2(V/E)$, we have $\binom a2\ge b$, so $a\ge3$. Equation \eqref{eq:J1} with $v=e\in E$ gives $F(e,B(v',v''))=0$. So $F(E,W)=0$. Then \eqref{eq:J2} with $v=e$ gives $G(e,F(v',\omega))=0$, so $G(E,X)=0$. Let $s\ge1$ be the rank of the map $X\to\operatorname{Hom}(V,Y)$ given by $G$, and let $X_0$ be its kernel, of dimension $c-s$. Let $K$ be the space of all pairs of linear maps $A\colon V/E\to X$, $H\colon W\to Y$ with
\begin{equation}\label{eq:K}
 H(B(v,v'))=G(v,Av')-G(v',Av)\qquad(v,v'\in V),
\end{equation}
and let $k=\dim K$. These are $d\binom a2$ linear equations, so $k\ge ac+bd-d\binom a2$.

\begin{lemma}\label{lem:fourder}
We have $\dim\Der\mu\ge rd+a+k+p(c-s)$.
\end{lemma}
\begin{proof}
Extend every map below by zero on the layers that are not mentioned. Every linear map $V\to Y$ is a derivation, since $Y$ is central. Let $(A,H)\in K$ and $D=A+H$. On $[v,v']$ the derivation rule is \eqref{eq:K}. On all other pairs both sides are zero. So $D$ is a derivation. Let $T$ be a complement of $E$ in $V$. A linear map $V\to X_0$ that vanishes on $T$ is a derivation, since $[X_0,V]=0$. The sum of these three spaces is direct, because $A$ vanishes on $E$. Its dimension is $rd+k+p(c-s)$, and its elements have no component $V\to W$. For $v\in T$ the map $\ad v$ has the component $B(v,\cdot)\colon V\to W$. It is zero only for $v=0$. This gives $a$ more dimensions.
\end{proof}

\begin{lemma}\label{lem:fourcount}
Let $\mathcal Z$ be a locally closed set of quadruples $(B,F,G,R)$ that satisfy \eqref{eq:J1} and \eqref{eq:J2}. Suppose that it contains the graded data of $\mu$ and has dimension at least $g$ there. Suppose further that $p$ is constant on $\mathcal Z$, and if $p\ge2$ that $s$ is constant on $\mathcal Z$. Put
\[ \Theta=\dim C^1-(c+d)L-rbd+d\tbinom a3+pd\tbinom a2+s\tbinom p2 . \]
If the orbit of $\mu$ is open in $N_n$, then $g+\dim\Der\mu\le\Theta$.
\end{lemma}
\begin{proof}
Let $\mathcal Y\subseteq Y_w$ be the set of laws with graded data in $\mathcal Z$. It is locally closed. It is the set of all $(z,P,Q,U)$ with $z\in\mathcal Z$ that satisfy \eqref{eq:J3}, and $(P,Q,U)$ varies in a space of dimension $cL+dL+rbd$. We count the equations \eqref{eq:J3} near $\mu$. The space $E=E_z$ depends regularly on $z$, since $p$ is constant. Fix a complement $T$ of $E$ in $V$, where $E$ belongs to $\mu$. It is a complement of $E_z$ for all $z$ near the graded data of $\mu$. We evaluate \eqref{eq:J3} on $V=T\oplus E_z$. Three vectors of $T$ give $d\binom a3$ equations. For $e\in E_z$ and $t,t'\in T$ the equation is
\[ U(e,B(t,t'))=G(t,P(e,t'))-G(t',P(e,t)). \]
These are $d\binom a2$ equations for each of the $p$ vectors of a basis of $E_z$. For $e,e'\in E_z$ and $t\in T$ we get $G(t,P(e,e'))=0$. These are $s$ equations for each pair $e,e'$ after the choice of a subsystem, since $s$ is constant if there is a pair. On three vectors of $E_z$ the equation is $0=0$.

By the height theorem
\[\dim_\mu\mathcal Y\ge g+(c+d)L+rbd-d\tbinom a3-pd\tbinom a2-s\tbinom p2.\]
We have $T_{\mathcal Y}(\mu)\subseteq T_{Y_w}(\mu)$, and the latter set has dimension $\dim C^1$ by the proof of Lemma~\ref{lem:count}. Now use Lemma~\ref{lem:orbit}.
\end{proof}

Here $\dim C^1=r^2+b^2+c^2+d^2+r(b+c+d)+b(c+d)+cd$. By Proposition~\ref{prop:der} we have $\dim\Der\mu\ge n+\max(2,r-1)$. To exclude $\mu$ we have to find a set $\mathcal Z$ with
\begin{equation}\label{eq:excess}
 g+\dim\Der\mu>\Theta .
\end{equation}

\begin{lemma}\label{lem:fourheight}
Let $\mathcal Z$ be the set of all solutions of \eqref{eq:J1} and \eqref{eq:J2} with the given values of $p$ and $s$. Its dimension at each point where $B$ and $F$ are onto is at least
\[ pa+b\tbinom a2+abc+acd-(c-s)(ad-s)+d\tbinom b2-c\tbinom a3-db\tbinom a2 . \]
If only $p$ is prescribed, we may omit the term $(c-s)(ad-s)$.
\end{lemma}
\begin{proof}
The subspace $E$ varies in a Grassmannian of dimension $pa$. For given $E$ the data are maps $B\in\Lambda^2(V/E)^*\otimes W$, $F\in(V/E)^*\otimes W^*\otimes X$, $R\in\Lambda^2W^*\otimes Y$ and a linear map $X\to\operatorname{Hom}(V/E,Y)$ of rank $s$. The matrices of size $c\times ad$ and rank $s$ form a smooth variety of dimension $acd-(c-s)(ad-s)$. Equation \eqref{eq:J1} is alternating on $V/E$ and gives $c\binom a3$ conditions. Equation \eqref{eq:J2} gives $db\binom a2$ conditions. Apply the height theorem.
\end{proof}

\begin{proposition}\label{prop:fourtable}
No law of type $3221$, $3222$, $3223$, $3241$ or $3251$ has an open orbit in $N_n$. The same is true for the laws of type $4221$, $4222$, $4223$, $4322$, $5221$, $5222$, $5231$, $5321$ with $a=3$, for those of type $5231$, $5321$ with $a=4$, and for those of type $6221$ with $a=3$ and $s=1$.
\end{proposition}
\begin{proof}
We may assume $R\ne0$. We use Lemma~\ref{lem:fourcount} with the set $\mathcal Z$ of Lemma~\ref{lem:fourheight}. If $p\le1$ we do not prescribe $s$, and we omit the term $p(c-s)$ of Lemma~\ref{lem:fourder}. If $p\ge2$ we consider every $s$ with $1\le s\le\min(c,ad)$. Table~\ref{tab:four} lists the lower bound $g$ of Lemma~\ref{lem:fourheight}, the larger one $\delta$ of the two lower bounds for $\dim\Der\mu$ from Lemma~\ref{lem:fourder} and Proposition~\ref{prop:der}, and $\Theta$. In every row $g+\delta>\Theta$. For $r=3$ we have $a=3$, so the types in the first sentence are covered completely.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}[t]{@{}rrrrrr@{}}
\toprule
type&$a$&$s$&$g$&$\delta$&$\Theta$\\
\midrule
3221&3&&17&11&27\\
3222&3&&18&13&29\\
3223&3&&19&15&33\\
3241&3&&33&17&45\\
3251&3&&41&20&57\\
4221&3&&20&12&31\\
4222&3&&21&15&32\\
4223&3&&22&18&35\\
4322&3&&28&17&37\\
5231&4&&29&17&40\\
5321&4&&31&15&45\\
\bottomrule
\end{tabular}\qquad
\begin{tabular}[t]{@{}rrrrrr@{}}
\toprule
type&$a$&$s$&$g$&$\delta$&$\Theta$\\
\midrule
5221&3&1&21&15&35\\
5221&3&2&23&14&36\\
5222&3&1&19&19&34\\
5222&3&2&24&17&35\\
5231&3&1&27&20&38\\
5231&3&2&30&18&39\\
5231&3&3&31&16&40\\
5321&3&1&29&16&43\\
5321&3&2&31&15&44\\
6221&3&1&24&17&39\\
\bottomrule
\end{tabular}
\caption{The count with a radical of dimension $r-a$. An empty entry means that $s$ is not prescribed.}\label{tab:four}
\end{table}

The program \texttt{four.py} recomputes the numbers of the table from the formulas and checks the inequalities \eqref{eq:excess}, also the final ones for the types $4322$ and $5321$. It also checks that the cases cover the list of \texttt{division.py}. The remaining cases are type $3224$, the types with $b=c=2$ and $a\ge4$, type $6221$ with $a=3$ and $s=2$, type $5231$ with $a=5$, type $4322$ with $a=4$, and type $5321$ with $a=5$.

\begin{lemma}\label{lem:3224}
There is no nilpotent Lie algebra of type $(3,2,2,d)$ with $d\ge4$.
\end{lemma}
\begin{proof}
Let $w_1,w_2$ be a basis of $W$ and $B=B_1w_1+B_2w_2$. Two independent alternating forms on a space of dimension three have a common factor. So there are a basis $e_0,e_1,e_2$ of $V$ and a choice of $w_1,w_2$ with $B(e_0,e_i)=w_i$ and $B(e_1,e_2)=0$. Put $q_j=F(e_0,w_j)$ and $S_{ij}=F(e_i,w_j)$ for $i,j\in\{1,2\}$. Then \eqref{eq:J1} says $S_{12}=S_{21}$. For a linear form $\lambda$ on $Y$ put $g_i=\lambda G(e_i,\cdot)\in X^*$ and $\rho=\lambda R(w_1,w_2)$. Since $G$ is onto, the map $\lambda\mapsto(g_0,g_1,g_2,\rho)$ is injective. Equation \eqref{eq:J2} for the pair $e_1,e_2$ reads
\begin{equation}\label{eq:cub}
 g_1(S_{2j})=g_2(S_{1j})\qquad(j=1,2).
\end{equation}
For the pair $e_0,e_i$ it reads $g_0(S_{ij})-g_i(q_j)=\rho_{ij}$ with $\rho_{12}=-\rho_{21}=\rho$ and $\rho_{11}=\rho_{22}=0$. So $\rho$ is determined by the $g_i$, and
\begin{equation}\label{eq:symq}
 2g_0(S_{ij})=g_i(q_j)+g_j(q_i)\qquad(1\le i\le j\le2).
\end{equation}
Hence $d$ is at most the dimension of the space $\Sigma$ of all $(g_0,g_1,g_2)\in(X^*)^3$ with \eqref{eq:cub} and \eqref{eq:symq}. We show $\dim\Sigma\le3$.

Suppose first that the $S_{ij}$ span $X$. Then $g_0$ is determined by $g_1,g_2$. Since not all $S_{ij}$ are zero, \eqref{eq:cub} is a nontrivial condition on $(g_1,g_2)$. So $\dim\Sigma\le3$.

Suppose next that the $S_{ij}$ span a line $\C x_1$, and write $S_{ij}=\sigma_{ij}x_1$. Put $\xi_i=g_i(x_1)$. By \eqref{eq:cub} $\xi_1\sigma_{2j}=\xi_2\sigma_{1j}$, and since $\sigma\ne0$ the vectors $(\xi_1,\xi_2)$ form a space of dimension at most one. Let $x_1,x_2$ be a basis of $X$ and $q_j=\alpha_jx_1+\beta_jx_2$. Since $F$ is onto, $\beta\ne0$. Put $\eta_i=g_i(x_2)$. The unknowns are $g_0$, with two coordinates, $\xi$ and $\eta$. They vary in a space of dimension at most $5$. In \eqref{eq:symq} the unknown $\eta$ occurs as $\eta_i\beta_j+\eta_j\beta_i$. This is an injective function of $\eta\in\C^2$. So \eqref{eq:symq} has rank at least two, and $\dim\Sigma\le3$.

Finally let all $S_{ij}=0$. Then $q_1,q_2$ is a basis of $X$, and \eqref{eq:symq} says that the matrix $(g_i(q_j))$ is skew. So $\dim\Sigma=2+1=3$.
\end{proof}

\subsection{Two-dimensional second layer}\label{ssec:btwo}
Let $b=2$ and $c\ge2$. Let $h\in\{1,2\}$ be the rank of the map $W\to\operatorname{Hom}(V,X)$ given by $F$. We write $B=B_1w_1+B_2w_2$ for a basis $w_1,w_2$ of $W$, and $F_i=F(\cdot,w_i)$.

\begin{lemma}\label{lem:afour}
We have $h=2$ and $a\le4$.
\end{lemma}
\begin{proof}
Suppose $h=1$. Then there is $0\ne\omega\in W$ with $F(V,\omega)=0$. Equation \eqref{eq:J2} gives $R(B(v,v'),\omega)=0$, so $R(W,\omega)=0$. Since $\dim W=2$, this means $R=0$, which we have excluded. So $h=2$.

For a linear form $\lambda$ on $X$ let $\sigma_i=\lambda F_i\in V^*$. Equation \eqref{eq:J1} says
\begin{equation}\label{eq:syz}
 \sigma_1\wedge B_1+\sigma_2\wedge B_2=0 .
\end{equation}
Since $F$ is onto, the pairs $(\sigma_1,\sigma_2)$ obtained in this way form a space $\mathcal S$ of dimension $c\ge2$.

Suppose first that $\sigma_1,\sigma_2$ are linearly dependent for all pairs in $\mathcal S$. So $\mathcal S$ is a linear space of matrices of rank at most one. Then either all pairs have the form $(\alpha_1\sigma,\alpha_2\sigma)$ with fixed $(\alpha_1,\alpha_2)$, or they have the form $(\alpha_1\sigma,\alpha_2\sigma)$ with fixed $\sigma$. The first case is impossible since $h=2$. In the second case $\mathcal S$ contains all pairs $(\alpha_1\sigma,\alpha_2\sigma)$, since these form a space of dimension two. So $\sigma\wedge B_i=0$ and $B_i=\sigma\wedge\tau_i$ for $i=1,2$. Then $a=3$.

Now let $(\sigma_1,\sigma_2)\in\mathcal S$ be independent. By \eqref{eq:syz}, $B_1$ and $B_2$ vanish modulo $\sigma_1,\sigma_2$. To see this, reduce modulo one of the two covectors. So $B_i=\sigma_1\wedge\alpha_i+\sigma_2\wedge\beta_i$, and \eqref{eq:syz} becomes $\sigma_1\wedge\sigma_2\wedge(\beta_1-\alpha_2)=0$. After a change of $\beta_2$ by a multiple of $\sigma_1$ we may take $\alpha_2=\beta_1$. Hence
\[ B_1=\sigma_1\wedge\alpha+\sigma_2\wedge\beta,\qquad B_2=\sigma_1\wedge\beta+\sigma_2\wedge\gamma , \]
and $a\le5$. Suppose $a=5$. Then $\sigma_1,\sigma_2,\alpha,\beta,\gamma$ are independent. Let $(\sigma'_1,\sigma_2')\in\mathcal S$. Both lie in the span of the five covectors, since $F(E,W)=0$. Let $\bar\sigma_i'$ be the component of $\sigma'_i$ in $\langle\alpha,\beta,\gamma\rangle$. The parts of $\sigma'_1\wedge B_1+\sigma'_2\wedge B_2=0$ in $\sigma_1\wedge\Lambda^2\langle\alpha,\beta,\gamma\rangle$ and $\sigma_2\wedge\Lambda^2\langle\alpha,\beta,\gamma\rangle$ are
\[ \bar\sigma'_1\wedge\alpha+\bar\sigma_2'\wedge\beta=0,\qquad \bar\sigma'_1\wedge\beta+\bar\sigma'_2\wedge\gamma=0 . \]
By the first equation $\bar\sigma_1'=i\alpha+j\beta$ and $\bar\sigma_2'=j\alpha+l\beta$ with scalars $i,j,l$. The second one becomes $i\,\alpha\wedge\beta+j\,\alpha\wedge\gamma+l\,\beta\wedge\gamma=0$, so $i=j=l=0$. Hence $\sigma'_1=i_1\sigma_1+i_2\sigma_2$ and $\sigma_2'=j_1\sigma_1+j_2\sigma_2$, and the equation becomes
\[\sigma_1\wedge\sigma_2\wedge\bigl((i_1-j_2)\beta-i_2\alpha+j_1\gamma\bigr)=0.\]
So $(\sigma_1',\sigma_2')$ is a multiple of $(\sigma_1,\sigma_2)$. This contradicts $c\ge2$.
\end{proof}

In particular $a\le4$ for type $5231$. With Proposition~\ref{prop:fourtable} this type is done.

\begin{lemma}\label{lem:pencil}
If $b=c=2$, then $a=3$.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:afour} we have $h=2$ and $a\le4$. Suppose $a=4$. We show $R=0$, which is a contradiction. We consider the data on the space $T=V/E$ of dimension four, and we write products of covectors on $T$ without the wedge. The square $\sigma\wedge\sigma\in\Lambda^4T^*$ defines a quadratic form on the span of $B_1,B_2$. If it is zero, then all forms in the span are decomposable, and $B_1,B_2$ have a common factor. Then $a=3$, a contradiction. So it is not zero, and it has two distinct roots or a repeated root in the projective line of this span. Its roots are the decomposable forms.

\emph{Distinct roots.} Choose $w_1,w_2$ such that $B_1,B_2$ are decomposable. Then $B_1\wedge B_2\ne0$, so $B_1=x_1x_2$ and $B_2=x_3x_4$ for a basis $x_1,\dots,x_4$ of $T^*$. Let $e_1,\dots,e_4$ be the dual basis. The solutions of \eqref{eq:syz} are the pairs with $\sigma_1\in\langle x_1,x_2\rangle$ and $\sigma_2\in\langle x_3,x_4\rangle$. So $F_1$ vanishes on $e_3,e_4$ and $F_2$ vanishes on $e_1,e_2$. Equation \eqref{eq:J2} for $e_3,e_4,w_1$ gives $0=R(w_2,w_1)$, so $R=0$.

\emph{Repeated root.} Let $B_1$ be the decomposable form, $B_1=xy$. Then $B_2$ is nondegenerate and $B_1\wedge B_2=0$. So $B_2=xz+yu$ for a basis $x,y,z,u$ of $T^*$, where a multiple of $xy$ has been absorbed in $z$. Let $e_x,\dots,e_u$ be the dual basis. Comparison of coefficients in \eqref{eq:syz} gives
\[ F_1(e_z)=F_2(e_y)=:l,\qquad F_1(e_u)=-F_2(e_x)=:j,\qquad F_2(e_z)=F_2(e_u)=0 . \]
Put $A_x=F_1(e_x)$ and $A_y=F_1(e_y)$. Put $\rho=R(w_1,w_2)$ and $G_x=G(e_x,\cdot)$, and similarly for $y,z,u$. Equation \eqref{eq:J2} with $w_2$ gives
\begin{equation}\label{eq:wtwo}
 G_xl+G_yj=\rho,\qquad G_zj=G_uj=G_zl=G_ul=0,
\end{equation}
and with $w_1$ it gives
\begin{equation}\label{eq:wone}
\begin{aligned}
 G_xA_y&=G_yA_x,& G_xl-G_zA_x&=-\rho,& G_yj-G_uA_y&=-\rho,\\
 G_xj&=G_uA_x,& G_yl&=G_zA_y,& G_zj&=G_ul .
\end{aligned}
\end{equation}
Suppose that $l,j$ are independent. Then $G_z=G_u=0$ by \eqref{eq:wtwo}. So \eqref{eq:wone} gives $G_xl=G_yj=-\rho$ and $G_xj=G_yl=0$. With \eqref{eq:wtwo} we get $-2\rho=\rho$, so $\rho=0$ and $G=0$, a contradiction. Hence $l,j$ are dependent. They are not both zero, since $h=2$. So $F_2=-j\,x+l\,y$ has rank one. A matrix in $\mathrm{SL}_2$ that acts on $(x,y)$, together with its inverse transpose on $(z,u)$, fixes $xy$ and $xz+yu$. So we may assume $F_2=y\otimes l$, that is $j=0$ and $l\ne0$. Then
\[ G_xl=\rho,\quad G_zl=G_ul=0,\quad G_zA_x=2\rho,\quad G_uA_y=\rho,\quad G_uA_x=0 . \]
If $\rho\ne0$, then $A_x\notin\C l$ since $G_zA_x\ne0=G_zl$. So $G_u$ kills the basis $A_x,l$ of $X$, and $\rho=G_uA_y=0$, a contradiction. Hence $\rho=0$ and $R=0$.
\end{proof}

\subsubsection*{Three supporting generators in type \texorpdfstring{$6221$}{6221}}

\begin{proposition}\label{prop:wedge}
No law of type $6221$ with $s=2$ has an open orbit in $N_{11}$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:pencil} we have $a=3$, so $p=3$. Also $h=2$ by Lemma~\ref{lem:afour}. The space $Y=\C\eta$ is a line. Let $N$ be the space of all $z\in E\oplus W$ with $[z,W]=0$. Since $F(E,W)=0$, we have $[E\oplus W,W]\subseteq Y$. So $N$ is the kernel of a linear map from a space of dimension five to $W^*$, and $\dim N\ge3$. Also $[z,X]=0$ for $z\in N$, because $G(E,X)=0$. So $[z,\ga_2]=0$ for $z\in N$.

Let $z\in N$. Since $B(E,V)=0$, we have $[z,V]\subseteq X\oplus Y$. Let $[z,v]_X$ be the component in $X$. For $v,v'\in V$ we have $[z,[v,v']]=0$, so the Jacobi identity gives
\[ G(v,[z,v']_X)=G(v',[z,v]_X). \]
Write this symmetric bilinear form as $\beta_z(v,v')\eta$. Since $s=2=\dim X$, the map $x\mapsto G(\cdot,x)$ is injective. So the rank of $\beta_z$ is the rank of $v\mapsto[z,v]_X$. The form $\beta_z$ vanishes if $v$ lies in $D=\{v\in V:G(v,X)=0\}$, which contains $E$ and has codimension $s=2$ in $V$. So $\beta_z$ is a symmetric form on $V/D$, a space of dimension two. For $\omega\in N\cap W$ we have $[\omega,v]_X=-F(v,\omega)$, which is not identically zero for $\omega\ne0$ because $h=2$. So $\beta$ is injective on $N\cap W$.

\emph{Claim.} There is $z\in N$ with $z\notin W$ such that $\beta_z$ has rank at most one. The set $\mathcal Q$ of all $z\in N$ with $\det\beta_z=0$ is a cone defined by one equation in $N$. Each of its components has dimension at least two. If $\mathcal Q\subseteq W$, then $\mathcal Q=W\subseteq N$, and $\beta(W)$ is a space of dimension two of symmetric $2\times2$ matrices of rank at most one. There is no such space, since the sum of the squares of two independent linear forms has rank two. This proves the claim.

Fix such a $z$ and write $z=e_0+\omega_0$ with $0\ne e_0\in E$ and $\omega_0\in W$. Then
\[ [z,v]=\varphi(v)x_0+\psi(v)\eta\qquad(v\in V) \]
with $x_0\in X$ and $\varphi,\psi\in V^*$, and $\varphi$ vanishes on $D\supseteq E$. We have $\varphi(e_0)=0$, and $\psi(e_0)\eta=[z,e_0]=[z,z-\omega_0]=0$.

We may assume that $\varphi,\psi$ are dependent or that $\psi|_E\ne0$. Otherwise replace $Q$ by $Q+\varepsilon q\eta$ with an alternating form $q$ on $V$ such that $q(e_0,E)\ne0$. This is possible since $\dim E\ge2$. Equations \eqref{eq:J1} to \eqref{eq:J3} do not contain $Q$. So we get laws, and for small $\varepsilon$ they lie in the orbit of $\mu$ if this orbit is open. It is therefore enough to prove that the orbit of such a new law is not open. The space $N$, the forms $\beta_z$ and $\varphi$ do not change, and $\psi$ is replaced by $\psi+\varepsilon q(e_0,\cdot)$, which is not zero on $E$ for $\varepsilon\ne0$.

Now there is a subspace $\Pi\subset V^*$ of dimension two that contains $\varphi$ and $\psi$, vanishes on $e_0$, and contains a covector that is not zero on $E$. If $\varphi,\psi$ are independent we take their span. If they are dependent, we use that the covectors vanishing on $e_0$ do not all vanish on $E$. Let $\varphi',\psi'$ be a basis of $\Pi$, extended by zero to $\ga_2$, and let $\pi=\varphi'\wedge\psi'$. Define
\[ \mu_t=\mu+t\,\pi\otimes z . \]
We check that $\mu_t$ is a nilpotent law. The coefficient of $t$ in the Jacobi identity is the cyclic sum of $\pi(x,y)[z,x']+\pi([x,y],x')z$. The second term is zero since $\pi$ vanishes on $\ga_2$. The first one gives $\pi\wedge\varphi\otimes x_0+\pi\wedge\psi\otimes\eta=0$. The coefficient of $t^2$ is the cyclic sum of $\pi(x,y)\pi(z,x')z$, and $\pi(z,\cdot)=0$. So $\mu_t$ is a law. All products lie in $\C z+\ga_2$. We have $\mu_t(x,z)=\mu(x,z)\in X\oplus Y$ and $\mu_t(x,y)=\mu(x,y)$ for $y\in\ga_2$. Hence $\mu_t$ is nilpotent.

Let $t\ne0$. The derived algebra of $\mu_t$ contains $[V,W]$ and $[V,X]$, and these span $X\oplus Y$. Modulo $X\oplus Y$ it is the image of $B+t\pi\otimes z\colon\Lambda^2V\to W\oplus\C z$. All forms in the span of $B_1,B_2$ vanish on $E\times V$. But $\pi$ does not, because $\varphi',\psi'$ are independent and not both zero on $E$. So $B_1,B_2,\pi$ are independent, and the image has dimension three. The derived algebra of $\mu_t$ has dimension $6$ and that of $\mu$ has dimension $5$. Now use Lemma~\ref{lem:edit}.
\end{proof}

The types $4221$, $4222$, $4223$, $5221$, $5222$, $6221$ are now done. Indeed $a=3$ by Lemma~\ref{lem:pencil}, and we use Propositions \ref{prop:fourtable} and \ref{prop:wedge}.

\subsection{Type \texorpdfstring{$4322$}{4322} with \texorpdfstring{$a=4$}{a=4}}\label{ssec:4322}
Let $(r,b,c,d)=(4,3,2,2)$ and $a=4$, so $E=0$ and $\Theta=37$. Let $\mathcal G=\GL(V)\times\GL(W)\times\GL(X)\times\GL(Y)$. This group acts on the graded data and has dimension $16+9+4+4=33$. Let $\mathcal Z$ be the orbit of the data of $\mu$. Since $B$, $F$, $G$ are onto, an element of the stabilizer is determined by its component in $\GL(V)$. Let $\mathcal H\subseteq\GL(V)$ be the image of the stabilizer. Then $g=33-\dim\mathcal H$. By Lemma~\ref{lem:fourder} $\dim\Der\mu\ge8+4+k=12+k$, and $\dim\Der\mu\ge14$. So \eqref{eq:excess} holds if
\begin{equation}\label{eq:H}
 \dim\mathcal H\le k+7 .
\end{equation}
We always have $k\ge8+6-12=2$.

Let $\mathcal N\subset\Lambda^2V^*$ be the space of the forms $\lambda B$, $\lambda\in W^*$. It has dimension three, and $\mathcal H$ preserves it. The wedge product gives a nondegenerate symmetric bilinear form on $\Lambda^2V^*$ with values in the line $\Lambda^4V^*$. Let $\delta$ be the rank of its restriction to $\mathcal N$.

\begin{lemma}\label{lem:net}
The stabilizer of $\mathcal N$ in $\GL(V)$ has dimension $7,8,10,13$ for $\delta=3,2,1,0$.
\end{lemma}
\begin{proof}
The kernel of $\GL(V)\to\GL(\Lambda^2V^*)$ is finite. The image lies in the group of similitudes of the quadratic form, which also has dimension $15+1=16$. So the image contains the identity component of this group. By Witt's theorem the orthogonal group is transitive on the subspaces of dimension three with given $\delta$. So the orbit of $\mathcal N$ under $\GL(V)$ is open in the set of these subspaces. Let $i=3-\delta$ be the dimension of the radical of $\mathcal N$. The isotropic subspaces of dimension $i$ in $\C^6$ form a variety of dimension $i(6-i)-\binom{i+1}2$. Given the radical $\mathcal N_0$, the space $\mathcal N/\mathcal N_0$ is a nondegenerate subspace of dimension $3-i$ in $\mathcal N_0^\perp/\mathcal N_0$, which has dimension $6-2i$. Such subspaces have $(3-i)^2$ parameters. The sum is $9,8,6,3$ for $i=0,1,2,3$. Subtract it from $16$.
\end{proof}

If $\delta\ge2$, then $\dim\mathcal H\le8$ and \eqref{eq:H} holds.

\subsubsection*{The case $\delta=1$}
The radical of $\mathcal N$ is spanned by two decomposable forms with product zero. So it is $\langle xy,xz\rangle$ with independent covectors $x,y,z$. A third form in $\mathcal N$ is orthogonal to both and not isotropic. In a basis $x,y,z,u$ of $V^*$ it has no $zu$ and no $yu$ term. After subtraction of multiples of $xy$ and $xz$ it is $c_1xu+c_2yz$ with $c_1c_2\ne0$. After scaling $u$ and $z$ we have $B=xy\,w_1+xz\,w_2+(xu+yz)\,w_3$ for a basis $w_1,w_2,w_3$ of $W$.

Let $W_0=\{\omega\in W:F(V,\omega)=0\}$. Since $F\ne0$, $W_0\ne W$. For $\omega\in W$ the pair $(-F(\cdot,\omega),R(\omega,\cdot))$ lies in $K$ by \eqref{eq:J2}. So $k\ge3-\dim W_0$. If $W_0=0$, then $k\ge3$, and $\dim\mathcal H\le10$. So \eqref{eq:H} holds.

Let $W_0\ne0$. The group $\mathcal H$ preserves the space $\mathcal N_1=\{\lambda B:\lambda(W_0)=0\}$, which is a proper nonzero subspace of $\mathcal N$. Let $\mathcal P$ be the identity component of the stabilizer of $\mathcal N$. If $\mathcal P$ does not preserve $\mathcal N_1$, then $\dim\mathcal H\le9$, and \eqref{eq:H} holds. Suppose that $\mathcal P$ preserves $\mathcal N_1$. The group $\mathcal P$ contains $\mathrm{SL}_2$ acting on $\langle y,z\rangle$ and fixing $x,u$. Under this group $\mathcal N$ is the sum of the irreducible space $\langle xy,xz\rangle$ and the fixed line of $xu+yz$. So $\mathcal N_1$ is one of these two. The maps $u\mapsto u+\alpha y+\beta z$, which fix $x,y,z$, also lie in $\mathcal P$ and do not preserve the line. Hence $\mathcal N_1=\langle xy,xz\rangle$ and $W_0=\C w_3$.

Let $e_x,e_y,e_z,e_u$ be the basis of $V$ dual to $x,y,z,u$. By \eqref{eq:J2} with $\omega=w_3$ we have $R(W,w_3)=0$. Equation \eqref{eq:J1} is $F_1\wedge xy+F_2\wedge xz=0$ with $F_i=F(\cdot,w_i)$. Its coefficients at $xyu$ and $xzu$ give $F_1(e_u)=F_2(e_u)=0$. So $F(e_u,W)=0$. Since $B(e_u,V)=\C w_3$, equation \eqref{eq:J2} with $v=e_u$ gives $G(e_u,F(v',\omega))=0$. So $G(e_u,X)=0$. Let $A\colon V\to X$ be a linear map with $A(e_u)=0$. These maps have six parameters. The form $G(v,Av')-G(v',Av)$ vanishes if $v=e_u$. So it lies in $\langle xy,xz,yz\rangle\otimes Y$. If its coefficient at $yz$ is zero, then there is a map $H$ with $(A,H)\in K$. The coefficient lies in $Y$, so this is at most two conditions. Hence $k\ge4$, and $\dim\mathcal H\le10$. So \eqref{eq:H} holds.

\subsubsection*{The case $\delta=0$}
Now all forms in $\mathcal N$ are decomposable, and any two of them have a common factor. Let $\mathcal N$ be spanned by $\sigma_1,\sigma_2,\sigma_3$, where $\sigma_1$ and $\sigma_2$ have the common factor $x$. Each $\sigma_i$ determines a plane in $V^*$. If the third plane does not contain $x$, it meets the first two planes in different lines and lies in their sum. Then all forms in $\mathcal N$ are products of covectors in a space of dimension three, and $a=3$. This was excluded. So $\mathcal N=x\wedge V^*$. Let $\bar V=\ker x\subset V$ and let $e_0\in V$ with $x(e_0)=1$. Then $B(\bar V,\bar V)=0$, and $v\mapsto B(e_0,v)$ is an isomorphism $\bar V\to W$. We identify $W$ with $\bar V$ by this map. For $v,v',v''\in\bar V$ put
\[ q(v)=F(e_0,v)\in X,\qquad S(v,v')=F(v,v')\in X . \]
Equation \eqref{eq:J1} says that $S$ is symmetric. Equation \eqref{eq:J2} says
\begin{align}
 G(v,S(v',v''))&=G(v',S(v,v'')),\label{eq:S1}\\
 R(v,v')&=G(e_0,S(v,v'))-G(v,q(v')).\label{eq:S2}
\end{align}
In \eqref{eq:K} the map $H$ is determined by $A$, and $A(e_0)$ is arbitrary. The condition on $A|_{\bar V}$ is that $G(v,Av')$ is symmetric in $v,v'\in\bar V$. Let $K'$ be the space of these maps $\bar V\to X$. So $k=2+\dim K'$. By \eqref{eq:S1} the map $S(\cdot,v'')$ lies in $K'$ for every $v''$.

An element of $\mathcal H$ preserves $\bar V$. It maps $e_0$ to $\gamma e_0+v_0$ with $\gamma\in\C^*$, $v_0\in\bar V$, and it acts on $\bar V$ by some $\theta\in\GL(\bar V)$. Let $l$ be the codimension in $\GL(\bar V)$ of the group of all $\theta$ that occur. Then
\[ \dim\mathcal H\le4+9-l=13-l . \]
The element acts on $W=\bar V$ by $\gamma\theta$. If it acts on $X$ by $\chi$, then
\begin{equation}\label{eq:theta}
 \gamma S(\theta v,\theta v')=\chi S(v,v'),\qquad \gamma^2q(\theta v)+\gamma S(v_0,\theta v)=\chi q(v).
\end{equation}
Let $\sigma$ be the rank of the map $\bar V\to\operatorname{Hom}(\bar V,X)$, $v\mapsto S(v,\cdot)$.

\emph{Case $\sigma\ge2$.} Then $\dim K'\ge2$ and $k\ge4$. By \eqref{eq:theta} every $\theta$ preserves the space of the forms $\lambda S$, $\lambda\in X^*$. This is a subspace of $\operatorname{Sym}^2\bar V^*$ of dimension one or two. Its stabilizer $\mathcal K$ in $\GL(\bar V)$ contains the scalars, and $\mathcal K\ne\GL(\bar V)$ because $\operatorname{Sym}^2\bar V^*$ is irreducible. We show that the codimension of $\mathcal K$ is not one. Suppose it is one, and let $\mathfrak k$ be the Lie algebra of $\mathcal K$. The orthogonal space of $\mathfrak k$ for the trace form is a line $\C M$, and $[\mathfrak k,M]\subseteq\C M$. The trace of $M$ is zero, since $1\in\mathfrak k$. So $M$ is not a scalar matrix, and its centralizer in $\mathfrak{gl}_3$ has dimension at most $5$. But $[\mathfrak{gl}_3,M]$ has dimension at most two, since $\mathfrak k$ has codimension one. This is a contradiction. So $l\ge2$, $\dim\mathcal H\le11$, and \eqref{eq:H} holds.

\emph{Case $\sigma=0$.} Then $S=0$ and $q\colon\bar V\to X$ is onto. By \eqref{eq:theta} every $\theta$ preserves the line $\ker q$. So $l\ge2$ and $\dim\mathcal H\le11$. By \eqref{eq:S2} $G(v,q(v'))=-R(v,v')$ is alternating on $\bar V$. It vanishes if $v'\in\ker q$, so it comes from an alternating map on $\bar V/\ker q$, a space of dimension two. Hence there is $y_1\in Y$ with $G(\bar V,X)\subseteq\C y_1$. So the symmetry of $G(v,Av')$ gives at most $\dim\Lambda^2\bar V^*=3$ conditions on the six parameters of $A|_{\bar V}$. Hence $\dim K'\ge3$ and $k\ge5$. So \eqref{eq:H} holds.

\emph{Case $\sigma=1$.} A symmetric map of this kind has the form $S(v,v')=\lambda(v)\lambda(v')x_1$ with $0\ne\lambda\in\bar V^*$ and $0\ne x_1\in X$. We have $\dim K'\ge1$ and $k\ge3$. Let $x_1,x_2$ be a basis of $X$ and $q=\nu_1x_1+\nu_2x_2$. Since $F$ is onto, $\nu_2\ne0$. By \eqref{eq:theta} $\chi$ preserves $\C x_1$, and every $\theta$ preserves the lines $\C\lambda$ and $\C\nu_2$ and the space $\langle\lambda,\nu_1,\nu_2\rangle$.

If $\nu_2\notin\C\lambda$, then two different lines in $\bar V^*$ are preserved. This has codimension $4$. So $\dim\mathcal H\le9$ and \eqref{eq:H} holds.

If $\nu_2\in\C\lambda$ and $\nu_1\notin\C\lambda$, then the line $\C\lambda$ and the plane $\langle\lambda,\nu_1\rangle$ are preserved. This has codimension $3$. So $\dim\mathcal H\le10$ and \eqref{eq:H} holds.

Let $\nu_1,\nu_2\in\C\lambda$. After a change of $x_2$ we have $q(v)=\lambda(v)x_2$. In \eqref{eq:S2} we get
\[ R(v,v')=\lambda(v')\bigl(\lambda(v)G(e_0,x_1)-G(v,x_2)\bigr). \]
So $R(v,v')=0$ if $\lambda(v')=0$. If $\lambda(v)\ne0$, then $R(v,v)=0$ shows that the factor in brackets is zero, so $R(v,\cdot)=0$. Such vectors $v$ span $\bar V$. Hence $R=0$, which we have excluded.

This proves the following statement, since the case $a=3$ is contained in Proposition~\ref{prop:fourtable}.

\begin{proposition}\label{prop:4322}
No law of type $4322$ has an open orbit in $N_{11}$.
\end{proposition}

\subsection{Type \texorpdfstring{$5321$}{5321} with \texorpdfstring{$a=5$}{a=5}}\label{ssec:5321}

\begin{proposition}\label{prop:5321}
No law of type $5321$ has an open orbit in $N_{11}$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:fourtable} we may assume $a=5$, so $E=0$. Here $\Theta=45$ and $\dim\Der\mu\ge15$. So it is enough to find a set $\mathcal Z$ with $p=0$ and $g\ge31$. We identify $Y$ with $\C$. Let $D=\{v\in V:G(v,X)=0\}$. Its codimension in $V$ is $s\in\{1,2\}$.

\emph{Case 1: $s=2$.} Then $G$ induces an isomorphism $X\to(V/D)^*$. Let $T'$ be a complement of $D$ with basis $t_1,t_2$. An element $x\in X$ is determined by $G(t_1,x)$ and $G(t_2,x)$. Let $t,t'\in T'$ and $e,e'\in D$. Equation \eqref{eq:J2} is equivalent to the three conditions
\begin{align}
 &R(B(e,e'),\omega)=0,\label{eq:f1}\\
 &G(t,F(e,\omega))=R(B(t,e),\omega),\label{eq:f2}\\
 &G(t_1,F(t_2,\omega))-G(t_2,F(t_1,\omega))=R(B(t_1,t_2),\omega).\label{eq:f3}
\end{align}
Condition \eqref{eq:f2} determines $F(D,W)$ from $B,G,R$. Condition \eqref{eq:f3} consists of three independent linear equations for the restriction of $F$ to $T'\otimes W$, which has $12$ parameters. So given $B,G,R$ with \eqref{eq:f1} there are $9$ parameters for $F$. We now count the equations \eqref{eq:J1} for data that satisfy \eqref{eq:J2}.

On three vectors of $D$ there is no condition. Indeed for $\omega=B(e',e'')$ the right side of \eqref{eq:f2} is zero by \eqref{eq:f1}, so $F(e,B(e',e''))=0$. On $t_1,t_2,e$ there are two conditions for each of the three vectors $e$ of a basis of $D$, which makes $6$. For a pair $e,e'$ in $D$ let
\[ I(t)=F(t,B(e,e'))+F(e,B(e',t))+F(e',B(t,e))\in X . \]
The equations are $G(t',I(t))=0$ for $t,t'\in T'$. We claim that $G(t',I(t))$ is symmetric in $t,t'$. By \eqref{eq:f2} the last two terms contribute
\[ R(B(t',e),B(e',t))+R(B(t',e'),B(t,e))=-R(B(t',e),B(t,e'))-R(B(t,e),B(t',e')), \]
which is symmetric. The first term is symmetric by \eqref{eq:f3} and \eqref{eq:f1}. So there are only $3$ conditions for each of the three pairs, which makes $9$. In total \eqref{eq:J1} gives at most $15$ equations.

The form $R\ne0$ has rank two and its radical in $W$ is a line $\C w_0$. Let $\mathcal Z$ be the set of all data with $p=0$, $s=2$ and $R\ne0$. Here $G$ has $10$ parameters and $R$ has $3$. By \eqref{eq:f1} $B(D,D)\subseteq\C w_0$. These are $2\cdot3=6$ independent linear conditions on $B$, so $B$ has $24$ parameters. So $g\ge10+3+24+9-15=31$.

\emph{Case 2: $s=1$.} We show that this case does not occur. We have $G(v,x)=\ell(v)\xi(x)$ with $\ell\in V^*$ and $\xi\in X^*$. Choose a basis $w_0,w_1,w_2$ of $W$ with $R(w_0,W)=0$ and $R(w_1,w_2)=1$. Write $B=\sum B_iw_i$ and $f_i=\xi F(\cdot,w_i)\in V^*$. Equation \eqref{eq:J2} with $\omega=w_0,w_1,w_2$ says
\[ \ell\wedge f_0=0,\qquad \ell\wedge f_1=-B_2,\qquad \ell\wedge f_2=B_1 . \]
So $f_0=\kappa\ell$ with $\kappa\in\C$. Since $B_1,B_2$ are independent, $\ell,f_1,f_2$ are independent. Equation \eqref{eq:J1} for the component $\xi F$ becomes
\[ 0=f_0\wedge B_0+f_1\wedge B_1+f_2\wedge B_2=\ell\wedge(\kappa B_0-2f_1\wedge f_2). \]
So $\kappa\ne0$ and $B_0=2\kappa^{-1}f_1\wedge f_2+\ell\wedge\tau$ with $\tau\in V^*$. Then all $B_i$ are products of covectors in $\langle\ell,f_1,f_2,\tau\rangle$, and $a\le4$. This is a contradiction.
\end{proof}

\subsection{One-dimensional third layer}\label{ssec:cone}
Let $c=1$ and $X=\C\xi$. For $\omega\in W$ define $f_\omega\in V^*$ by $F(v,\omega)=f_\omega(v)\xi$. Let $t\ge1$ be the dimension of the space of all $f_\omega$. Write $G(v)=G(v,\xi)\in Y$.

\begin{lemma}\label{lem:cone}
Let $c=1$. Then $d=1$. Let $Y=\C\eta$ and $G(v)=\theta(v)\eta$ with $0\ne\theta\in V^*$. Then $t$ is odd and $t\ge3$. There is a basis $y_1,\dots,y_b$ of $W$ such that $f_{y_1}=\theta$, the covectors $f_{y_1},\dots,f_{y_t}$ are independent, and $f_{y_i}=0$ for $i>t$. The skew matrix $(R(y_i,y_j))$ is zero outside the block $2\le i,j\le t$, and this block is invertible.
\end{lemma}
\begin{proof}
Let $0\ne\lambda\in Y^*$ and $\theta=\lambda G$. Then $\theta\ne0$ since $G$ is onto. Let $y_1,\dots,y_b$ be a basis of $W$ such that $f_i=f_{y_i}$ are independent for $i\le t$ and zero for $i>t$. Let $B=\sum B_iy_i$ and $h_{ji}=\lambda R(y_j,y_i)$. Equations \eqref{eq:J1} and \eqref{eq:J2} give
\begin{equation}\label{eq:cone}
 \sum_if_i\wedge B_i=0,\qquad \theta\wedge f_i=\sum_jh_{ji}B_j .
\end{equation}
The forms $B_j$ are independent. So $h_{ji}=0$ for $i>t$ and all $j$. Hence the matrix $h$ is zero outside the block of the first $t$ indices.

Suppose that $\theta$ is not in the span of the $f_i$. Then the forms $\theta\wedge f_i$, $i\le t$, are independent, so this block is invertible, and $B_j=\theta\wedge\sum_{i\le t}a_{ji}f_i$ for $j\le t$ with an invertible skew matrix $(a_{ji})$. The first equation in \eqref{eq:cone} gives $\theta\wedge\sum_{i<j}2a_{ji}f_j\wedge f_i=0$. Since $\theta,f_1,\dots,f_t$ are independent, all $a_{ji}$ are zero, a contradiction. So $\theta$ is in the span, and we can choose the basis with $f_1=\theta$. Then $h_{j1}=0$ for all $j$ by \eqref{eq:cone}. The forms $\theta\wedge f_i$, $2\le i\le t$, are independent. So the block $2\le i,j\le t$ of $h$ is invertible, and $t$ is odd. Here $\lambda$ was arbitrary. If $t=1$, then $\lambda R=0$ for all $\lambda$, so $R=0$, which we have excluded. Hence $t\ge3$. Also
\begin{equation}\label{eq:Bi}
 B_i=\theta\wedge\sum_{j=2}^ta_{ij}f_j\qquad(2\le i\le t)
\end{equation}
with an invertible skew matrix $(a_{ij})_{2\le i,j\le t}$.

It remains to show $d=1$. Suppose $d\ge2$. Choose independent $\lambda,\lambda'\in Y^*$ and put $\theta=\lambda G$, $\theta'=\lambda'G$. These are independent, since $G$ is onto, and both lie in the span of the $f_i$. Choose the basis with $f_1=\theta$ and $f_2=\theta'$. By \eqref{eq:Bi} the forms $B_i$ with $2\le i\le t$ are divisible by $\theta$. By the same argument for $\lambda'$ the forms $B_i$ with $i\le t$ and $i\ne2$ are divisible by $\theta'$. So $B_3,\dots,B_t$ are multiples of $\theta\wedge\theta'$. They are independent, so $t=3$. Now \eqref{eq:Bi} gives $B_2=\alpha f_1\wedge f_3$ and $B_3=-\alpha f_1\wedge f_2$ with $\alpha\ne0$. For $\lambda'$ it gives $B_1=\alpha'f_2\wedge f_3$ and $B_3=-\alpha'f_2\wedge f_1$. So $\alpha'=-\alpha$, and
\[ f_1\wedge B_1+f_2\wedge B_2+f_3\wedge B_3=-3\alpha f_1\wedge f_2\wedge f_3\ne0 . \]
This contradicts \eqref{eq:cone}.
\end{proof}

A law is nilpotent if there is an ordered basis such that the product of any two basis vectors is a linear combination of basis vectors that come after both. We call this a \emph{triangular} basis.

\begin{proposition}\label{prop:cone}
Let $w=(r,b,1,d)$ with $b\ge2$. No law of type $w$ has an open orbit in $N_n$, where $n=r+b+1+d\ge7$.
\end{proposition}
\begin{proof}
By Theorem~\ref{thm:metabelian} we may assume $R\ne0$. Then $d=1$ and $t\ge3$ by Lemma~\ref{lem:cone}, and we use the basis of this lemma. Put $y=y_2$ and $f=f_{y}$. Then $\mathfrak h=\ker f\oplus\ga_2$ is an ideal of codimension one. For $v\in\ker f$ we have $F(v,y)=0$. So $[y,h]=\lambda_0(h)\eta$ for $h\in\mathfrak h$ with a linear form $\lambda_0$ on $\mathfrak h$. It vanishes on $y$, $\xi$ and $\eta$. By Lemma~\ref{lem:cone} $\lambda_0(y_j)\ne0$ for some $j$ with $3\le j\le t$. Since $\eta$ is central, the Jacobi identity gives $\lambda_0([\mathfrak h,\mathfrak h])=0$. Put $S(h)=\lambda_0(h)y$. This is a derivation of $\mathfrak h$, since $S[h,h']=0$ and
\[ [Sh,h']+[h,Sh']=\lambda_0(h)\lambda_0(h')\eta-\lambda_0(h')\lambda_0(h)\eta=0 . \]
Let $v_0\in V$ with $f(v_0)=1$. Let $\mu_u$ be the law in which $\ad v_0|_{\mathfrak h}$ is replaced by $\ad v_0|_{\mathfrak h}+uS$ and the products in $\mathfrak h$ are unchanged. It is a law, since $\ad v_0|_{\mathfrak h}+uS$ is a derivation of $\mathfrak h$. The vector $v_0$, a basis of $\ker f$, the vectors $y_j$ with $j\ne2$, and $y,\xi,\eta$ form a triangular basis in this order, because $S$ vanishes on $y,\xi,\eta$.

All products of $\mu_u$ lie in $\ga_2(\mu)$. For small $u$ the dimension of $\ga_2(\mu_u)$ is at least that of $\ga_2(\mu)$, so $\ga_2(\mu_u)=\ga_2(\mu)=:\ga_2$. Since $f$ and $\theta$ are independent, there is $h\in\ker f$ with $\theta(h)\ne0$. In $\mathfrak h$ we have $[h,\xi]=\theta(h)\eta$ and $[h,y_1]\equiv\theta(h)\xi$ modulo $\eta$. So $\ga_3(\mu_u)$ contains $\xi$ and $\eta$. It also contains $\mu_u(v_0,y_j)\equiv u\lambda_0(y_j)y$ modulo $\xi,\eta$. So $\dim\ga_3(\mu_u)\ge3$ for small $u\ne0$, and $\dim\ga_3(\mu)=2$. Now use Lemma~\ref{lem:edit}.
\end{proof}

\subsection{Result}

\begin{theorem}\label{thm:four}
Let $8\le n\le11$. No law on $\C^n$ of nilpotency class four has an open orbit in $N_n$. In particular this holds for the following types, which are those left by Theorem~\ref{thm:metabelian} and Proposition~\ref{prop:test}.
\begin{align*}
n=8:\quad&3212,\ 3221,\ 3311,\ 4211;\\
n=9:\quad&3213,\ 3222,\ 3312,\ 4212,\ 4221,\ 4311,\ 5211;\\
n=10:\quad&3223,\ 3241,\ 3313,\ 4213,\ 4222,\ 4312,\ 4411,\ 5212,\ 5221,\ 5311,\ 6211;\\
n=11:\quad&3224,\ 3251,\ 4214,\ 4223,\ 4313,\ 4322,\ 4412,\ 4511,\ 5213,\ 5222,\ 5231,\ 5312,\\
&5321,\ 5411,\ 6212,\ 6221,\ 6311,\ 7211.
\end{align*}
\end{theorem}
\begin{proof}
If $w_2=1$, the derived ideal is abelian by Lemma~\ref{lem:abelian}, and we use Theorem~\ref{thm:metabelian}. If $S(w)>0$, we use Proposition~\ref{prop:test}. The program \texttt{division.py} shows that the list contains all other types. They are treated as follows.
\begin{itemize}
\item All types with $w_3=1$: Proposition~\ref{prop:cone}.
\item Types $3221$, $3222$, $3223$, $3241$, $3251$: Proposition~\ref{prop:fourtable}.
\item Type $3224$: there is no such algebra by Lemma~\ref{lem:3224}.
\item Types $4221$, $4222$, $4223$, $5221$, $5222$: Lemma~\ref{lem:pencil} and Proposition~\ref{prop:fourtable}.
\item Type $6221$: Lemma~\ref{lem:pencil}, Proposition~\ref{prop:fourtable} for $s=1$ and Proposition~\ref{prop:wedge} for $s=2$.
\item Type $5231$: Lemma~\ref{lem:afour} and Proposition~\ref{prop:fourtable}.
\item Types $4322$ and $5321$: Propositions \ref{prop:4322} and \ref{prop:5321}.\qedhere
\end{itemize}
\end{proof}
\section{Algebras of large class}\label{sec:lines}

This section treats the types in which at most one of the numbers $w_2,\dots,w_c$ is different from $1$, and then only if it is $2$ and $w_1=2$. We write $(r,1^k)$ for the type $(r,1,\dots,1)$ with $k$ ones. In every case we choose a basis
in which $\ad x$ acts as a shift, for a suitable element $x$. We then count the free structure constants in such bases.

\subsection{The count in adapted bases}

\begin{lemma}\label{lem:tablecount}
Let $Y$ be the set of all laws in a family of bilinear alternating maps on $\C^n$. Suppose that the family is parametrized by $\C^N$, that the parameters are themselves structure constants, and that the other structure constants are polynomials in them.
Suppose that all laws in $Y$ are nilpotent. Let $k$ be the dimension of the space of polynomials on $\C^N$ that is spanned by the coefficients of all Jacobi sums. Let $\mu\in Y$, and let $b\ge\dim T_Y(\mu)$.
If $N-k+\dim\Der\mu>b$, then the orbit of $\mu$ is not open in $N_n$.
\end{lemma}
\begin{proof}
The family is a closed subset of the space of all bilinear maps and is isomorphic to $\C^N$. In it $Y$ is defined by $k$ equations. So $\dim_\mu Y\ge N-k$, and Lemma~\ref{lem:orbit} applies.
\end{proof}

An element $h$ of $T_Y(\mu)$ is determined by the vectors $h^{-1}\varepsilon_i$, where $\varepsilon_i$ is the standard basis of $\C^n$. In this basis $\mu$ has the structure constants of $h\cdot\mu\in Y$. So $T_Y(\mu)$ is the set of all bases of $\C^n$ in which the structure constants of $\mu$ belong to $Y$. This is how we bound its dimension.

\subsection{Chains}\label{sub:chain}

Let $x=e_1,\ y=e_2,\ e_3,\dots,e_m$ be linearly independent elements of a nilpotent Lie algebra with $[x,e_i]=e_{i+1}$ for $2\le i<m$ and $[x,e_m]=0$. We call this a \emph{chain} of length $m$. We put $T=\ad x$, $F_i=\langle e_i,\dots,e_m\rangle$ and $F_i=0$ for $i>m$. We also put $e_i=0$ for $i>m$.
On $F_2$ the map $T$ is the shift $e_i\mapsto e_{i+1}$. Since $T$ is a derivation, we have
\begin{equation}\label{eq:shift}
 [e_i,e_{j+1}]=T[e_i,e_j]-[e_{i+1},e_j]\qquad(i,j\ge2).
\end{equation}
So all brackets $[e_i,e_j]$ with $i,j\ge2$ are determined by $T$ and the brackets $[e_i,e_{i+1}]$.

If $z$ is an element with $[x,z]=0$ and $[z,y]\in F_3$, then we write $[z,y]=\sum_jP_je_{2+j}$ and $P=\sum_jP_jt^j\in\C[t]$. The maps $\ad z$ and $T$ commute and $e_i=T^{i-2}y$. Hence
\begin{equation}\label{eq:P}
 [z,e_i]=P(T)e_i\qquad(2\le i\le m).
\end{equation}

\begin{lemma}\label{lem:leading}
Let $\m$ be a nilpotent Lie algebra with a chain of length $m$, and suppose that one of the following holds.
\begin{itemize}
\item[(a)] The chain is a basis of $\m$, $[y,e_3]\in F_5$, and $[e_i,e_j]\in F_{i+j-1}$ for $i,j\ge2$.
\item[(b)] We have $m\ge7$. The chain and one more element $z$ with $[x,z]=0$ are a basis of $\m$. We have $[z,y]=\sum_{j\ge3}P_je_{2+j}$ and $[y,e_3]\in z+F_5$. For $i,j\ge2$ and $i+j\ge6$ we have $[e_i,e_j]\in F_{i+j-1}$.
\end{itemize}
Then $[e_i,e_j]\in F_{i+j}$ for all $i,j\ge2$ with $6\le i+j\le m$. In case \textup{(b)} we also have $P_3=0$.
\end{lemma}
\begin{proof}
Let $h_{ij}$ be the coefficient of $e_{i+j-1}$ in $[e_i,e_j]$, for $i,j\ge2$ and $i+j\le m+1$. Then $h_{ij}=-h_{ji}$, and $h_{23}=0$. Since $Tz=0$, equation \eqref{eq:shift} gives $h_{ij}=h_{i+1,j}+h_{i,j+1}$ for $i+j\le m$. Hence $h_{24}=h_{23}-h_{33}=0$.
Let $7\le\sigma\le m$, and suppose that $h_{ij}=0$ for $i+j<\sigma$. Then $h_{i+1,j}=-h_{i,j+1}$ for $i+j=\sigma-1$, so there is a number $\beta$ with $h_{ij}=(-1)^i\beta$ for $i+j=\sigma$. If $\sigma$ is even, then $h_{\sigma/2,\sigma/2}=0$ gives $\beta=0$.
Let $\sigma$ be odd. Put $g_i=h_{i,\sigma+1-i}$. Then $g_i+g_{i+1}=(-1)^i\beta$, so $(-1)^ig_i=g_2-(i-2)\beta$. For $i=(\sigma+1)/2$ we have $g_i=0$. Therefore
\begin{equation}\label{eq:g2}
 h_{2,\sigma-1}=g_2=\tfrac{\sigma-3}2\,\beta .
\end{equation}
Put $k=\sigma-3\ge4$ and take the coefficient of $e_\sigma$ in
\[ [[y,e_3],e_k]+[[e_3,e_k],y]+[[e_k,y],e_3]=0 . \]
In the first term, $F_5$ contributes an element of $F_{\sigma+1}$. In case (b) the summand $z$ of $[y,e_3]$ contributes $P(T)e_k$, whose coefficient at $e_\sigma$ is $P_3$.
In the second term, $[e_3,e_k]\in-\beta e_{\sigma-1}+F_\sigma$ and $[F_\sigma,y]\subseteq F_{\sigma+1}$. This gives $\beta h_{2,\sigma-1}$.
In the third term, $h_{k2}=0$, so $[e_k,y]\in F_{\sigma-1}$ and the term is in $F_{\sigma+1}$. With \eqref{eq:g2} we obtain
\begin{equation}\label{eq:beta}
 \tfrac{\sigma-3}2\,\beta^2+\epsilon P_3=0,\qquad \epsilon=0\text{ in case (a)},\quad \epsilon=1\text{ in case (b)}.
\end{equation}
In case (a) we get $\beta=0$, and the lemma follows by induction on $\sigma$.

In case (b) let first $\sigma=7$. We apply the derivation $\ad z$ to $[y,e_3]=z+u$ with $u\in F_5$. The left side is $P(T)u\in F_8$. Modulo $F_8$ the right side is $P_3([e_5,e_3]+[y,e_6])$, and its coefficient at $e_7$ is $P_3(-g_3+g_2)$.
By the formula for $g_i$ we have $g_2=2\beta$ and $g_3=-(g_2-\beta)=-\beta$. So $3\beta P_3=0$. Together with $2\beta^2+P_3=0$ this gives $\beta=P_3=0$. For $\sigma\ge8$ equation \eqref{eq:beta} with $P_3=0$ gives $\beta=0$, and the induction goes on.
\end{proof}

By the lemma, $[e_i,e_{i+1}]$ is in $F_{2i+1}$ if $2i+1\le m$. If $m=2i$, it is only known to be a multiple of $e_m$.

\subsection{Class $n-1$}

Let $\g$ have type $(2,1^{n-2})$ with $n\ge8$. For $2\le i\le n-2$ the bracket gives a nonzero linear map from $\g/\ga_2$ to the space of linear maps from $\ga_i/\ga_{i+1}$ to $\ga_{i+1}/\ga_{i+2}$, and the last space is a line. Choose $x\in\g$ outside the $n-3$ kernels, and choose $y$ so that $x,y$ generate $\g$. Put $e_{i+1}=[x,e_i]$.
Then $x,y,e_3,\dots,e_n$ is a chain and a basis, and $\ga_i=F_{i+1}$ for $i\ge2$. We have $[y,e_3]\in\ga_3=F_4$. We subtract a multiple of $x$ from $y$ so that $[y,e_3]\in F_5$. This does not change $e_3,\dots,e_n$.
The inclusions $[\ga_i,\ga_j]\subseteq\ga_{i+j}$ show that we are in case (a) of Lemma~\ref{lem:leading} with $m=n$.

Let $Y$ be the set of laws with $[x,e_i]=e_{i+1}$ and
\[ [e_i,e_{i+1}]=\sum_{l\ge\min(2i+1,n)}c_{i,l}\,e_l\qquad(4\le2i\le n), \]
$[e_i,e_{i+1}]=0$ for $2i>n$, and the other brackets given by \eqref{eq:shift}. Every $\g$ as above is isomorphic to a law in $Y$. In such a law the bracket of two basis vectors is a combination of later basis vectors. So all maps $\ad u$ are strictly triangular, and the law is nilpotent.

\begin{proposition}\label{prop:filiform}
For $n=8,9,10,11$ no law of type $(2,1^{n-2})$ has an open orbit in $N_n$.
\end{proposition}
\begin{proof}
Let $\mu\in Y$ have this type. Consider a basis in which $\mu$ has structure constants in $Y$. It is determined by $x$ and $y$. Also $y$ is in the set of all $u$ with $[u,\ga_2]\subseteq\ga_4$. This is a linear subspace, and it is proper because $[\g,\ga_2]=\ga_3$. Hence $\dim T_Y(\mu)\le n+(n-1)$. By Proposition~\ref{prop:der}, $\dim\Der\mu\ge n+2$.
By Lemma~\ref{lem:tablecount} it is enough that $N-k>n-3$. The values are in Table~\ref{tab:lines}.
\end{proof}

\begin{table}[ht]
\centering
\begin{tabular}{@{}llrrrr@{}}
\toprule
types&$n$&$N$&$k$&$N-k$&bound\\
\midrule
$(2,1^{n-2})$&8&7&1&6&5\\
&9&9&1&8&6\\
&10&13&3&10&7\\
&11&16&4&12&8\\
\midrule
class $n-2$, $w_3=2$&8&6&0&6&4\\
&9&10&2&8&7\\
&10&13&3&10&8\\
&11&18&7&11&9\\
\midrule
class $n-2$, $w_5=2$&9&11&2&9&7\\
&10&15&5&10&8\\
&11&20&9&11&9\\
\midrule
class $n-2$, $w_7=2$&9&8&1&7&6\\
&10&14&5&9&8\\
&11&19&8&11&9\\
\midrule
class $n-2$, $w_9=2$&11&15&4&11&8\\
\midrule
$(3,1^{n-3})$, $P_2=0$&9&11&2&9&8\\
&10&14&3&11&9\\
&11&19&7&12&10\\
\midrule
$(4,1^{n-4})$, $P_2=0$&10&16&3&13&12\\
&11&20&5&15&13\\
\bottomrule
\end{tabular}
\caption{Numbers $N$ of parameters and $k$ of independent equations. Each line excludes an open orbit because $N-k$ is larger than the bound.}\label{tab:lines}
\end{table}

The program \texttt{lines.py} computes all entries of Table~\ref{tab:lines}. It forms the Jacobi sums of all triples of basis vectors as polynomials in the parameters with integer coefficients, and finds the dimension of their span over $\mathbb Q$ by exact elimination.

\subsection{Class $n-2$ with two generators}

Let $\g$ have two generators, class $c=n-2$ and dimension $n\ge8$. Then exactly one of $w_2,\dots,w_c$ is $2$ and the others are $1$. Let $w_s=2$. Since $w_2\le1$, we have $s\ge3$. Put $m=n-1=c+1$.

\begin{lemma}\label{lem:doublelayer}
The number $s$ is odd. There is a basis $x=e_1,\,y=e_2,\,e_3,\dots,e_m,\,z$ of $\g$ with the following properties.
\begin{itemize}
\item[(i)] $x,y,e_3,\dots,e_m$ is a chain. We have $\ga_i=F_{i+1}+\C z$ for $2\le i\le s$ and $\ga_i=F_{i+1}$ for $i>s$.
\item[(ii)] $[x,z]=0$ and $[z,e_i]=P(T)e_i$ for $i\ge2$, where $P=\sum_{j=s}^{m-2}P_jt^j$.
\item[(iii)] $[y,e_3]\in F_5+\C z$.
\item[(iv)] For $i,j\ge2$ the coefficient of $z$ in $[e_i,e_j]$ is $(-1)^if_{i+j}$, where $f_l=0$ if $l$ is even or $l>s+2$, and $f_{s+2}=1$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $G=\bigoplus G_i$ with $G_i=\ga_i/\ga_{i+1}$ be the associated graded Lie algebra. It is generated by $G_1$. For $2\le i\le s-2$ the bracket gives a nonzero map from $G_1$ to the line of linear maps from $G_i$ to $G_{i+1}$. Let $x\in G_1$ be outside the kernels of these maps, and let $x,y$ be a basis of $G_1$. Put $e_2=y$ and $e_{i+1}=[x,e_i]$.
Then $e_{i+1}$ spans $G_i$ for $2\le i\le s-1$, and $G_s$ has the basis $e_{s+1}=[x,e_s]$, $z=[y,e_s]$.

For $2\le i\le s$ put $v_i=[e_i,e_{s+2-i}]\in G_s$, so $v_2=z$. For $2\le i\le s-1$ the element $[e_i,e_{s+1-i}]$ is in $G_{s-1}=\C e_s$. We apply $\ad x$ to it and get $v_{i+1}+v_i\in\C e_{s+1}$. Hence $v_i=(-1)^iz+a_ie_{s+1}$ with numbers $a_i$.
If $s$ is even, then $v_i=0$ for $i=(s+2)/2$, a contradiction. So $s$ is odd.

Let $s<c$. We claim that $q(u)=[u,[u,e_s]]\in G_{s+1}$ is not zero for all $u\in G_1$. Suppose that it is. Then $[x,e_{s+1}]=0$, $[y,z]=0$ and $[x,z]+[y,e_{s+1}]=0$. For $2\le i\le s+1$ put $u_i=[e_i,e_{s+3-i}]\in G_{s+1}$. We apply $\ad x$ to $v_i$ and get $u_i+u_{i+1}=(-1)^i[x,z]$ for $2\le i\le s$.
So $(-1)^iu_i=u_2-(i-2)[x,z]$. For $i=(s+3)/2$ we have $u_i=0$, and therefore $[y,e_{s+1}]=u_2=\frac{s-1}2[x,z]$. Hence $\frac{s+1}2[x,z]=0$, and all four brackets of $x,y$ with $e_{s+1},z$ are zero. Then $G_{s+1}=[G_1,G_s]=0$, a contradiction.

The line spanned by $e_s$ in $G_{s-1}$ does not depend on $x$ and $y$. So we can choose $x$ such that also $q(x)\ne0$ if $s<c$, and such that $x$ is outside the kernels of the nonzero maps from $G_1$ to the lines of linear maps from $G_i$ to $G_{i+1}$ for $s<i<c$.
We lift $x$ and $y$ to $\g$ and put $e_{i+1}=[x,e_i]$ in $\g$. Then $e_{i+1}\in\ga_i$ for $i\ge2$, its class in $G_i$ is not zero for $2\le i\le c$, and it spans $G_i$ if $i\ne s$. Moreover $e_{m+1}\in\ga_{c+1}=0$. So we have a chain of length $m$.

We have $TF_{s+1}=F_{s+2}=\ga_{s+1}\supseteq T\ga_s$ and $\dim\ga_s=\dim F_{s+1}+1$. So there is $z\in\ga_s\setminus F_{s+1}$ with $Tz=0$. This gives (i) and $[x,z]=0$. By (i) we have $[y,e_3]\in\ga_3=F_4+\C z$. We subtract a multiple of $x$ from $y$ and get (iii). This changes neither $T$ nor $e_3,\dots,e_m$ nor $z$.
We have $[z,y]\in\ga_{s+1}=F_{s+2}$, and \eqref{eq:P} gives (ii).

Let $\zeta_{ij}$ be the coefficient of $z$ in $[e_i,e_j]$. The image of $T$ is $F_3$ and has no component at $z$. So $\zeta_{i+1,j}=-\zeta_{i,j+1}$ for $i,j\ge2$, where $\zeta_{i,m+1}=0$. Hence $\zeta_{ij}=(-1)^if_{i+j}$ for some numbers $f_l$. They are zero for even $l$ by antisymmetry.
For $l\ge m+2$ we have $f_l=0$ because $e_m\in\ga_c$ is central. For $s+2<l\le m+1$ we have $[y,e_{l-2}]\in\ga_{l-2}=F_{l-1}$, so $f_l=0$.
Finally $\ga_s=[x,\ga_{s-1}]+[y,\ga_{s-1}]+\ga_{s+1}$ and $\ga_{s-1}=\C e_s+\ga_s$, so $z$ is a combination of $[x,e_s]=e_{s+1}$, $[y,e_s]$ and an element of $\ga_{s+1}=F_{s+2}$. Hence $f_{s+2}\ne0$. We multiply $z$ by this number and get $f_{s+2}=1$.
\end{proof}

Since $[\ga_i,\ga_j]\subseteq\ga_{i+j}$, we have $[e_i,e_j]\in F_{i+j-1}+\C z$ for all $i,j\ge2$. So
\begin{equation}\label{eq:twogen}
 [e_i,e_{i+1}]=(-1)^if_{2i+1}z+\sum_lc_{i,l}\,e_l ,\qquad l\ge5\text{ for }i=2,\quad l\ge2i\text{ for }i\ge3 .
\end{equation}
Let $Y_s$ be the set of all laws in the basis $x,y,e_3,\dots,e_m,z$ with $[x,e_i]=e_{i+1}$, $[x,z]=0$, with (ii) and \eqref{eq:twogen}, and with the other brackets given by \eqref{eq:shift}. The parameters are $c_{i,l}$, $P_s,\dots,P_{m-2}$ and $f_5,f_7,\dots,f_s$.
Put $z$ between $e_{s+1}$ and $e_{s+2}$. Then the bracket of two basis vectors is a combination of later basis vectors. Indeed $[z,e_i]\in F_{s+2}$ and even in $F_{i+s}$, and $z$ occurs in $[e_i,e_j]$ only for $i+j\le s+2$. So all laws in $Y_s$ are nilpotent.

We need two smaller families.
\begin{itemize}
\item Let $s=3$. Then $f_5=1$. By Lemma~\ref{lem:leading}(b) we have $P_3=0$ and $c_{i,2i}=0$ if $2i+1\le m$. Let $Y_3'\subseteq Y_3$ be defined by these equations.
\item Let $s=c=m-1$. Then $m$ is even, $P=0$ and $z$ is central. The quotient $\g/\C z$ has the chain as a basis and satisfies case (a) of Lemma~\ref{lem:leading}. So $c_{i,2i}=0$ if $2i+1\le m$. For $i=m/2$ put $a=(-1)^ic_{i,m}$. We replace $z$ by $z+ae_m$, and $f_5,\dots,f_{s}$ stay the same.
This changes $c_{j,m}$ for $j<i$, and now $c_{i,2i}=0$ for $i=m/2$ as well. Let $Y_s'\subseteq Y_s$ be defined by $c_{i,2i}=0$ for all $i\ge3$.
\end{itemize}

\begin{lemma}\label{lem:twogenbases}
Let $\mu$ have two generators and class $n-2$, and let $w_s=2$. If $\mu\in Y_s$, then $\dim T_{Y_s}(\mu)\le2n$. If $s=c$ and $\mu\in Y'_s$, then $\dim T_{Y'_s}(\mu)\le2n-1$.
\end{lemma}
\begin{proof}
Consider a basis $x,y,e_3,\dots,e_m,z$ in which $\mu$ has structure constants in $Y_s$. The chain is determined by $x$ and $y$. By \eqref{eq:twogen} and $f_{s+2}=1$ we have $e_{i+1}\in\ga_i$ and $z\in\ga_s$. Comparing dimensions we see that (i) holds for this basis.

Let $s\ge5$. Then $[y,e_3]\in\ga_4$ by \eqref{eq:twogen}, so $[y,\ga_2]\subseteq\ga_4$. As before, $y$ is in a fixed proper linear subspace. So the pairs $(x,y)$ form a set of dimension at most $2n-1$.
Let $s=3$. Then $[y,e_3]\in z+F_5$, so $[x,[y,[x,y]]]\in F_6=\ga_5$. If we replace $y$ by $y+ax$ with $a\ne0$, then this element changes by $a[x,[x,[x,y]]]=ae_5\notin\ga_5$. So for fixed $x$ every line $y+\C x$ contains at most one admissible $y$, and the admissible $y$ form a set of dimension at most $n-1$. Again the pairs $(x,y)$ form a set of dimension at most $2n-1$.

For given $x$ and $y$, the element $z$ is in $\ga_s\cap\ker\ad x=\langle z,e_m\rangle$, and $f_{s+2}=1$ determines it up to a multiple of $e_m$. This proves the first bound. If $s=c$ and the structure constants are in $Y'_s$, then by \eqref{eq:shift} the coefficients of $e_m$ in $[e_i,e_j]$ for $i+j=m+1$ are $\pm c_{m/2,m}=0$, because the coefficients of $e_{m-1}$ in $[e_i,e_j]$ for $i+j=m$ are zero. So $[y,e_{m-1}]=z$, and $z$ is determined by $x$ and $y$.
\end{proof}

\begin{proposition}\label{prop:twogen}
Let $n\in\{9,10,11\}$. No law with two generators and class $n-2$ has an open orbit in $N_n$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:der}, $\dim\Der\mu\ge n+2$. We use Lemma~\ref{lem:tablecount} with $Y'_3$ for $s=3$, with $Y_s$ for $5\le s<c$, and with $Y'_s$ for $s=c$. By Lemma~\ref{lem:twogenbases} it is enough that $N-k>n-2$ for $s<c$ and $N-k>n-3$ for $s=c$.
Since $s$ is odd and $3\le s\le n-2$, the cases are $s=3,5,7$ for $n=9$ and $n=10$, and $s=3,5,7,9$ for $n=11$. They are in Table~\ref{tab:lines}.
\end{proof}

In dimension eight we have $s=3$ or $s=5$, and $m=7$. The bound $n+2$ for $\dim\Der\mu$ does not suffice.

\begin{proposition}\label{prop:212111}
No law of type $212111$ has an open orbit in $N_8$.
\end{proposition}
\begin{proof}
Let $\mu\in Y'_3$. We write $c_{2,5}=A$, $c_{2,6}=B$, $c_{2,7}=C$ and $c_{3,7}=D$. By \eqref{eq:shift} the brackets of $\mu$ other than those with $x$ are
\begin{gather*}
 [y,e_3]=z+Ae_5+Be_6+Ce_7,\quad [y,e_4]=Ae_6+Be_7,\quad [y,e_5]=(A-D)e_7,\quad [e_3,e_4]=De_7,\\
 [z,y]=P_4e_6+P_5e_7,\quad [z,e_3]=P_4e_7 .
\end{gather*}
All Jacobi sums are zero, so $N=6$ and $k=0$. We show that $\dim\Der\mu\ge12$. Then $2n-\dim\Der\mu\le4<6$, and the proposition follows from Lemmas~\ref{lem:tablecount} and~\ref{lem:twogenbases}.

The following six linear maps are derivations. Basis vectors that are not mentioned go to $0$.
\begin{align*}
 L_1:&\quad x\mapsto z,\quad e_3\mapsto P_4e_6+P_5e_7,\quad e_4\mapsto2P_4e_7;\\
 L_2:&\quad y\mapsto z,\quad z\mapsto P_4e_7;\\
 L_3:&\quad e_i\mapsto e_{i+2}\ (2\le i\le5),\quad z\mapsto-2De_7;\\
 L_{1+j}:&\quad e_i\mapsto e_{i+j}\ (2\le i\le7-j)\qquad\text{for }j=3,4,5.
\end{align*}
For $L_1$ the rule on $(x,y)$ reads $L_1e_3=[z,y]$, the rule on $(x,e_3)$ reads $L_1e_4=[z,e_3]+[x,L_1e_3]$, and the rest is clear. For the others the rule holds on all pairs with $x$, since the maps commute with $\ad x$. On $(y,e_3)$ it reads $P_4e_7=[z,e_3]$ for $L_2$.
For $L_3$ the two sides are $-2De_7+Ae_7$ and $[e_4,e_3]+[y,e_5]=-De_7+(A-D)e_7$. For $j\ge3$ both sides are $0$. On all other pairs both sides are zero.

Let $L=\sum a_iL_i$ be equal to $\ad u$. Then $Lx=a_1z$ is in $[\g,x]=F_3$, so $a_1=0$ and $u\in\ker\ad x=\langle x,z,e_7\rangle$. Since $Ly$ has no component at $e_3$, we get $u\in\langle z,e_7\rangle$. Hence $L$ is a multiple of $\ad z$.
The center of $\mu$ is contained in $\ker\ad x$, and $ax+bz+ce_7$ maps $y$ to $ae_3+b(P_4e_6+P_5e_7)$. So the center is $\langle e_7\rangle$ if $P\ne0$ and $\langle z,e_7\rangle$ if $P=0$. In the first case $\dim\Der\mu\ge7+6-1=12$. In the second case $\ad z=0$ and $\dim\Der\mu\ge6+6=12$.
\end{proof}

\begin{proposition}\label{prop:211121}
No law of type $211121$ has an open orbit in $N_8$.
\end{proposition}
\begin{proof}
Let $\g$ have this type. We use the basis of Lemma~\ref{lem:doublelayer} with $s=5$ and $m=7$. Put $f=f_5$ and $\beta=-c_{3,6}$. We have $[e_3,e_4]=-z-\beta e_6+c_{3,7}e_7$. We replace $z$ by $z-c_{3,7}e_7$. Then $c_{3,7}$ becomes $0$, and only $c_{2,7}$ changes besides it. Now put $v=z+\beta e_6$ and $B'=c_{2,6}-f\beta$. With $A=c_{2,5}$, $B=c_{2,6}$ and $C=c_{2,7}$ we get from \eqref{eq:shift}
\begin{equation}\label{eq:211121}
\begin{gathered}
 [x,v]=\beta e_7,\quad [y,e_3]=fv+Ae_5+B'e_6+Ce_7,\quad [y,e_4]=Ae_6+Be_7,\\
 [y,e_5]=v+Ae_7,\quad [e_3,e_4]=-v,\quad [y,e_6]=2\beta e_7,\quad [e_3,e_5]=-\beta e_7 .
\end{gathered}
\end{equation}
Here $P=P_5t^5$. In the Jacobi sum of $y,e_3,e_4$ we have $[[y,e_3],e_4]=0$ and $[[e_4,y],e_3]=0$, so $[v,y]=-[[e_3,e_4],y]=0$. Hence $v$ commutes with $y$, and $P_5=2\beta^2$. So \eqref{eq:211121} and $[x,e_i]=e_{i+1}$ are all brackets.

Conversely, for all $A,B,C,f,\beta\in\C$ and $B'=B-f\beta$ these brackets define a Lie algebra. The Jacobi sums that contain $x$ vanish by construction, $v$ and $e_7$ commute with $e_2,\dots,e_7$, and a Jacobi sum of three of the vectors $y,e_3,\dots,e_6$ can only be different from zero for $y,e_3,e_4$, where it vanishes. It is nilpotent, since in the order $x,y,e_3,\dots,e_6,v,e_7$ brackets go to later vectors.
In the basis with $z=v-\beta e_6$ these laws form a closed subset $Y''$ of $N_8$ that is isomorphic to $\C^5$, with coordinates $A,B,C,f,\beta$.

Suppose that the orbit $O$ of $\g$ is open in $N_8$. Then $O\cap Y''$ is open in $Y''$ and not empty. So $O$ contains a law $\mu_0\in Y''$ with $\beta\ne0$. We deform it. Let $\mathfrak a=\langle y,e_3,\dots,e_7,v\rangle$. This is an ideal of $\mu_0$. Let $S\colon\mathfrak a\to\mathfrak a$ be the linear map
\begin{gather*}
 y\mapsto2B'e_4,\quad e_3\mapsto Ae_4,\quad e_4\mapsto2Ae_5,\quad e_5\mapsto Ae_6-Be_7,\\
 e_6\mapsto2v+2Ae_7,\quad v\mapsto2A\beta e_7,\quad e_7\mapsto0 .
\end{gather*}
It is a derivation of $\mathfrak a$. On $(y,e_3)$ the rule requires that
\[ 2fA\beta e_7+A(Ae_6-Be_7)+B'(2v+2Ae_7)=2B'[e_4,e_3]+A[y,e_4]=2B'v+A^2e_6+ABe_7 . \]
This holds since $2A(f\beta-B+B')=0$. On $(y,e_4)$ both sides are $2Av+2A^2e_7$. On $(y,e_5)$ both sides are $2A\beta e_7$. On $(e_3,e_4)$ both sides are $-2A\beta e_7$. On all other pairs both sides are zero.

Let $\mu_t$ be the law in which $\mathfrak a$ is an ideal with the same brackets as before and $x$ acts on $\mathfrak a$ by $\ad_{\mu_0}x+tS$. This is a Lie algebra, and it is nilpotent because in the order $x,y,e_3,\dots,e_6,v,e_7$ brackets still go to later vectors. Put $D_t=\ad_{\mu_0}x+tS$ and $\kappa=(1+tA)^2(1+2tA)$. Then
\begin{align*}
 D_ty&=e_3+2tB'e_4,\qquad D_t^4y\in\kappa e_6+\langle v,e_7\rangle,\\
 D_t^5y&\in2t\kappa v+\C e_7,\qquad D_t^6y=2t\kappa\beta(1+2tA)e_7 .
\end{align*}
For small $t\ne0$ the last vector is not zero. So $\mu_t$ has class at least $7$, while $\mu_0$ has class $6$. By Lemma~\ref{lem:edit} the orbit of $\mu_0$ is not open. This is a contradiction.
\end{proof}

The program \texttt{lines.py} also checks the brackets, the derivations and the formula for $D_t^6y$ in the last two proofs as polynomial identities.

\subsection{Three or more generators}

Let $\g$ have type $(r,1^{n-r})$ with $r\ge3$ and class $c=n-r+1\ge5$. Put $p=r-2$ and $m=c+1$, so $n=m+p$ and $m\ge6$. We write $V=\ga_2$.

\begin{lemma}\label{lem:radical}
There is a basis $x=e_1,\ y=e_2,\ e_3,\dots,e_m,\ z_1,\dots,z_p$ of $\g$ such that $x,y,e_3,\dots,e_m$ is a chain, $\ga_i=F_{i+1}$ for $i\ge2$, $[y,e_3]\in F_5$, $[e_i,e_j]\in F_{i+j}$ for $i,j\ge2$ with $5\le i+j\le m$, and
\[ [x,z_a]=0,\qquad [z_a,e_i]=P_a(T)e_i\ (i\ge2),\qquad [z_a,z_b]=\omega_{ab}e_m \]
with polynomials $P_a=\sum_{j=2}^{m-2}P_{a,j}t^j$ and numbers $\omega_{ab}=-\omega_{ba}$.
\end{lemma}
\begin{proof}
Let $G_i=\ga_i/\ga_{i+1}$. The bracket defines an alternating form $b$ on $G_1$ with values in the line $G_2$, and a linear map $\varphi$ from $G_1$ to the line of linear maps from $G_2$ to $G_3$. Both are not zero. We identify the two lines with $\C$, where $G_2$ is identified with $\C$ by a basis vector $g_2$. The Jacobi identity gives
$b(u,u')\varphi(u'')+b(u',u'')\varphi(u)+b(u'',u)\varphi(u')=0$, that is, $b\wedge\varphi=0$. Hence $b=\varphi\wedge\psi$ with a linear form $\psi$. So $b$ has rank two, and its radical $R=\ker\varphi\cap\ker\psi$ has dimension $p$.

We have $[R,G_i]=0$ in the associated graded algebra for all $i\ge1$. For $i=1$ this is the definition of $R$, and for $i=2$ it holds since $R\subseteq\ker\varphi$. If it holds for $i\geq 2$, then for $u\in R$, $a\in G_1$ and $g\in G_i$ we have $[u,[a,g]]=[[u,a],g]+[a,[u,g]]=0$, so it holds for $i+1$.

Choose $x\in\g$ outside the kernels of the nonzero maps from $G_1$ to the lines of linear maps from $G_i$ to $G_{i+1}$, for $2\le i<c$. Choose $y$ with $b(x,y)=1$ and put $e_{i+1}=[x,e_i]$ for $i\ge2$. Then $e_{i+1}$ spans $\ga_i$ modulo $\ga_{i+1}$, so $\ga_i=F_{i+1}$ for $i\ge2$, and we have a chain of length $m$. As before, we subtract a multiple of $x$ from $y$ and get $[y,e_3]\in F_5$.
The chain spans a subalgebra. It satisfies case (a) of Lemma~\ref{lem:leading}. This gives the inclusions for $[e_i,e_j]$.

Let $\hat R=\{u\in\g:[u,\g]\subseteq\ga_3\}$. This is the preimage of $R$, and it contains $V$. We have $[x,\hat R]\subseteq\ga_3=[x,V]$. So $\hat R=V+(\hat R\cap\ker\ad x)$, and we can choose $z_1,\dots,z_p\in\hat R\cap\ker\ad x$ that form a basis of $\hat R$ modulo $V$. Since $x,y$ are a basis of $\g$ modulo $\hat R$, we have a basis of $\g$. We have $[z_a,y]\in\ga_3=F_4$, and \eqref{eq:P} gives the formula for $[z_a,e_i]$.
Finally $[z_a,z_b]$ is in $V$ and commutes with $x$, so it is a multiple of $e_m$.
\end{proof}

\begin{lemma}\label{lem:P2}
If $P_{a,2}\ne0$ for some $a$, then $V$ is abelian.
\end{lemma}
\begin{proof}
Write $P_a=\sum_jq_jt^j$ with $q_2\ne0$. For $k\ge6$ let $W_k$ be the span of all $[e_i,e_j]$ with $i,j\ge3$ and $i+j\ge k$. Let $i,j\ge2$. Since $T$ is a derivation, $T^l[e_i,e_j]=\sum_h\binom lh[T^he_i,T^{l-h}e_j]$. The map $\ad z_a$ is a derivation and equals $P_a(T)$ on $F_2$. So
\[ \sum_{l\ge2}q_l\sum_{0<h<l}\binom lh[e_{i+h},e_{j+l-h}]=0 . \]
The term with $l=2$ is $2q_2[e_{i+1},e_{j+1}]$, and the terms with $l\ge3$ are in $W_{i+j+3}$. Hence $W_k\subseteq W_{k+1}$ for all $k\ge6$. Since $W_k=0$ for large $k$, we get $[V,V]=W_6=0$.
\end{proof}

If $V$ is abelian and $n\ge7$, then the orbit of $\g$ is not open by Theorem~\ref{thm:metabelian}. So we may assume that $P_{a,2}=0$ for all $a$.

\begin{lemma}\label{lem:edits}
Let $r\ge4$, and suppose that the orbit of $\g$ is open in $N_n$. Then no nontrivial linear combination of $P_1,\dots,P_p$ is in the span of $t^{m-3}$ and $t^{m-2}$.
\end{lemma}
\begin{proof}
Suppose that there is such a combination. We change the basis of $\langle z_1,\dots,z_p\rangle$ and may assume that $P_1=at^{m-3}+a't^{m-2}$. We write $z=z_1$.

Let first $a=0$. Then $[z,u]=\lambda(u)e_m$ for all $u\in\g$, where $\lambda$ is a linear form on $\g$ that vanishes on $V$, $x$ and $z$. If $\lambda=0$, we replace $\lambda$ in the following by any nonzero linear form that vanishes on $V$ and $z$. The linear forms on $\g/V$ that vanish on $z$ form a space of dimension $r-1\ge3$. The form $b=\varphi\wedge\psi$ in the proof of Lemma~\ref{lem:radical} is built from two elements of this space.
We choose a third element $\lambda'$ of this space such that $\theta=\lambda\wedge\lambda'$ is not zero and not a multiple of $b$. If $\lambda\in\langle\varphi,\psi\rangle$, we take $\lambda'\notin\langle\varphi,\psi\rangle$. Otherwise we take $\lambda'=\varphi$. Define
\[ \mu_t(u,u')=[u,u']+t\,\theta(u,u')\,z . \]
The form $\theta$ vanishes if one argument is in $V+\C z$. So the Jacobi sum of $\mu_t$ on $u,u',u''$ is the cyclic sum of $t\,\theta(u,u')[z,u'']$. This is a multiple of $(\theta\wedge\lambda)(u,u',u'')e_m=0$ if $[z,\g]\ne0$, and it is zero if $[z,\g]=0$. So $\mu_t$ is a law.
We have $\mu_t(\g,\g)\subseteq V+\C z$, and brackets with elements of $V+\C z$ are the same for $\mu_t$ and $\mu_0$. So $\mu_t(\g,\mu_t(\g,\g))\subseteq\ga_3$, and $\mu_t$ is nilpotent. The derived ideal of $\mu_t$ contains $[\g,V]=\ga_3$. The class of $e_3$ in $G_2$ is $b(x,y)g_2=g_2$. So modulo $\ga_3$ the derived ideal is spanned by the elements $b(u,u')e_3+t\theta(u,u')z$. For $t\ne0$ these span a plane, since $b$ and $\theta$ are linearly independent.
So the derived ideal of $\mu_t$ has dimension $1+\dim V$. By Lemma~\ref{lem:edit} the orbit of $\mu_0=\g$ is not open, a contradiction.

Let now $a\ne0$. We may assume that $a=1$. Put $\mathfrak b=\langle x,z_1,\dots,z_p\rangle+V$. This is an ideal of codimension one, and $\g=\C y+\mathfrak b$. By $P_1=t^{m-3}+a't^{m-2}$ we have $[z,e_3]=e_m$ and $[z,e_i]=0$ for $i\ge4$. So $[z,u]=\lambda(u)e_m$ for $u\in\mathfrak b$, where $\lambda$ is a linear form on $\mathfrak b$ with $\lambda(e_3)=1$, $\lambda(F_4)=0$, $\lambda(x)=0$ and $\lambda(z)=0$. Let $S\colon\mathfrak b\to\mathfrak b$ be the map $u\mapsto\lambda(u)z$.
It is a derivation of $\mathfrak b$. Indeed $[\mathfrak b,\mathfrak b]\subseteq F_4$, so $S[u,u']=0$, and $[Su,u']+[u,Su']=(\lambda(u)\lambda(u')-\lambda(u')\lambda(u))e_m=0$.
Let $\mu_t$ be the law in which $\mathfrak b$ is an ideal with the same brackets and $y$ acts on $\mathfrak b$ by $\ad y+tS$. In the order $y,x,e_3,z_2,\dots,z_p,z_1,e_4,\dots,e_m$ the bracket of two basis vectors is a combination of later ones. So $\mu_t$ is nilpotent.
The brackets with $x$ show that the derived ideal of $\mu_t$ contains $V$. It also contains $[y,e_3]+tz$. So for $t\ne0$ its dimension is at least $1+\dim V$, and the orbit of $\mu_0=\g$ is not open by Lemma~\ref{lem:edit}, a contradiction.
\end{proof}

\begin{proposition}\label{prop:extended}
Let $8\le n\le11$ and $r\ge3$, and let $c=n-r+1\ge5$. No law of type $(r,1^{n-r})$ has an open orbit in $N_n$, except possibly if $(r,n)=(3,8)$.
\end{proposition}
\begin{proof}
Suppose that $\g$ has an open orbit. We have seen that $P_{a,2}=0$ for all $a$.

Let $r\ge4$. By Lemma~\ref{lem:edits} the polynomials $P_1,\dots,P_p$ are linearly independent modulo $\langle t^{m-3},t^{m-2}\rangle$. They are in $\langle t^3,\dots,t^{m-2}\rangle$. So $p\le m-6$. With $p\ge2$ and $m+p=n\le11$ this leaves $(m,p)=(8,2)$ and $(9,2)$, that is, the types $(4,1^6)$ and $(4,1^7)$.
Let $r=3$ and $n\ge9$. Then $p=1$ and $m=n-1\in\{8,9,10\}$.

In these five cases let $Y$ be the set of all laws with $[x,e_i]=e_{i+1}$, with $[e_i,e_{i+1}]$ as in the family for the type $(2,1^{m-2})$ with $n$ replaced by $m$, and with the brackets of $z_1,\dots,z_p$ as in Lemma~\ref{lem:radical} with $P_{a,2}=0$. The parameters are the $c_{i,l}$, the $P_{a,j}$ with $3\le j\le m-2$, and the $\omega_{ab}$ with $a<b$.
In the order $x,y,z_1,\dots,z_p,e_3,\dots,e_m$ brackets go to later vectors, so the laws are nilpotent. By Lemmas~\ref{lem:radical} and~\ref{lem:P2} we may assume that $\g=\mu\in Y$.

Consider a basis in which $\mu$ has structure constants in $Y$. It is determined by $x,y,z_1,\dots,z_p$. As before, $y$ is in the proper subspace of all $u$ with $[u,\ga_2]\subseteq\ga_4$. The $z_a$ are in the space $\hat R\cap\ker\ad x$, where $\hat R=\{u:[u,\g]\subseteq\ga_3\}=\langle z_1,\dots,z_p\rangle+V$.
This intersection is $\langle z_1,\dots,z_p,e_m\rangle$. So for given $x$ the $z_a$ form a set of dimension at most $p(p+1)$, and $\dim T_Y(\mu)\le 2n-1+p(p+1)$. By Proposition~\ref{prop:der}, $\dim\Der\mu\ge n+p+1$.
By Lemma~\ref{lem:tablecount} it is enough that $N-k>n-2+p^2$. The values are in Table~\ref{tab:lines}.
\end{proof}

\begin{proposition}\label{prop:311111}
No law of type $311111$ has an open orbit in $N_8$.
\end{proposition}
\begin{proof}
Suppose that $\g$ has this type and an open orbit $O$. Here $p=1$ and $m=7$. We write $z=z_1$ and $P=P_1$. As before, $P=P_3t^3+P_4t^4+P_5t^5$. By Lemma~\ref{lem:radical} and \eqref{eq:shift} the brackets of $e_2,\dots,e_7$ are
\[ [y,e_3]=Ae_5+Be_6+Ce_7,\quad [y,e_4]=Ae_6+Be_7,\quad [y,e_5]=(A-D)e_7,\quad [e_3,e_4]=De_7 . \]
Conversely, for all values of $A,B,C,D,P_3,P_4,P_5$ these brackets, $[x,e_i]=e_{i+1}$, $[x,z]=0$ and $[z,e_i]=P(T)e_i$ define a nilpotent Lie algebra. The Jacobi sums with $x$ vanish by construction. In the sum of $z,y,e_3$ we have $P(T)[y,e_3]=0$, and $[P(T)y,e_3]+[y,P(T)e_3]$ is a combination of $[e_i,e_3]$ and $[y,e_{i+1}]$ with $i\ge5$, which are all zero. In the other sums every term is zero. The program \texttt{lines.py} checks this as well. Each such law has type $311111$. The laws form a closed set $Y\subseteq N_8$ that is isomorphic to $\C^7$.

The set $O\cap Y$ is open in $Y$ and not empty. So it contains a law $\mu$ with $AD\ne0$. It also contains a law $\mu'$ that has the same parameters except for a different value $A'$ of $A$. We show that $A/D$ is determined by the isomorphism class. This is a contradiction.

Let $x',y',e'_3,\dots,e'_7,z'$ be a basis of $\mu$ in which $\mu$ has the structure constants of a law in $Y$ with the values $A',D'$ of the first and the fourth parameter. Then $\ga_i=\langle e'_{i+1},\dots,e'_7\rangle$ for $i\ge2$. We have $[y',e_3']\in\ga_4$, so $y'$ is in the space $\{u:[u,\ga_2]\subseteq\ga_4\}=\langle y,z\rangle+V$. Hence
\[ x'\in ax+a'y+a''z+V,\qquad y'\in\beta y+\beta'z+V \]
with numbers $a,a',a'',\beta,\beta'$. We have $[y,F_i]\subseteq F_{i+2}$ for $i\ge3$, $[z,F_i]\subseteq F_{i+3}$ for $i\ge2$ and $[V,V]\subseteq F_7$. So $e'_3=[x',y']\in a\beta e_3+F_4$, and by induction $e'_i\in a^{i-2}\beta e_i+F_{i+1}$ for $3\le i\le7$. In particular $a\beta\ne0$.
From these inclusions we get
\[ [y',e_3']\in a\beta^2Ae_5+F_6,\qquad [e_3',e_4']=a^3\beta^2De_7 . \]
For the second formula recall that $[e_i,e_j]=0$ for $i,j\ge3$ unless $\{i,j\}=\{3,4\}$. On the other hand $[y',e'_3]\in A'e'_5+F_6$ and $[e'_3,e'_4]=D'e'_7$. With $e_5'\in a^3\beta e_5+F_6$ and $e_7'=a^5\beta e_7$ we obtain $A'=a^{-2}\beta A$ and $D'=a^{-2}\beta D$. So $A'/D'=A/D$.
\end{proof}

\subsection{Summary}

\begin{theorem}\label{thm:lines}
Let $n\in\{8,9,10,11\}$. No law of one of the following types has an open orbit in $N_n$.
\begin{itemize}
\item[(1)] The type of class $n-1$, that is $2111111$, $21111111$, $211111111$ and $2111111111$.
\item[(2)] All types of class $n-2$. These are $(3,1^{n-3})$, that is $311111$, $3111111$, $31111111$ and $311111111$, and the types with two generators. The types in the second and third column of the following table contain all those with two generators. For the types in the third column there is no Lie algebra.
\begin{center}
\begin{tabular}{@{}rll@{}}
\toprule
$n$&types of Lie algebras&no Lie algebra\\
\midrule
$8$&$212111$, $211121$&$211211$, $211112$\\
$9$&$2121111$, $2111211$, $2111112$&$2112111$, $2111121$\\
$10$&$21211111$, $21112111$, $21111121$&$21121111$, $21111211$, $21111112$\\
$11$&$212111111$, $211121111$, $211111211$, $211111112$&$211211111$, $211112111$, $211111121$\\
\bottomrule
\end{tabular}
\end{center}
\item[(3)] All types $(r,1^{n-r})$ with $r\ge4$ and class at least $5$. These are $41111$ for $n=8$; $51111$ and $411111$ for $n=9$; $61111$, $511111$ and $4111111$ for $n=10$; $71111$, $611111$, $5111111$ and $41111111$ for $n=11$.
\end{itemize}
\end{theorem}
\begin{proof}
Part (1) is Proposition~\ref{prop:filiform}. A type of class $n-2$ has $w_1+\dots+w_{n-2}=n$, so it is $(3,1^{n-3})$, or $w_1=2$ and exactly one later number is $2$. The type $(3,1^{n-3})$ is excluded by Proposition~\ref{prop:311111} for $n=8$ and by Proposition~\ref{prop:extended} for $n\ge9$.
Let $w_1=2$ and $w_s=2$. By Lemma~\ref{lem:doublelayer} there is no such Lie algebra if $s$ is even. If $s$ is odd, we use Propositions~\ref{prop:212111} and~\ref{prop:211121} for $n=8$ and Proposition~\ref{prop:twogen} for $n\ge9$. Part (3) is Proposition~\ref{prop:extended}.
\end{proof}
\section{Class five}\label{sec:five}

This section treats the types $w=(w_1,\dots,w_5)$ of class five with $8\le n\le11$ that are left in Section~\ref{sec:types}, except $(r,1,1,1,1)$ with $r\ge4$. The exceptions are treated in Section~\ref{sec:lines}. There are $104$ types, and one argument works for all of them.
We choose a general element $x$ of the algebra and a basis that is adapted to $\ad x$. The set of all such bases has a dimension that we can compute exactly. The laws in such bases form an algebraic set $S$. A program divides $S$ into pieces. It solves the Jacobi equations on each piece or finds that the dimension of the piece is too large for an open orbit.
The pieces on which everything is solved are excluded by comparing tangent spaces.

Some of the $104$ sequences are types of no Lie algebra. We do not have to know which ones, because the argument covers them as well.

\subsection{Strings}\label{sub:s5strings}

Let $\g$ be a nilpotent Lie algebra of type $w$ and class five. Put $L_i=\ga_i/\ga_{i+1}$ and $L=L_1\oplus\dots\oplus L_5$. This is a graded Lie algebra, it is generated by $L_1$, and $\dim L_i=w_i$.
For $x\in\g\setminus\ga_2$ let $X\colon L\to L$ be the bracket with the class of $x$ in $L_1$. It maps $L_i$ to $L_{i+1}$. We write $X$ also for $\ad x$ on $\g$.

A \emph{string} of start $s$ and length $l$ is a sequence $u,Xu,\dots,X^{l-1}u$ of nonzero elements with $u\in L_s$ and $X^lu=0$. As $X$ is a nilpotent graded map, $L$ has a basis that is a union of strings. The numbers $m(s,l)$ of strings of start $s$ and length $l$ depend only on the ranks of the maps $X^k\colon L_i\to L_{i+k}$.
The class of $x$ is itself a string of start $1$ and length $1$, and it can be taken as one of the strings of the basis, since $Xx=0$ and nothing is mapped to $L_1$. We leave this string out. The multiset $J$ of the pairs $(s,l)$ of all other strings is the \emph{string type} of $x$.

The ranks of the maps $X^k\colon L_i\to L_{i+k}$ are all maximal for $x$ in a nonempty open subset $\Omega$ of $\g$. So all $x\in\Omega$ have the same string type. We call it the string type of $\g$. An element $x\notin\ga_2$ belongs to $\Omega$ if and only if its string type is the string type of $\g$.

\begin{lemma}\label{lem:s5strings}
Let $J$ be the string type of $\g$, and suppose that $w_2=1$ or $w_3\le2$ or $w_4=1$. Then the following hold.
\begin{itemize}
\item[(a)] If $w_2\ge2$, then $J$ contains at least two strings $(1,l)$ with $l\ge2$.
\item[(b)] Either $(1,5)\in J$, or $w_4\ge2$ and $(1,4)\in J$.
\item[(c)] $J$ contains a string $(s,l)$ with $s+l=6$ and $l\ge2$.
\end{itemize}
\end{lemma}

All $104$ types satisfy the hypothesis. For the proof we need a statement about $L_4$.

\begin{lemma}\label{lem:s5chain}
Let $\varphi\colon L_4\to\C$ be a nonzero linear map with $\varphi([v,[v,[v,u]]])=0$ for all $v,u\in L_1$. Then $w_2\ge2$, $w_3\ge3$ and $w_4\ge2$.
\end{lemma}
\begin{proof}
For $v,u\in L_1$ and $b\in L_2$ put $\varphi(v,u,b)=\varphi([v,[u,b]])$. Then
\begin{equation}\label{eq:s5psi}
 \varphi(v,u,b)-\varphi(u,v,b)=\varphi([[v,u],b]).
\end{equation}

\emph{Step 1: $\varphi$ is not zero on $[L_2,L_2]$.} Suppose that it is. Then $\varphi(v,u,b)$ is symmetric in $v,u$. Write $\Phi(vu|pq)=\varphi(v,u,[p,q])$. This is symmetric in $v,u$ and alternating in $p,q$. By the Jacobi identity the sum of $\Phi(vu|pq)$ over the cyclic permutations of $u,p,q$ is zero.
The hypothesis is $\Phi(vv|vq)=0$. Replace $v$ by $v+tu$ and take the coefficient of $t$. This gives $2\Phi(vu|vq)+\Phi(vv|uq)=0$. Exchange $u$ and $q$ to get $2\Phi(vq|vu)-\Phi(vv|uq)=0$. The cyclic identity for $v,u,q$ with $v$ as the first argument is
\[ \Phi(vv|uq)+\Phi(vu|qv)+\Phi(vq|vu)=0 . \]
Hence $\Phi(vv|uq)=\Phi(vu|vq)-\Phi(vq|vu)=-\frac12\Phi(vv|uq)-\frac12\Phi(vv|uq)=-\Phi(vv|uq)$. So $\Phi(vv|uq)=0$ for all $v,u,q$, and $\Phi=0$ by symmetry. Since $L_4=[L_1,[L_1,[L_1,L_1]]]$, we get $\varphi=0$, a contradiction.

In particular $[L_2,L_2]\ne0$, so $w_2\ge2$.

\emph{Step 2: reduction to three generators.} Put $A(pq|st)=\varphi([[p,q],[s,t]])$ for $p,q,s,t\in L_1$. This is alternating in $p,q$ and in $s,t$, and $A(st|pq)=-A(pq|st)$. By Step 1 it is not zero. Suppose that $A(pq|ps)=0$ for all $p,q,s$. Then $A$ also changes its sign when $p$ and $s$ are exchanged in $A(pq|st)$. So it is alternating in all four arguments.
The exchange of the two pairs is an even permutation, so $A(st|pq)=A(pq|st)$ and $A=0$, a contradiction. Hence $A(pq|ps)\ne0$ for some $p,q,s$. These are linearly independent, because otherwise $[p,q]$ and $[p,s]$ are proportional. So there is a three-dimensional subspace $V\subseteq L_1$ such that $\varphi(v,u,b)$ is not identically zero for $v,u\in V$ and $b\in[V,V]$.

\emph{Step 3: the form of $\varphi$ on three generators.} Let $V$ be any such subspace, and let $F$ be the free Lie algebra on $V$, with components $F_i$. We identify $F_2$ with $\Lambda^2V$. Fix a nonzero alternating trilinear form on $V$. For $v\in V$ and $b=[p,q]$ let $|v,b|$ be its value at $(v,p,q)$. For any four vectors of $V$ we have
\begin{equation}\label{eq:s5four}
 |u,[p,q]|\,v=|v,[p,q]|\,u+|v,[q,u]|\,p+|v,[u,p]|\,q .
\end{equation}
Let $K$ be the space of all linear $\psi\colon F_4\to\C$ with $\psi([v,[v,[v,u]]])=0$ for $v,u\in V$. Step 1 uses only the Jacobi identity, so it holds for $F$. It shows that the restriction of $\psi\in K$ to $[F_2,F_2]$ is zero only for $\psi=0$. So $\dim K\le\dim\Lambda^2F_2=3$.
For a linear map $f\colon V\to\C$ consider
\[ \psi_f(v,u,b)=|u,b|f(v)-3|v,b|f(u),\qquad \psi'_f(a,b)=4\bigl(|u,b|f(v)-|v,b|f(u)\bigr)\ \text{ for }a=[v,u] . \]
We show that there is an element of $K$ with $\psi_f(v,u,b)=\psi_f([v,[u,b]])$ and $\psi'_f(a,b)=\psi_f([a,b])$.
The cyclic sum of $\psi_f(v,u,[p,q])$ over $u,p,q$ is zero by \eqref{eq:s5four}, so $\psi_f$ gives a bilinear map $V\times F_3\to\C$. Again by \eqref{eq:s5four}, $\psi'_f([v,u],[p,q])+\psi'_f([p,q],[v,u])=0$. And $\psi_f(v,u,b)-\psi_f(u,v,b)=\psi'_f([v,u],b)$.
These are the conditions for $\psi_f$ and $\psi'_f$ to define a $2$-cocycle on $F/(F_4+F_5+\cdots)$ with values in $\C$. The central extension that belongs to it is a Lie algebra, and $F$ maps to it. The restriction of this map to $F_4$ is the element we want. It is in $K$ because $|v,[v,u]|=0$.
If $f\ne0$, then $\psi'_f\neq0$. So the $\psi_f$ form a three-dimensional space, and this space is $K$.

Our $\varphi$ gives an element of $K$. So there is a linear $f\colon V\to\C$, $f\neq0$, with
\begin{align}
 \varphi(v,u,b)&=|u,b|f(v)-3|v,b|f(u),\label{eq:s5phi}\\
 \varphi([[v,u],b])&=4\bigl(|u,b|f(v)-|v,b|f(u)\bigr)\qquad(v,u\in V,\ b\in[V,V]).\label{eq:s5phib}
\end{align}
Here and below $b\in[V,V]$ stands for an element of $F_2$ and its image in $L_2$.

\emph{Step 4: $w_3\ge3$.} The map $V\to L_3^*$, $v\mapsto\varphi([v,\cdot\,])$, is injective. Indeed let $v\ne0$ be in its kernel. Then \eqref{eq:s5phi} is zero for all $u,b$. For $u=v$ we get $-2|v,b|f(v)=0$ for all $b$, so $f(v)=0$. Then $|v,b|f(u)=0$ for all $u,b$, so $f=0$, a contradiction. Hence $w_3\ge3$.

\emph{Step 5: $w_4\ge2$.} Suppose $w_4=1$. We have $[L_1,L_4]=L_5\ne0$. Choose a linear $\theta\colon L_5\to\C$, $\theta\ne0$. As $\varphi$ is an isomorphism $L_4\to\C$, there is a linear map $\xi\colon L_1\to\C$ with $\theta([v,c])=\xi(v)\varphi(c)$ for $v\in L_1$, $c\in L_4$, and $\xi\ne0$.
The three-dimensional subspaces $V$ of $L_1$ for which $\varphi$ is not identically zero as in Step 2 form a nonempty open set. The same holds for those with $\xi|_V\ne0$. So we can choose $V$ with both properties. Let $f$ be as in Step 3.
For $p,q\in V$ and $c\in L_3$ we have $\theta([[p,q],c])=\xi(p)\varphi([q,c])-\xi(q)\varphi([p,c])$.
Let $v,q,s\in V$ have $|v,[q,s]|=1$, and put $b=[v,q]$ and $b'=[v,s]$. Since $\varphi([v,[v,b']])=\varphi([v,[v,b]])=0$, equation \eqref{eq:s5phi} gives
\begin{align*}
 \theta([b,[v,b']])&=\xi(v)\varphi(q,v,b')=-3\xi(v)|q,b'|f(v)=3\xi(v)f(v),\\
 \theta([b',[v,b]])&=\xi(v)\varphi(s,v,b)=-3\xi(v)|s,b|f(v)=-3\xi(v)f(v).
\end{align*}
On the other hand, \eqref{eq:s5phib} gives $\theta([v,[b,b']])=\xi(v)\varphi([b,b'])=4\xi(v)|q,b'|f(v)=-4\xi(v)f(v)$. The Jacobi identity $[v,[b,b']]=[b,[v,b']]-[b',[v,b]]$ now says $-4\xi(v)f(v)=6\xi(v)f(v)$.
So $\xi(v)f(v)=0$ for all $v\in V$, $v\neq0$. Hence $\xi|_V=0$ or $f=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:s5strings}]
(a) The number of strings $(1,l)$ with $l\ge2$ is the rank of $X\colon L_1\to L_2$ for general $x$. Suppose that this rank is at most one for all $x\in L_1$. A linear space of matrices of rank at most one has a common image of dimension one or a common kernel of codimension at most one.
In the first case $w_2=1$. In the second case let $K$ be the kernel and $L_1=K+\C v$. Then $[L_1,K]=0$, so $L_2=[L_1,L_1]=0$, which is impossible.

(b) Suppose that $X^3L_1=0$ for general $x$, and hence for all $x$. Then $\varphi([v,[v,[v,u]]])=0$ for every linear $\varphi$ on $L_4$, and $L_4\ne0$. This contradicts Lemma~\ref{lem:s5chain} and the hypothesis. So $X^3L_1\neq0$ for general $x$. This means that $(1,4)$ or $(1,5)$ is in $J$.
If $w_4=1$, then $X^3L_1=L_4$, and $XL_4\neq0$ for general $x$ because $[L_1,L_4]=L_5\ne0$. So $X^4L_1\ne0$ and $(1,5)\in J$.

(c) This holds because $XL_4\neq0$ for general $x$.
\end{proof}

\subsection{Adapted bases}\label{sub:s5bases}

Fix a type $w$ and a multiset $J$ of pairs $(s,l)$ that fills the dimensions, that is, such that there are $w_i$ strings through degree $i$ for $i\geq2$ and $w_1-1$ for $i=1$. Number the basis vectors $e_0,\dots,e_{n-1}$ of $\C^n$ by weights: the first $w_1$ have weight $1$, the next $w_2$ have weight $2$, and so on. Let $F_i$ be the span of the $e_k$ of weight at least $i$.
Divide $\{1,\dots,n-1\}$ into strings as prescribed by $J$. A string $q$ of start $s$ and length $l$ consists of one number of each weight $s,s+1,\dots,s+l-1$. Let $p(k)\in\{0,\dots,l-1\}$ be the position of $k$ in its string. We write $\mathrm{wt}(k)$ for the weight.

\begin{samepage}
Let $E_J$ be the set of all alternating bilinear maps $\mu=[\cdot,\cdot]$ on $\C^n$ with the following properties.
\begin{itemize}
\item[(i)] $[F_i,F_j]\subseteq F_{i+j}$ for all $i,j$.
\item[(ii)] If $k$ is not the last number of its string and $k'$ is the next one, then $[e_0,e_k]=e_{k'}$.
\item[(iii)] If $k$ is the last number of a string of start $s$ and length $l$, then $[e_0,e_k]$ is a combination of vectors $e_m$ with $\mathrm{wt}(m)>s+l$ and $p(m)<l$.
\item[(iv)] If $(1,5)\in J$, let $d$ and $e$ be the last two numbers of the first string $(1,5)$. Then $[e_j,e_d]$ has no component at $e_e$ for $1\le j<r$.
\end{itemize}
\end{samepage}
This is an affine space. Its coordinates are the structure constants that are not prescribed. We call them the \emph{unknowns} and write $c_{ij}^k$ for the coefficient of $e_k$ in $[e_i,e_j]$. Let $S_J\subset E_J$ be the set of laws. By (i) all of them are nilpotent, so $S_J\subset N_n$.

\begin{lemma}\label{lem:s5bases}
\begin{itemize}
\item[(a)] Every nilpotent Lie algebra of type $w$ with string type $J$ is isomorphic to a law in $S_J$.
\item[(b)] Let $\mu\in S_J$ have type $w$ and string type $J$. Then $T_{S_J}(\mu)$ is smooth, and all its components have the dimension
\[ t_J=n+\sum_{(s,l)}\bigl(\dim F_s-\#\{k\ge1:\mathrm{wt}(k)\ge s+l,\ p(k)\ge l\}\bigr)-\varepsilon, \]
where the sum is over all strings in $J$, and $\varepsilon=r-1$ if $(1,5)\in J$ and $\varepsilon=0$ otherwise.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Choose $x\in\Omega$ and a basis of $L$ that consists of strings and the class of $x$. Lift the first vector $\bar u_q\in L_s$ of every string $q$ to an element $u_q\in\ga_s$. Put $e_0=x$ and $e_k=X^{p(k)}u_q$ for $k$ in the string $q$. This is a basis of $\g$, and $\ga_i$ is the span of the $e_k$ of weight at least $i$. Now (i) and (ii) hold.
For a string $q=(s,l)$ write $X^lu_q=\sum_kc_{q,k}e_k$. The sum is over $\mathrm{wt}(k)>s+l$, as $X^l\bar u_q=0$. We want $c_{q,k}=0$ if $p(k)\ge l$. Let $d\ge1$, and suppose that this holds for all $q$ and all $k$ with $\mathrm{wt}(k)<s+l+d$. Replace each $u_q$ by
\[ u_q-\sum c_{q,k}\,X^{p(k)-l}u_{q'(k)}, \]
where the sum is over the $k$ with $\mathrm{wt}(k)=s+l+d$ and $p(k)\ge l$, and $q'(k)$ is the string of $k$. The element $X^{p(k)-l}u_{q'(k)}$ has weight $s+d$, and $X^l$ maps it to $e_k$. So these terms are removed from $X^lu_q$.
All $e_k$ change by elements whose weight is larger by at least $d$. So if we write $X^lu_q$ in the new basis, the other terms change only in weights larger than $s+l+d$. After finitely many steps (iii) holds.

Now let $(1,5)\in J$. For $1\le j<r$ the vector $e_j$ is the first vector of a string. Let $m_j$ be the component of $[e_j,e_d]$ at $e_e$. Replace $e_j$ by $e_j-m_jx$ for all $j$. Since $[x,x]=0$, no other basis vector changes, and no bracket with $x$ changes. We have $[x,e_d]=e_e$. So (iv) holds afterwards.

(b) Let $h\in T_{S_J}(\mu)$, and put $b_k=h^{-1}e_k$. The structure constants of $\mu$ in the basis $(b_k)$ are those of $h\cdot\mu$. As in the proof of Lemma~\ref{lem:count}, (i) implies that $\ga_i$ is the span of the $b_k$ of weight at least $i$. By (ii) and (iii) the string type of $b_0$ is $J$.
So $T_{S_J}(\mu)$ is identified with the set $T$ of all families that consist of $x\in\Omega$ and $u_q\in\ga_s$ for every string $q=(s,l)$ of $J$, for which $x$ and the $b_k=X^{p(k)}u_q$ form a basis and the following holds. First,
\begin{equation}\label{eq:s5cond}
 \text{the component of }X^lu_q\text{ at }b_k\text{ is zero if }\mathrm{wt}(k)\ge s+l\text{ and }p(k)\ge l,
\end{equation}
and second, condition (iv) holds. We have to explain why \eqref{eq:s5cond} implies that the components with $\mathrm{wt}(k)=s+l$ and $p(k)<l$ vanish as well. The map $X^l\colon L_s\to L_{s+l}$ has as its rank the number of $k$ with $\mathrm{wt}(k)=s+l$ and $p(k)\ge l$, because $x\in\Omega$. The classes of these $b_k$ are in its image. So they are a basis of the image, and $X^l\bar u_q$ is a combination of them.

The families $(x,(u_q))$ for which the $b_k$ form a basis are an open subset of $\Omega\times\prod_q\ga_s$. Its dimension is $n+\sum_{(s,l)}\dim F_s$. We show that the derivatives of the equations \eqref{eq:s5cond} and (iv) are linearly independent at every point of $T$. Then the lemma follows. We even keep $x$ fixed.

Let $u_q$ move in the direction $v_q\in\ga_s$. At a point of $T$ let $X^lu_q=\sum_kc_{q,k}b_k$. Here $c_{q,k}\ne0$ only for $\mathrm{wt}(k)>s+l$ and $p(k)<l$. The derivatives of the components of $X^lu_q$ in \eqref{eq:s5cond} are the components at these $b_k$ of
\begin{equation}\label{eq:s5derivative}
 X^lv_q-\sum_kc_{q,k}X^{p(k)}v_{q'(k)} .
\end{equation}
Let $P_q$ be the span of the $b_k$ with $\mathrm{wt}(k)\ge s+l$ and $p(k)\ge l$. Let $A$ be the map that sends $(v_q)$ to the components of $X^lv_q$ in $P_q$, and $B$ the map for the sum in \eqref{eq:s5derivative}. Define $\sigma\colon\prod P_q\to\prod\ga_s$ by $b_k\mapsto X^{p(k)-l}u_{q'(k)}$ for $b_k\in P_q$. This vector has weight $\mathrm{wt}(k)-l\ge s$, and $A\sigma=1$.
Let $d\ge0$, and suppose that the components $v_q$ lie in $\ga_{s+d}$ for all $q=(s,l)$. Then $X^{p(k)}v_{q'(k)}\in\ga_{\mathrm{wt}(k)+d}$, and $\mathrm{wt}(k)+d\geq s+l+d+1$. So $B$ increases $d$ by at least one, while $\sigma$ preserves it. Hence $B\sigma$ is nilpotent, and $(A-B)\sigma=1-B\sigma$ is invertible. So $A-B$ is surjective.

It remains to consider (iv). Let $v_q=x$ for one string $q$ of start $1$, and $v_{q'}=0$ for the others. This does not change \eqref{eq:s5cond} to first order. In fact $Xx=0$, and a term with $p(k)=0$ and $q'(k)=q$ would have $\mathrm{wt}(k)=1$, which is excluded. Of all basis vectors only the first vector $b_j$ of $q$ changes. As $[x,b_d]=b_e$, the component of $[b_j,b_d]$ at $b_e$ changes with derivative $1$.
The corresponding components for the other $b_{j'}$ do not change. So the $r-1$ conditions in (iv) are independent of each other and of \eqref{eq:s5cond}.
\end{proof}

\subsection{Division into pieces}\label{sub:s5pieces}

A \emph{piece} is a subset $N$ of $S_J$ of the following kind. Some of the unknowns are called free. There are polynomials $g_1,g_2,\dots$ and $f_1,\dots,f_k$ in the free unknowns and for every other unknown a rational function of the free ones whose denominator is a product of polynomials $g_i$. The piece consists of all points of $E_J$ for which $g_i\ne0$ and $f_i=0$ for all $i$, and the other unknowns have the values of these functions.
So $N$ is locally closed, and the projection to the free unknowns is an isomorphism from $N$ to the set defined by $f_1=\dots=f_k=0$ in an open subset of an affine space. Let $a(N)$ be the number of free unknowns. By the height theorem $\dim_\nu N\ge a(N)-k$ for all $\nu\in N$.

The program starts with the piece $S_J$. All unknowns are free, and the $f_i$ are the Jacobi equations. Then it uses the following steps. Each of them replaces a piece by one piece that is equal to it as a set, or by several disjoint pieces whose union it is.
\begin{itemize}
\item[(1)] Replace $f_1,\dots,f_k$ by a basis of their linear span. Divide an $f_i$ by a polynomial $g_j$ if this is possible. If some $f_i$ is a nonzero constant, or a $g_j$ is zero, the piece is empty.
\item[(2)] If $f_i=cv+h$, where $c\ne0$ is a number and $v$ is an unknown that does not occur in $h$, then put $v=-h/c$ everywhere.
\item[(3)] If $f_i$ is a product with the different irreducible factors $p_1,\dots,p_m$, then make the pieces with $p_1\ne0,\dots,p_{j-1}\ne0$, $p_j=0$ for $j=1,\dots,m$. This is used with $m=1$ if $f_i$ is a power, or if (2) applies to $p_1$.
\item[(4)] If $f_i=gv+h$, where $v$ is an unknown that does not occur in $g$ and $h$, let $p_1,\dots,p_m$ be the irreducible factors of $g$ that are not among the $g_j$. Make the pieces with $p_1\neq0,\dots,p_{j-1}\ne0$, $p_j=0$, $h=0$ for $j=1,\dots,m$, and the piece with $g\neq0$ and $v=-h/g$.
\end{itemize}
In (4) the function $-h/g$ is put into the other equations, and these are multiplied by a power of $g$. For a piece $N$ obtained in this way let $b(N)$ be the largest of the numbers $a(N')-k(N')$, where $N'$ is $N$ or one of the pieces that contain $N$ and were met on the way to $N$, and $k(N')$ is the number of equations of $N'$.

\begin{lemma}\label{lem:s5main}
Let $O$ be an open orbit in $N_n$ of a law of type $w$ with string type $J$, and put $\delta_J=t_J-n-\max(2,r-1)$. Let $S_J$ be a finite disjoint union of pieces as above. Then there is a piece $U$ with the following properties:
\begin{itemize}
\item[(a)] $O\cap U$ is open in $U$ and not empty, and $b(U)\le\delta_J$;
\item[(b)] $b(U)\le a(U)$;
\item[(c)] if $U$ has no equations, then $O\cap U$ is dense in $U$, and $\dim O=\varrho(U)$ with $\varrho(U)=n^2-t_J+a(U)$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $\mu\in O\cap S_J$. This exists by Lemma~\ref{lem:s5bases}(a). The map $T_{S_J}(\mu)\to O\cap S_J$, $h\mapsto h\cdot\mu$, is surjective, and its fibers are cosets of the automorphism group of $\mu$. By Lemma~\ref{lem:s5bases}(b) every nonempty open subset of $O\cap S_J$ has dimension $\delta=t_J-\dim\Der\mu$.
By Proposition~\ref{prop:der} we have $\delta\le\delta_J$. Further $\dim O=n^2-\dim\Der\mu=n^2-t_J+\delta$.

The orbit $O$ is open in $N_n$. So $O\cap N$ is open in $N$ for every piece $N$, also for those that are divided later. If $O\cap N$ is not empty, then $a(N)-k(N)\le\dim(O\cap N)\le\delta$. Since $O\cap S_J$ has dimension $\delta$, there is a piece $U$ of the final division with $\dim(O\cap U)=\delta$. Then $b(U)\le\delta\le\delta_J$.
The dimension of $U$ is at most $a(U)$, so $b(U)\le\delta\le a(U)$. If $U$ has no equations, then it is isomorphic to an open subset of an affine space of dimension $a(U)$. So $U$ is irreducible, $O\cap U$ is dense in $U$, and $\delta=a(U)$.
\end{proof}

So a piece $N$ need not be divided further if $b(N)>\delta_J$, or if $a(N)<b(N)$, or if it is empty. It cannot contain the piece $U$ of the lemma: the number $b$ does not decrease and $a$ does not increase when a piece is divided. The program stops at such pieces. It computes $a(N')-k(N')$ only for those pieces $N'$ on which (1) and (2) have been carried out. So its value of $b(N)$ may be too small, but then it only stops later. All other pieces are divided until no equation is left. We call the pieces without equations that remain the \emph{leaves}.

\begin{example}\label{ex:s5count}
Let $w=(3,1,2,1,1)$, so $n=8$ and $\delta_J=t_J-10$. By Lemma~\ref{lem:s5strings} the only possible string type is $J=\{(1,5),(1,1),(3,1)\}$, and its strings are $1,3,4,6,7$ and $2$ and $5$. The numbers $\dim F_s$ for the three strings are $8$, $8$ and $4$.
The numbers $k\geq1$ to be subtracted are none for $(1,5)$; $3,4,6,7$ for $(1,1)$; and $6,7$ for $(3,1)$. So $t_J=8+8+(8-4)+(4-2)-2=20$ and $\delta_J=10$. There are $24$ unknowns. Steps (1) and (2) solve all Jacobi equations but one and leave $12$ free unknowns. Thus $b(S_J)\ge12-1=11>\delta_J$, and no law of this type has an open orbit.
\end{example}

\begin{example}\label{ex:s5leaf}
Let $w=(3,2,1,1,1)$, so $n=8$. The only possible string type is $\{(1,5),(1,2)\}$ with the strings $1,3,5,6,7$ and $2,4$. Here $t_J=8+8+(8-3)-2=19$ and $\delta_J=9$. Of $25$ unknowns $11$ remain free after (1) and (2). One of the equations is $(c_{45}^7)^2=0$, so $c_{45}^7=0$ by (3). Then only one equation is left,
\[ c_{12}^4\,c_{34}^7=2c_{35}^7\,(c_{25}^7-c_{34}^7). \]
There are $10$ free unknowns, so $b\ge9$. We apply (4) with $v=c_{12}^4$. If $c_{34}^7=0$, then $c_{35}^7=0$ or $c_{25}^7=0$. These two pieces have $8$ free unknowns, which is less than $9$. If $c_{34}^7\ne0$, we solve for $c_{12}^4$ and get a leaf $U$ with $a(U)=9$ and $\varrho(U)=64-19+9=54$.
\end{example}

\subsection{The leaves}\label{sub:s5leaves}

For a law $\nu$ let $B(\nu)=\mathfrak{gl}_n\cdot\nu$ be the tangent space of its orbit. In coordinates it is spanned by $n^2$ vectors whose entries are linear in the structure constants of $\nu$. We have $\dim B(\nu)=n^2-\dim\Der\nu$.

\begin{lemma}\label{lem:s5leaf}
Let $U$ be a leaf and $\varrho=\varrho(U)$. In each of the following cases $U$ does not have the properties of Lemma~\ref{lem:s5main}.
\begin{itemize}
\item[(a)] (\emph{rank}) There is a point $\nu\in U$ with $\dim(B(\nu)+T_\nu U)>\varrho$.
\item[(b)] (\emph{span}) For some $i\le4$ the rank of the map $F_1/F_2\otimes F_i/F_{i+1}\to F_{i+1}/F_{i+2}$ given by the bracket is smaller than $w_{i+1}$ at every point of $U$.
\item[(c)] (\emph{slice}) There are an irreducible smooth locally closed subset $\Sigma\subseteq U$ and a point $\nu\in\Sigma$ with $\dim(B(\nu)+T_\nu\Sigma)\ge\varrho$, and $\dim B(\nu')<\varrho$ for all $\nu'\in\Sigma$.
\item[(d)] (\emph{line}) There are a law $\nu\in U$ with $\dim B(\nu)\ge\varrho$ and a bilinear map $\psi$ with $\dim(B(\nu)+\C\psi)>\varrho$ such that $\nu+t\psi$ is a nilpotent law for all $t\in\C$.
\end{itemize}
\end{lemma}
\begin{proof}
Suppose that $U$ is a leaf as in Lemma~\ref{lem:s5main}. Then $O\cap U$ is open and dense in $U$, $\dim O=\varrho$, and $U$ is contained in the closure $\overline O$ of $O$.

(a) The dimension of $B(\nu)+T_\nu U$ is larger than $\varrho$ on a nonempty open subset of $U$, so at some $\nu\in O\cap U$. But there $T_\nu U\subseteq T_\nu O=B(\nu)$ and $\dim B(\nu)=\varrho$.

(b) For a law in $S_J$ of type $w$ we have $F_i=\ga_i$, and the map is surjective for all $i$. So $U$ contains no law of type $w$, and $O\cap U$ is empty.

(c) Consider the map $\GL_n(\C)\times\Sigma\to\overline O$, $(h,\sigma)\mapsto h\cdot\sigma$. The image of its derivative at $(1,\nu)$ is $B(\nu)+T_\nu\Sigma$. So the closure of its image has dimension at least $\varrho$. Since $\overline O$ is irreducible of dimension $\varrho$, the image is dense in $\overline O$. It contains a nonempty open subset of $\overline O$, so it meets $O$.
Hence some $\nu'\in\Sigma$ lies in $O$, and $\dim B(\nu')=\varrho$, a contradiction.

(d) The orbit of $\nu$ lies in $\overline O$, and its dimension is at least $\varrho=\dim\overline O$. So it is dense in $\overline O$, and $\nu\in O$. In particular $\dim B(\nu)=\varrho$, and so $\psi\notin B(\nu)$. Since $O$ is open in $N_n$, we have $\nu+t\psi\in O$ for small $t$. Hence $\psi\in T_\nu O=B(\nu)$, a contradiction.
\end{proof}

The maps $\psi$ for the last case are found as follows.

\begin{lemma}\label{lem:s5line}
Let $\nu\in S_J$ and $0\le g<r$. Let $\mathfrak h$ be the span of all $e_j$ with $j\neq g$, and let $D$ be a derivation of $\mathfrak h$ for which $De_i$ is a combination of vectors $e_k$ with $k>i$. Put $\psi(e_g,u)=Du$ and $\psi(u,v)=0$ for $u,v\in\mathfrak h$. Then $\nu+t\psi$ is a nilpotent law for all $t\in\C$.
\end{lemma}
\begin{proof}
The space $\mathfrak h$ contains $F_2$, so it is an ideal for $\nu$. The map $\nu+t\psi$ is the law of the semidirect product of $\mathfrak h$ and the line $\C e_g$, where $e_g$ acts by the derivation $\ad e_g+tD$. Order the basis such that $e_g$ comes first and the other vectors follow in their order. By (i) the bracket of two basis vectors is a combination of later ones.
So the law is nilpotent.
\end{proof}

\begin{example}\label{ex:s5line}
Let $w=(4,2,1,1,1)$, so $n=9$. The string type is $\{(1,5),(1,2),(1,1)\}$, and there are two leaves. Both have $\varrho=69$, and both are excluded by (d). On one of them the program finds the law $\nu$ with
\begin{gather*}
[e_0,e_1]=e_4,\quad [e_0,e_2]=e_5,\quad [e_0,e_4]=e_6,\quad [e_0,e_6]=e_7,\quad [e_0,e_7]=e_8,\\
[e_1,e_2]=-4e_5+3e_6+3e_7+e_8,\quad [e_1,e_3]=-2e_5+e_6-e_7+e_8,\quad [e_1,e_4]=e_6-2e_7,\\
[e_1,e_5]=e_7+3e_8,\quad [e_1,e_6]=e_7-2e_8,\quad [e_2,e_3]=-3e_7-e_8,\quad [e_2,e_4]=-2e_7,\\
[e_2,e_5]=7e_8,\quad [e_2,e_6]=-e_8,\quad [e_3,e_4]=-e_7+e_8,\quad [e_3,e_5]=3e_8,\quad [e_3,e_6]=-e_8,\\
[e_4,e_5]=e_8,\quad [e_4,e_6]=e_8 .
\end{gather*}
Let $g=1$, and let $D$ be the map with $De_2=7e_5$, $De_3=3e_5$, $De_4=e_5$ that is zero on the other $e_j$. We check that $D$ is a derivation of $\mathfrak h$. All brackets of elements of $\mathfrak h$ lie in the span of $e_5,\dots,e_8$, where $D=0$. So we need $[Du,v]+[u,Dv]=0$.
Let $\lambda$ be the linear form on $\mathfrak h$ with $Du=\lambda(u)e_5$. The brackets of $e_5$ with $e_0,e_2,e_3,e_4,e_6,e_7,e_8$ show that $[u,e_5]=\lambda(u)e_8$ for all $u\in\mathfrak h$. Hence
\[ [Du,v]+[u,Dv]=-\lambda(u)\lambda(v)e_8+\lambda(v)\lambda(u)e_8=0 . \]
So $\nu+t\psi$ is a nilpotent law for all $t$. The program finds that $\dim B(\nu)=69$ and that $B(\nu)+\C\psi$ has dimension $70$.
\end{example}

\subsection{The computation}\label{sub:s5computation}

The program \texttt{five.py} with its module \texttt{five\_lib.py} does the following for each of the $104$ types $w$.
It lists the multisets $J$ that fill the dimensions and satisfy the conditions of Lemma~\ref{lem:s5strings}. For each $J$ it writes down the Jacobi equations on $E_J$, computes $t_J$, and divides $S_J$ into pieces. To every leaf it applies Lemma~\ref{lem:s5leaf}. It uses exact arithmetic with rational numbers and polynomials over the rational numbers.
We explain why each number it computes proves what is needed.

\emph{Lower bounds for ranks.} In (a), (c) and (d) of Lemma~\ref{lem:s5leaf} we need that some rank at one point is at least a given number. The points have integers as free unknowns. The program computes the rank modulo the prime $P=1000003$. If a minor is not zero modulo $P$, then it is not zero. So the rank modulo $P$ is at most the true rank. In the same way $g_i\ne0$ modulo $P$ shows that the point is in the leaf.
The integers come from a pseudorandom generator. It does not matter how they were found: one point is enough for the proof, and a bad point could only make the program fail.

\emph{Upper bounds for ranks.} In (b) and (c) we need that a rank is small at all points. The program computes the rank of the matrix over the field of rational functions in the free unknowns, without reduction modulo $P$. The rank at a point is never larger. Before this the law is multiplied by a nonzero rational function, which does not change the rank.
In (c) the set $\Sigma$ is obtained from $U$ by giving all but a few of the free unknowns integer values. Then it is an open subset of an affine space. The tangent vectors of $U$ and $\Sigma$ are the derivatives of the law by the free unknowns.

\emph{Lines.} In (d) the program solves the linear equations for $D$ in Lemma~\ref{lem:s5line} with rational numbers. It chooses a solution for which the rank of $B(\nu)+\C\psi$ modulo $P$ is larger than $\varrho$. It also checks directly that $\nu$ and $\psi$ satisfy all identities that make $\nu+t\psi$ a law.

In Example~\ref{ex:s5leaf} the leaf $U$ is excluded by (c). The set $\Sigma$ is given by
\[ c_{12}^7=c_{13}^7=1,\qquad c_{34}^7=3,\qquad c_{14}^7=c_{15}^7=c_{23}^7=c_{24}^7=0, \]
and $c_{25}^7$ and $c_{35}^7$ are free. At the point with $c_{25}^7=1$, $c_{35}^7=0$ the space $B(\nu)+T_\nu\Sigma$ has dimension at least $54=\varrho$. But the rank of $B$ over the field of rational functions in $c_{25}^7$ and $c_{35}^7$ is $53$.

\begin{proposition}\label{prop:s5computation}
For each of the $104$ types $w$ and each $J$ that satisfies the conditions of Lemma~\textup{\ref{lem:s5strings}}, every leaf is excluded by Lemma~\textup{\ref{lem:s5leaf}}.
\end{proposition}
\begin{proof}
This is the result of the program. Tables~\ref{tab:s5a} and~\ref{tab:s5b} give the numbers of the string types, pieces and leaves. In total there are $283$ string types and $1293$ leaves. Of the leaves $1097$ are excluded by (a), $150$ by (b), $38$ by (c) and $8$ by (d). The division stopped at $1223$ pieces with $b(N)>\delta_J$, at $614$ with $a(N)<b(N)$, and at $170$ empty pieces.
\end{proof}

The leaves of case (d) belong to the types $42111$ and $62111$, with two leaves each, and $44111$, $52111$, $53111$, $61211$, with one leaf each. The program prints $a(U)$, $\varrho(U)$, $\nu$ and $\psi$ for all of them. As a control, the program treats the type $(2,1,1,1,1)$ of dimension six in the same way. Laws with an open orbit exist in dimension six. There is one leaf, with $\varrho=28$, and none of the tests excludes it.

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}[t]{@{}lrrrrrrrrrr@{}}
\toprule
type&$J$&$N$&$t_J$&0&$<$&$>$&(a)&(b)&(c)&(d)\\
\midrule
21122&3&15&19--22&0&0&0&2&1&0&0\\
21212&1&17&20&0&0&0&0&0&1&0\\
21221&4&15&19--22&0&0&0&3&0&1&0\\
31112&1&24&20&0&0&0&0&2&1&0\\
31121&2&25&20--23&0&4&0&1&1&0&0\\
31211&1&24&20&0&0&1&0&0&0&0\\
32111&1&25&19&0&2&0&0&0&1&0\\
21123&3&20&25--29&0&0&0&2&1&0&0\\
21231&5&19&25--29&0&0&0&4&0&1&0\\
31113&1&33&27&0&0&0&1&3&0&0\\
31122&3&36&24--29&0&8&1&4&0&0&0\\
31131&2&33&27--30&0&4&0&1&1&0&0\\
31212&1&37&26&0&0&1&0&0&0&0\\
31221&4&36&24--29&0&7&4&5&0&0&0\\
31311&1&33&27&0&0&1&0&0&0&0\\
32112&1&38&24&0&0&1&0&0&0&0\\
32121&2&39&24--28&0&0&2&0&0&0&0\\
32211&2&36&23--24&1&0&3&3&0&0&0\\
33111&1&37&25&1&2&0&0&4&1&0\\
41112&1&43&27&0&0&0&0&2&1&0\\
41121&2&45&27--31&0&2&1&1&2&0&0\\
41211&1&43&27&0&0&1&0&0&0&0\\
42111&1&43&25&0&5&1&0&0&0&2\\
21124&3&25&33--38&0&0&0&2&1&0&0\\
21223&6&31&29--36&0&0&0&5&0&1&0\\
21232&10&28&29--36&0&0&0&9&0&1&0\\
31123&3&47&31--37&0&18&1&7&1&0&0\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrrrrrrrrr@{}}
\toprule
type&$J$&$N$&$t_J$&0&$<$&$>$&(a)&(b)&(c)&(d)\\
\midrule
31132&4&46&31--37&0&18&1&3&0&0&0\\
31213&1&50&34&0&0&1&0&0&0&0\\
31222&6&51&28--36&0&6&8&3&0&0&0\\
31231&5&46&31--37&0&23&5&12&0&0&0\\
31312&1&50&34&0&0&1&0&0&0&0\\
32113&1&51&31&0&2&1&2&1&0&0\\
32122&3&54&29--34&0&0&3&0&0&0&0\\
32131&2&50&31--35&0&0&2&0&0&0&0\\
32212&2&54&28--30&3&0&8&6&0&0&0\\
33112&1&56&31&0&0&3&0&0&0&0\\
33121&2&56&31--35&0&0&3&0&0&0&0\\
33211&3&51&29--31&3&10&9&30&2&2&0\\
41113&1&58&35&0&0&0&1&3&0&0\\
41122&3&63&31--38&0&14&6&11&3&0&0\\
41131&2&59&35--39&0&0&2&0&0&0&0\\
41212&1&63&34&0&0&1&0&0&0&0\\
41221&4&63&31--38&0&0&27&7&0&0&0\\
41311&1&58&35&0&0&1&0&0&0&0\\
42112&1&63&31&0&0&1&0&0&0&0\\
42121&2&65&31--36&0&0&3&0&0&0&0\\
42211&2&61&29--31&4&6&10&11&0&1&0\\
43111&2&60&31--32&1&2&2&0&5&1&0\\
51112&1&67&36&0&0&2&0&1&0&0\\
51121&2&70&36--41&0&4&7&6&2&0&0\\
51211&1&67&36&0&10&5&8&0&4&0\\
52111&1&66&33&0&6&1&4&0&4&1\\
\bottomrule
\end{tabular}

\medskip
\caption{Class five, $n=8,9,10$. The columns give the number of string types $J$ that satisfy Lemma~\ref{lem:s5strings}, the largest number of unknowns (column $N$), the smallest and largest dimension $t_J$ of the set of adapted bases, the numbers of pieces that are empty ($0$), have $a(N)<b(N)$ ($<$) or have $b(N)>\delta_J$ ($>$), and the numbers of leaves that are excluded by the four cases of Lemma~\ref{lem:s5leaf}.}\label{tab:s5a}
\end{table}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}[t]{@{}lrrrrrrrrrr@{}}
\toprule
type&$J$&$N$&$t_J$&0&$<$&$>$&(a)&(b)&(c)&(d)\\
\midrule
21224&6&39&37--46&0&0&0&5&0&1&0\\
21233&12&37&35--45&0&0&0&11&0&1&0\\
31124&3&58&40--47&0&21&0&13&2&0&0\\
31133&5&59&37--46&0&27&2&6&0&0&0\\
31223&6&66&35--45&0&45&8&18&7&0&0\\
31241&5&56&40--47&0&40&3&19&1&0&0\\
31313&1&67&43&0&0&1&0&0&0&0\\
32123&3&69&36--42&5&36&9&30&5&0&0\\
32132&4&67&36--42&0&0&4&0&0&0&0\\
32213&2&72&35--38&10&29&11&32&5&0&0\\
32222&11&72&31--41&0&0&11&0&0&0&0\\
32312&2&70&35--38&0&0&2&0&0&0&0\\
33113&1&75&39&0&0&3&0&0&0&0\\
33122&3&77&36--42&0&0&6&0&0&0&0\\
33131&2&72&39--43&0&0&2&0&0&0&0\\
33212&3&76&35--38&13&1&51&15&0&0&0\\
33221&11&72&33--42&0&0&14&1&0&0&0\\
41114&1&73&45&0&0&0&2&3&0&0\\
41123&3&81&39--47&0&63&18&141&22&0&0\\
41132&4&80&39--47&0&0&4&0&0&0&0\\
41141&2&73&45--49&0&0&2&0&0&0&0\\
41213&1&83&43&0&0&1&0&0&0&0\\
41222&6&86&35--46&1&0&65&4&0&0&0\\
41231&5&80&39--47&0&11&36&6&0&0&0\\
41312&1&83&43&0&0&1&0&0&0&0\\
41321&4&81&39--47&0&0&4&0&0&0&0\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrrrrrrrrr@{}}
\toprule
type&$J$&$N$&$t_J$&0&$<$&$>$&(a)&(b)&(c)&(d)\\
\midrule
41411&1&73&45&0&0&1&0&0&0&0\\
42113&1&83&39&0&0&2&0&0&0&0\\
42122&3&88&36--43&0&0&9&0&0&0&0\\
42131&2&83&39--44&0&0&2&0&0&0&0\\
42212&2&87&35--38&9&0&16&1&0&0&0\\
42221&7&86&33--43&3&0&46&0&0&0&0\\
42311&2&79&36--39&0&0&7&0&0&0&0\\
43112&2&87&37--39&0&0&5&0&0&0&0\\
43121&4&88&37--44&10&0&31&0&0&0&0\\
43211&5&82&35--39&58&38&80&191&35&1&0\\
44111&2&79&39--41&10&68&1&54&21&1&1\\
51113&1&89&45&0&0&3&0&0&0&0\\
51122&3&96&40--49&1&28&117&74&0&0&0\\
51131&2&91&45--50&0&0&2&0&0&0&0\\
51212&1&95&44&1&10&93&26&0&0&0\\
51221&4&96&40--49&26&21&297&124&5&0&0\\
51311&1&89&45&0&0&1&0&0&0&0\\
52112&1&94&40&0&0&6&0&0&0&0\\
52121&2&97&40--46&0&0&55&4&0&0&0\\
52211&2&92&37--40&7&16&31&53&0&4&0\\
53111&2&89&39--41&1&4&3&2&5&0&1\\
61112&1&96&47&0&0&2&0&0&0&0\\
61121&2&100&47--53&0&0&10&29&3&0&0\\
61211&1&96&47&2&1&8&46&0&4&1\\
62111&1&94&43&0&2&6&36&0&5&2\\
\bottomrule
\end{tabular}

\medskip
\caption{Class five, $n=11$. The columns are as in Table~\ref{tab:s5a}.}\label{tab:s5b}
\end{table}

\begin{theorem}\label{thm:s5five}
Let $8\le n\le11$, and let $w$ be a type of class five with $\sum w_i=n$ that is left in Section~\ref{sec:types} and different from $(r,1,1,1,1)$ with $r\ge4$. Then no law of type $w$ has an open orbit in $N_n$. These types are
\begin{align*}
n=8:\quad&21122,\ 21212,\ 21221,\ 31112,\ 31121,\ 31211,\ 32111;\\
n=9:\quad&21123,\ 21231,\ 31113,\ 31122,\ 31131,\ 31212,\ 31221,\ 31311,\ 32112,\ 32121,\\
&32211,\ 33111,\ 41112,\ 41121,\ 41211,\ 42111;\\
n=10:\quad&21124,\ 21223,\ 21232,\ 31123,\ 31132,\ 31213,\ 31222,\ 31231,\ 31312,\ 32113,\\
&32122,\ 32131,\ 32212,\ 33112,\ 33121,\ 33211,\ 41113,\ 41122,\ 41131,\ 41212,\\
&41221,\ 41311,\ 42112,\ 42121,\ 42211,\ 43111,\ 51112,\ 51121,\ 51211,\ 52111;\\
n=11:\quad&21224,\ 21233,\ 31124,\ 31133,\ 31223,\ 31241,\ 31313,\ 32123,\ 32132,\ 32213,\\
&32222,\ 32312,\ 33113,\ 33122,\ 33131,\ 33212,\ 33221,\ 41114,\ 41123,\ 41132,\\
&41141,\ 41213,\ 41222,\ 41231,\ 41312,\ 41321,\ 41411,\ 42113,\ 42122,\ 42131,\\
&42212,\ 42221,\ 42311,\ 43112,\ 43121,\ 43211,\ 44111,\ 51113,\ 51122,\ 51131,\\
&51212,\ 51221,\ 51311,\ 52112,\ 52121,\ 52211,\ 53111,\ 61112,\ 61121,\ 61211,\\
&62111.
\end{align*}
\end{theorem}
\begin{proof}
Suppose that a law of type $w$ has an open orbit $O$, and let $J$ be its string type. All listed types satisfy $w_2=1$ or $w_3\le2$ or $w_4=1$. So $J$ satisfies the conditions of Lemma~\ref{lem:s5strings}. Lemma~\ref{lem:s5main} gives a piece $U$ with $O\cap U\neq\emptyset$ and $b(U)\le\delta_J$ and $b(U)\le a(U)$. So $U$ is a leaf. This contradicts Proposition~\ref{prop:s5computation}.
\end{proof}
\section{Class six}\label{sec:six}

This section treats the types $w=(w_1,\dots,w_6)$ of class six with $n=9,10,11$ that are left in Section~\ref{sec:types}, except $(r,1^5)$. Algebras of type $(r,1^5)$ and algebras of class six and dimension eight are treated in Section~\ref{sec:lines}.
There are $88$ types. The method is the same for all of them. We choose a basis in which many structure constants are $0$ or $1$. We let a program solve Jacobi equations as long as this is possible without a division by something that can vanish.
Then we compare the number of remaining parameters and equations with the number of possible choices of the basis. One type, $211122$, needs a deformation in addition.

\subsection{Charts}\label{sub:charts}

Let $\g$ be a nilpotent Lie algebra of type $w$ and class six. Put $L_i=\ga_i/\ga_{i+1}$ and $L=\bigoplus L_i$. This is a graded Lie algebra, it is generated by $L_1$, and $\dim L_i=w_i$. In particular $L_{i+1}=[L_1,L_i]$.

We use bases of $\g$ of the following kind. Each basis vector has a \emph{degree}. A vector of degree $i$ lies in $\ga_i$, and the classes of the vectors of degree $i$ form a basis of $L_i$.
The vectors of degree one are called $x,y,q_0,\dots,q_{r-3}$. Some vectors of degree two are called $z_1,z_2,\dots$. Every other basis vector is a \emph{word}: it is equal to a bracket $[a,b]$, where $a$ has degree one and $b$ is a basis vector of smaller degree than the word.
We write $v_i$, $u_i$, $p_i$, $s_i$, $l_i$ with $i=0,1,\dots$ for the words of degree $2,3,4,5,6$. For basis vectors $a,b,c$ let $(a,b;c)$ be the coefficient of $c$ in $[a,b]$.

A \emph{chart} consists of the names and degrees of the basis vectors, the list of words $[a,b]$, a list of coefficients that are required to be zero, and a list of \emph{normalizations}.
A normalization is a coefficient $(a,b;c)$ that is also required to be zero, together with a \emph{move} $g\to g+\tau h$. Here $g$ is one of the $x,y,q_i,z_i$, and $h$ is a basis vector. The move is the means by which the coefficient is made zero. It is used in Lemma~\ref{lem:sixbases}.

Let $E$ be the space of all alternating bilinear maps on $\C^n$ for which $[a,b]$ is a combination of basis vectors of degree at least $\deg a+\deg b$, the words have the prescribed values, and the prescribed coefficients are zero. This is an affine space.
Its coordinates are the other coefficients $(a,b;c)$ with $\deg c\ge\deg a+\deg b$. Let $Y\subset E$ be the set of laws. We say that $\g$ \emph{lies in the chart} if it is isomorphic to a law in $Y$. All laws in $Y$ are nilpotent.

For each type we now give a list of charts such that every $\g$ of this type lies in at least one of them. First we describe the normalizations that all charts have in common.

\begin{lemma}\label{lem:sixhigh}
Let $R$ be the set of all $z_i$ and of all $q_i$ for which $[x,q_i]$ is not a word. Suppose that the words of degree two and three do not contain elements of $R$. Suppose that a basis as above is given, and that $(x,z_i;l)=0$ for all $z_i\in R$ and all words $l=[x,h]$ with $\deg h=2$.
Then one can add to the elements of $R$ elements of higher degree such that
\begin{equation}\label{eq:sixhigh}
 (x,g;l)=0\quad\text{for all }g\in R\text{ and all words }l=[x,h]\text{ with }\deg h\ge2 .
\end{equation}
The coefficients $(a,b;c)$ with $\deg c=\deg a+\deg b$ do not change.
\end{lemma}
\begin{proof}
For $d=2,3,4,5$ we do two steps. First we make $(x,z_i;l)=0$ for $l=[x,h]$ with $\deg h=d+1$ by moves $z_i\to z_i+\tau h$. Then we make $(x,q_i;l)=0$ for $l=[x,h]$ with $\deg h=d$ by moves $q_i\to q_i+\tau h$.
We check that no step destroys what was reached before. No word contains a $z_i$, and $[x,z_j]$ has no component at vectors of degree two. So a move $z_i\to z_i+\tau h$ with $\deg h=d+1$ only changes $[x,z_i]$ and the coefficients of $h$ in those $[x,q_j]$ that have a component at $z_i$.
The coefficient of a word $h=[x,h']$ in $[x,q_j]$ belongs to a later step, because $\deg h'=d$.
Words that contain some $q_i\in R$ have degree at least $4$. A move $q_i\to q_i+\tau h$ with $\deg h=d$ changes them by elements of degree at least $d+3$. So it changes, apart from $[x,q_i]$, only coefficients at vectors of degree at least $d+3$. These belong to later steps.
The last statement holds since $z_i$ is changed by elements of degree at least three and $q_i$ by elements of degree at least two, so that no class in $L$ changes.
\end{proof}

In all charts the normalizations are \eqref{eq:sixhigh} with the moves $g\to g+\tau h$, and a few others that we call \emph{low}. All low normalizations and all other required zeros are about coefficients with $\deg c=\deg a+\deg b$. So they are statements about $L$.
By the lemma it is enough to find generators, $z_i$ and words in $L$ for which they hold, and then lift them to $\g$.

We write $X=\ad x$ on $L$. We say that a property holds for \emph{general} $x$ if it holds for all $x$ in a nonempty open subset of $L_1$. Finitely many such properties hold at the same time for general $x$. We use the following facts.
\begin{itemize}
\item[(a)] For general $x$ we have $XL_i\ne0$ for $1\le i\le5$, because $[L_1,L_i]=L_{i+1}\neq0$.
\item[(b)] For general $x$ we have $X^2L_1\ne0$. Otherwise $[a,[a,b]]=0$ for all $a,b\in L_1$, so $[a,[b,c]]$ is alternating in $a,b,c$, and the Jacobi identity gives $3[a,[b,c]]=0$ and $L_3=0$.
\item[(c)] Let words of degree $i\ge2$ be a basis of $L_i$. If $XL_i\neq0$, then $L_{i+1}$ has a basis of words $[a,b]$, where $a$ is one of the chosen generators and $b$ one of these words, and $a=x$ for at least one of them.
\end{itemize}
In every case below, the words of degree five and six are chosen by (c), and \emph{all} choices are charts, except for the word of degree five in one chart of Case~C1, where only one choice is needed. The same is done in degree four if nothing else is said. Before we choose words of some degree, the low normalizations that involve smaller degrees have been made.

\subsection{The four cases}\label{sub:sixcases}

\emph{Case A: $w_3=1$, and $w\ne(3,3,1,1,1,1)$.} By (b) there is $y$ with $X^2y\ne0$. We put $v_0=[x,y]$ and $u_0=[x,v_0]$. The other $w_2-1$ vectors of degree two are $z_1,z_2,\dots$. They are not words. The low normalizations are
\[ (a,v_0;u_0)\text{ by }a\to a+\tau x\ (a=y,q_0,q_1,\dots),\qquad (x,q_i;v_0)\text{ by }q_i\to q_i+\tau y . \]
To satisfy them, choose the $z_i$ as a basis of the kernel of $X\colon L_2\to L_3$. Then \eqref{eq:sixhigh} holds for $z_i$ and $l=u_0$. Now make the moves $q_i\to q_i+\tau y$ and then $a\to a+\tau x$. The second ones do not change $v_0$, $u_0$ or $[x,a]$.
In degree four, $[x,u_0]$ is one of the words because of (a).

\emph{Case B: $w_2=1$ and $w_3\ge2$.} Here $L_2=\C v$, and $[a,b]=\omega(a,b)v$ for an alternating form $\omega$ on $L_1$. Let $\omega(x,y)=1$, and let $c\in L_1$ with $\omega(x,c)=\omega(y,c)=0$. Then $[c,v]=[[c,x],y]+[x,[c,y]]=0$. So $L_3$ is spanned by $[x,v]$ and $[y,v]$.
Hence $w_3=2$. \emph{In particular no Lie algebra has a type with $w_2=1$ and $w_3\ge3$.} The form $f(a,b)=[a,[b,v]]$ with values in $L_4$ is symmetric, since $f(a,b)-f(b,a)=[[a,b],v]=0$. It is induced from a form on the plane $L_1/\{c:[c,v]=0\}$. So $L_4$ is spanned by $f(x,x),f(x,y),f(y,y)$, and $w_4\le3$.

Let $v_0=[x,y]$, $u_0=[x,v_0]$, $u_1=[y,v_0]$. Since $f\neq0$, general $x$ satisfies $f(x,x)\ne0$. If $w_4=2$, then the kernel of the map $\operatorname{Sym}^2\to L_4$ given by $f$ is spanned by one quadratic form, and for general $x$ it is not divisible by $x$. Then $f(x,x)$ and $f(x,y)$ are independent.
So the words of degree four are the first $w_4$ of
\[ p_0=[x,u_0],\qquad p_1=[y,u_0],\qquad p_2=[y,u_1]. \]
The low normalizations are $(x,q_i;v_0)$ by $q_i\to q_i+\tau y$ and $(q_i,v_0;u_0)$ by $q_i\to q_i+\tau x$, and further $(y,u_0;p_0)$ if $w_4=1$ and $(y,u_1;p_1)$ if $w_4=2$, both by $y\to y+\tau x$.
To satisfy them, take the $q_i$ in $\{c:\omega(x,c)=\omega(y,c)=0\}$. The move $y\to y+\tau x$ changes $v_0$ and $u_0$ not at all and $u_1$ by $\tau u_0$. So it adds $\tau$ to $(y,u_0;p_0)$ if $w_4=1$. If $w_4=2$, then $p_1$ becomes $p_1+\tau p_0$ and $f(y,y)$ becomes $f(y,y)+2\tau p_1+\tau^2p_0$. So $2\tau$ is added to $(y,u_1;p_1)$.

\emph{Case C: $w_2=2$ and $w_3\ge2$.} In our list we have $r=3$, or $r=4$ and $w=422111$.

Let $r=3$. The bracket $\Lambda^2L_1\to L_2$ has a kernel of dimension one. Every element of $\Lambda^2\C^3$ is decomposable, so there is a plane $K\subset L_1$ with $[K,K]=0$ that spans this kernel. We take $x\notin K$ and choose $y,q_0$ as a basis of $K$. Then $v_0=[x,y]$ and $v_1=[x,q_0]$ are a basis of $L_2$.
We have the low normalizations
\begin{equation}\label{eq:planeK}
 (y,q_0;v_0)\text{ by }q_0\to q_0+\tau x,\qquad (y,q_0;v_1)\text{ by }y\to y+\tau x .
\end{equation}

Let $r=4$. We claim that $X\colon L_1\to L_2$ has rank two for general $x$. Otherwise all $\ad a$ have rank at most one on $L_1$. Let $v=[x,y]\neq0$, and let $H$ be the kernel of $X$ on $L_1$. Then $[x,L_1]=[y,L_1]=\C v$ and $L_1=H+\C y$. For $q,q'\in H$ and small $\tau$, the image of $\ad(x+\tau q)$ contains $[x+\tau q,y]$, which is a nonzero multiple of $v$.
It also contains $\tau[q,q']$. So $[q,q']\in\C v$ and $L_2=\C v$, a contradiction. We choose $y,q_0$ such that $v_0=[x,y]$, $v_1=[x,q_0]$ are a basis of $L_2$. The low normalizations are
\begin{equation}\label{eq:fourgen}
\begin{gathered}
 (x,q_1;v_0)\text{ by }q_1\to q_1+\tau y,\qquad (x,q_1;v_1)\text{ by }q_1\to q_1+\tau q_0,\\
 (q_i,v_0;u_0)\text{ by }q_i\to q_i+\tau x\quad(i=0,1),
\end{gathered}
\end{equation}
and some more below. They can be satisfied in this order, because $q_i\to q_i+\tau x$ does not change $[x,q_i]$, and because $[x,v_0]$ will be $u_0$ in all charts. The order is as follows. First we choose $x$. Then we choose $y$ and $q_0$ modulo $\C x$, with the properties that are required below. Then we choose $q_1$ in the kernel of $X$. At the end we add multiples of $x$ to $q_0$ and $q_1$, and to $y$ if this is required. This changes none of the earlier properties.

\emph{Case C1: $X\colon L_2\to L_3$ has rank two for general $x$.} Put $u_0=[x,v_0]$, $u_1=[x,v_1]$ and $U=\langle u_0,u_1\rangle$. If $w_3=3$, then we also put $u_2=[y,v_0]$. This is the type $323111$ with $r=3$. We have to show that $[y,[x,y]]\notin U$ for general $y\in K$. Otherwise $[y,[x,q]]+[q,[x,y]]\in U$ for all $y,q\in K$.
Since $[y,q]=0$, the Jacobi identity gives $[y,[x,q]]=[q,[x,y]]$. So $[K,L_2]\subseteq U$ and $L_3=U$, a contradiction.

Let $w_4=1$. If $XU\ne0$, then we choose $q_0$ such that $X^3q_0=0$, and $p_0=[x,u_0]$. The additional low normalization is $(x,u_1;p_0)$ by $q_0\to q_0+\tau y$. If $w_3=3$, then $y$ is still general in $K$.
If $XU=0$, then $w_3=3$ by (a), and $p_0=[x,u_2]$. In this chart $(x,u_0;p_0)$ and $(x,u_1;p_0)$ are required to be zero. If $r=4$, then $w_3=2$, and we also have the normalization $(y,v_0;u_0)$ by $y\to y+\tau x$.

Let $w_4=2$. Then $w=322211$. If $X\colon L_3\to L_4$ has rank two, then $p_0=[x,u_0]$ and $p_1=[x,u_1]$. Since $w_5=1$, we can choose $q_0\in K$ with $X^4q_0=0$. Then $s_0=[x,p_0]$ by (a), and the additional low normalization is $(x,p_1;s_0)$ by $q_0\to q_0+\tau y$.
If $X$ has rank one on $L_3$, then we choose $q_0\in K$ with $X^3q_0=0$. Then $p_0=[x,u_0]$, and $p_1$ is one of $[y,u_0],[y,u_1],[q_0,u_0],[q_0,u_1]$. The normalization is $(x,u_1;p_0)$ by $q_0\to q_0+\tau y$, and $(x,u_1;p_1)$ is required to be zero.

\emph{Case C2: $X\colon L_2\to L_3$ has rank at most one for all $x$.} By (a) the rank is one for general $x$. Choose $q_0$ with $X^2q_0=0$ and $y$ with $X^2y\neq0$; for $r=3$ both are in $K$, and for $r=4$ they are chosen such that $v_0,v_1$ are a basis of $L_2$. Put $u_0=[x,v_0]$. We have $[x,v_1]=0$.
For $a\in L_1$ the vectors $[x+\tau a,v_0]=u_0+\tau[a,v_0]$ and $[x+\tau a,v_1]=\tau[a,v_1]$ are linearly dependent for all $\tau$. Hence
\[ [a,v_1]\in\C u_0\qquad\text{for all }a\in L_1 . \]
For $r=3$ let $q=q_0$, and for $r=4$ let $q$ be $q_0$ or $q_1$, where $[x,q_1]=0$ in $L_2$. Then
\[ [q,v_0]=[[q,x],y]+[x,[q,y]]\in\C u_0, \]
because $[q,x]\in\C v_1$ and $XL_2=\C u_0$. So $L_3$ is spanned by $u_0$ and $u_1=[y,v_0]$. In particular $w_3=2$, and so $323111$ is always in Case C1. In the charts all $(a,v_1;u_1)$ with $a$ of degree one are required to be zero, and $(x,v_1;u_0)$ is a low normalization by $q_0\to q_0+\tau y$.

If $w_4=1$, there are two charts for the word of degree four. Either $p_0=[x,u_0]$, and for $r=4$ we have the additional normalization $(y,u_0;p_0)$ by $y\to y+\tau x$. Or $[x,u_0]=0$ and $p_0=[x,u_1]$, and $(x,u_0;p_0)$ is required to be zero. If $w_4=2$, we take all pairs of words given by (c).
The moves $a\to a+\tau x$ for $a=y,q_0,q_1$ change $u_1$ at most by a multiple of $u_0$, so the required zeros remain.

\emph{Case D: $w=331111$ or $w=332111$.} Here $L_2=\Lambda^2L_1$, and we put $v_0=[x,y]$, $v_1=[x,q_0]$, $v_2=[y,q_0]$ for a basis $x,y,q_0$ of $L_1$. In all charts $(q_0,v_0;u_0)$ is a low normalization by $q_0\to q_0+\tau x$.

Let $w_3=1$. By (b) we can choose $y$ with $X^2y\ne0$ and $q_0$ with $X^2q_0=0$. Then $u_0=[x,v_0]$ and $p_0=[x,u_0]$. The additional low normalizations are $(y,v_0;u_0)$ by $y\to y+\tau x$ and $(x,v_1;u_0)$ by $q_0\to q_0+\tau y$.

Let $w_3=2$, and suppose first that $X^2\colon L_1\to L_3$ has rank two for general $x$. We choose $q_0$ with $X^3q_0=0$ and $y$ with $X^3y\neq0$. Then $u_0=[x,v_0]$, $u_1=[x,v_1]$, $p_0=[x,u_0]$. The additional normalizations are $(y,v_0;u_0)$ by $y\to y+\tau x$ and $(x,u_1;p_0)$ by $q_0\to q_0+\tau y$.

Suppose now that $X^2\colon L_1\to L_3$ has rank at most one for all $x$.

\begin{lemma}\label{lem:332}
In this situation let $x$ be general, $X^2q=0$ for some $q\notin\C x$, and $X^2y\neq0$. Put $u_0=X^2y$. Then $[x,[x,q]]=0$ and $[q,[x,q]]\in\C u_0$, and there is a number $\sigma$ such that $[y',[x,y']]\notin\C u_0$ for $y'=y+\sigma q$.
\end{lemma}
\begin{proof}
For $a\in L_1$ the vectors $(\ad(x+\tau a))^2y$ and $(\ad(x+\tau a))^2q$ are linearly dependent for all $\tau$. They are equal to $u_0+\tau B(a)+\dots$ and $\tau A(a)+\tau^2[a,[a,q]]$ with
\[ A(a)=[a,[x,q]]+[x,[a,q]],\qquad B(a)=[a,[x,y]]+[x,[a,y]] . \]
The coefficient of $\tau$ gives $A(a)\in\C u_0$. For $a=q$ this is the second statement. Suppose that there is no $\sigma$ as claimed. We write $a\equiv b$ if $a-b\in\C u_0$. From $[y+\sigma q,[x,y]+\sigma[x,q]]\equiv0$ for all $\sigma$ we get $[y,[x,y]]\equiv0$ and $[y,[x,q]]+[q,[x,y]]\equiv0$.
The Jacobi identity gives $[x,[y,q]]=[y,[x,q]]-[q,[x,y]]\equiv2[y,[x,q]]$. Together with $A(y)\equiv0$ we obtain $3[y,[x,q]]\equiv0$. So $[y,[x,q]]$, $[q,[x,y]]$ and $[x,[y,q]]$ are in $\C u_0$. It follows that $B(y)\equiv0$ and $B(y+q)\equiv0$.
Now the coefficient of $\tau^2$ shows that $[a,[a,q]]\in\C u_0$ for $a=y$ and $a=y+q$. This gives $[y,[y,q]]\equiv0$ and $[q,[y,q]]\equiv0$. Hence $L_3=[L_1,L_2]=\C u_0$, which contradicts $w_3=2$.
\end{proof}

We take $q_0=q$, and we take $y'$ instead of $y$. This does not change $u_0=[x,v_0]$. Then $u_1=[y,v_0]$, and $(x,v_1;u_1)$, $(q_0,v_1;u_1)$ are required to be zero. The coefficient $(x,v_1;u_0)$ is a low normalization by $q_0\to q_0+\tau y$.
There are two charts: $p_0=[x,u_0]$ with the additional normalization $(y,u_0;p_0)$ by $y\to y+\tau x$, and $p_0=[x,u_1]$, where $(x,u_0;p_0)$ is required to be zero.

This completes the list of charts. As an example, type $312111$ is in Case B and has one chart. Its basis is $x,y,q_0,v_0,u_0,u_1,p_0,s_0,l_0$ with $s_0=[x,p_0]$ and $l_0=[x,s_0]$. There are seven normalizations, namely $(y,u_0;p_0)$, $(q_0,v_0;u_0)$ and $(x,q_0;c)$ for $c=v_0,u_0,p_0,s_0,l_0$.

\subsection{The set of bases}

\begin{lemma}\label{lem:sixbases}
Consider a chart with $m$ vectors $z_i$ and $k$ normalizations. Let $\mu\in Y$ have type $w$. Then $\dim T_Y(\mu)\le b$ with $b=rn+m(n-r)-k$.
\end{lemma}
\begin{proof}
As explained after Lemma~\ref{lem:tablecount}, $T_Y(\mu)$ is the set of bases in which $\mu$ has structure constants in $Y$. In such a basis the span $F_i$ of the vectors of degree at least $i$ satisfies $[F_i,F_j]\subseteq F_{i+j}$, and $\dim F_i=\dim\ga_i$. So $F_i=\ga_i$, as in the proof of Lemma~\ref{lem:count}.
The basis is determined by the $r$ vectors of degree one in $\C^n$ and the $m$ vectors $z_i\in\ga_2$, since the others are words. All choices form an affine space $W$ of dimension $rn+m(n-r)$. On the open subset of $W$ where the vectors together with the words are a basis, the coefficients $(a,b;c)$ are regular functions.
On $T_Y(\mu)$ the $k$ normalized coefficients vanish. We take a point of $T_Y(\mu)$ and the $k$ moves $g\to g+\tau h$, where $h$ is the basis vector of this point. They are $k$ tangent vectors of $W$. Consider the $k\times k$ matrix of the derivatives of the normalized coefficients along the moves. It is enough to show that it is invertible at every point of $T_Y(\mu)$.

The entries of the matrix are polynomials in the structure constants of the law at this point. They follow from the rules $\partial[a,b]=[\partial a,b]+[a,\partial b]$ for words and $\partial(a,b;c)=([\partial a,b]+[a,\partial b];c)-\sum_f(a,b;f)\,(\partial f;c)$, where $(e;c)$ is the coefficient of $c$ in $e$.
For each chart the program \texttt{six.py} computes the matrix and uses some Jacobi equations to simplify it. It then reduces the matrix by row operations, where each pivot is a nonzero constant, and finds $k$ pivots. So the matrix is invertible for every law in $Y$.
\end{proof}

The number $k$ is the number of low normalizations plus the number of pairs $(g,l)$ in \eqref{eq:sixhigh}. In Case A there are $2r-3$ low ones. In Case B there are $2(r-2)$, and one more if $w_4\le2$. In Case C with $r=3$ and in Case D there are three, or two in the chart with $p_0=[x,u_2]$ and in the chart of Case D with $p_0=[x,u_1]$.
For $w=422111$ there are six, or five in the chart with $p_0=[x,u_1]$. In the example $312111$ we have $b=3\cdot9-7=20$.

\subsection{The elimination}\label{sub:elimination}

Fix a chart. We divide $Y$ into pieces. A \emph{piece} is given by a set $V$ of structure constants, the \emph{free} ones, a subset $V^*\subseteq V$, and a finite list of equations. All other structure constants are expressed by the free ones. These expressions and the equations are polynomials in the elements of $V$ and in the inverses of the elements of $V^*$, with rational coefficients.
The piece consists of the bilinear maps that we get if the free structure constants satisfy the equations and those in $V^*$ are not zero. At the start $V$ is the set of all coordinates of $E$, $V^*$ is empty, and the equations are the coefficients of the Jacobi sums of all triples of basis vectors. This piece is $Y$.
A \emph{unit} is a nonzero rational number times a product of powers of elements of $V^*$. The program uses the following steps.
\begin{itemize}
\item[(1)] Multiply the equations by units, and replace them by a basis of the space that they span over $\mathbb Q$.
\item[(2)] If one equation is a unit, the piece is empty.
\item[(3)] If an equation has the form $\epsilon v+f=0$, where $\epsilon$ is a unit, $v\in V\setminus V^*$, and $v$ does not occur in $f$, then put $v=-\epsilon^{-1}f$ everywhere and remove $v$ from $V$ and the equation from the list.
\item[(4)] Let $v\in V\setminus V^*$ and $v'\in V^*$. Take all equations that are a unit times a polynomial in $v/v'$. Let $G$ be the greatest common divisor of these polynomials. If $G$ is constant, the piece is empty. If $G$ is a constant times $(v/v'-c)^j$ with $c\in\mathbb Q$ and $j\geq1$, then put $v=cv'$ and remove $v$ from $V$.
\item[(5)] Choose $v\in V\setminus V^*$ and divide the piece into two pieces. In one we put $v=0$, and in the other we add $v$ to $V^*$.
\end{itemize}
Steps (1) to (4) are repeated as long as possible. Step (5) is used only if the piece is not yet settled by Lemma~\ref{lem:sixpiece}. Which $v$ is chosen in (3) or (5) is not important for the proof.

If some $z_i$ has coefficient zero in all brackets of a piece, then all its laws have more than $r$ generators. Then the piece contains no law of type $w$. We call such a piece empty as well, and a chart is empty if all its pieces are. We do not claim that every other piece contains a law of type $w$. For the proof this does not matter.

\begin{lemma}\label{lem:sixpiece}
Let $P$ be a piece with $|V|$ free structure constants and $e$ equations, and put $F=|V|-e$. Let $d$ be a number with $\dim\Der\mu\geq d$ for all laws $\mu\in P$ of type $w$. If $F+d>b$, then no law of type $w$ in $P$ has an open orbit in $N_n$.
\end{lemma}
\begin{proof}
The set $P$ is locally closed in $N_n$: it is given in $Y$ by conditions $v=0$ and $v\neq0$ for some structure constants $v$. Steps (1), (3) and (4) do not change the set of laws. So the free structure constants map $P$ isomorphically to the closed subset of $(\C^*)^{V^*}\times\C^{V\setminus V^*}$ that is defined by the $e$ equations. The inverse map is given by the expressions for the other structure constants.
By the height theorem $\dim_\mu P\ge F$ for \emph{every} $\mu\in P$. Since $P\subseteq Y$, we have $T_P(\mu)\subseteq T_Y(\mu)$, and so $\dim T_P(\mu)\le b$ by Lemma~\ref{lem:sixbases}. Now Lemma~\ref{lem:orbit} with $P$ in place of $Y$ gives the claim.
\end{proof}

No step assumes that parameters are general. The equations that remain may be dependent or may define several components, and the count is still correct, because it only bounds the dimension from below.

\subsection{The derivations}\label{sub:sixder}

By Proposition~\ref{prop:der} we can take $d=n+\max(2,r-1)$. If this is not enough, the program computes a better bound for the piece. Let $D$ be a linear map on $\C^n$. We say that the rule holds for $(a,b)$ if $D[a,b]=[Da,b]+[a,Db]$. If the rule holds for $(a,b)$ and for $(a',b)$ for all $b$, then it holds for $([a,a'],b)$ for all $b$. This follows from the Jacobi identity.
So $D$ is a derivation if the rule holds for $(a,b)$ for all $a\in\{x,y,q_i,z_i\}$ and all basis vectors $b$. These $a$ are $r+m$ basis vectors. The values of $D$ on them are $(r+m)n$ unknown numbers. The values on the words follow from the rule.
The other pairs $(a,b)$ give a system of linear equations whose coefficients are polynomials in $V$ and the inverses of $V^*$. The program eliminates unknowns with coefficients that are units. Suppose that this removes $\rho$ unknowns, and that the remaining system has $\rho_1$ equations that contain $\rho_2$ unknowns. Then for every law in the piece
\[ \dim\Der\mu\ \ge\ (r+m)n-\rho-\min(\rho_1,\rho_2) . \]

\subsection{The result}

\begin{proposition}\label{prop:sixempty}
No nilpotent Lie algebra has one of the following $55$ types.
\begin{align*}
n=9:\quad&211212,\ 212112,\ 311112,\ 311211;\\
n=10:\quad&211123,\ 211231,\ 212212,\ 311113,\ 311131,\ 311212,\ 311221,\ 311311,\\
&312112,\ 313111,\ 321112,\ 321211,\ 411112,\ 411211;\\
n=11:\quad&211124,\ 211223,\ 211241,\ 212123,\ 212312,\ 311123,\ 311132,\ 311213,\\
&311222,\ 311231,\ 311312,\ 311321,\ 312113,\ 312131,\ 312212,\ 313112,\\
&313121,\ 313211,\ 321113,\ 321131,\ 321212,\ 321221,\ 321311,\ 322112,\\
&331112,\ 331211,\ 411113,\ 411131,\ 411212,\ 411221,\ 411311,\ 412112,\\
&413111,\ 421112,\ 421211,\ 511112,\ 511211.
\end{align*}
\end{proposition}
\begin{proof}
For $313111$, $313112$, $313121$, $313211$ and $413111$ this was shown in Case B. For all other types, every Lie algebra of the type would lie in one of the charts of Subsection~\ref{sub:sixcases}. The program \texttt{six.py} finds that all these charts are empty.
\end{proof}

\begin{proposition}\label{prop:sixcount}
No law of one of the $32$ types in Table~\ref{tab:six} has an open orbit in $N_n$.
\end{proposition}
\begin{proof}
Every law of such a type lies in one of the charts of Subsection~\ref{sub:sixcases}. For each chart the program \texttt{six.py} divides $Y$ into finitely many pieces as in Subsection~\ref{sub:elimination}. It computes for each piece $F$, a bound $d$ as in Subsection~\ref{sub:sixder} if this is needed, and $b$ from Lemma~\ref{lem:sixbases}. For all pieces that are not empty it finds $F+d>b$. So Lemma~\ref{lem:sixpiece} applies.
\end{proof}

\begin{table}[ht]
\centering
\small
\begin{tabular}[t]{@{}lrrrrrr@{}}
\toprule
type&charts&pieces&$F$&$d$&$b$&margin\\
\midrule
311121&2 of 4&3&9&13&20&2\\
312111&1 of 1&1&11&11&20&2\\
321111&1 of 1&1&12&11&22&1\\
212122&2 of 5&2&8&12&19&1\\
212311&3 of 3&3&8&16&20&4\\
311122&2 of 18&2&10&15&22&3\\
312121&2 of 4&2&12&12&23&1\\
312211&2 of 2&2&13&12&23&2\\
321121&2 of 4&2&16&12&26&2\\
322111&2 of 3&3&16&12&27&1\\
331111&1 of 1&1&16&12&27&1\\
411121&2 of 6&3&16&13&27&2\\
412111&1 of 1&1&17&13&27&3\\
421111&1 of 1&1&18&13&29&2\\
312122&2 of 18&2&16&13&25&4\\
312221&10 of 18&10&17&13&25&5\\
\bottomrule
\end{tabular}\hfill
\begin{tabular}[t]{@{}lrrrrrr@{}}
\toprule
type&charts&pieces&$F$&$d$&$b$&margin\\
\midrule
312311&3 of 3&3&18&13&27&4\\
321122&2 of 18&2&18&13&28&3\\
322121&5 of 12&5&19&13&30&2\\
322211&11 of 27&13&18&13&30&1\\
323111&1 of 2&2&20&13&30&3\\
331121&2 of 4&2&22&13&34&1\\
332111&2 of 3&3&18&13&30&1\\
411122&2 of 39&2&17&14&29&2\\
412121&2 of 6&4&19&14&31&2\\
412211&2 of 2&2&18&14&31&1\\
421121&2 of 6&2&21&14&34&1\\
422111&2 of 3&7&20&14&33&1\\
431111&1 of 1&10&22&16&37&1\\
511121&2 of 8&3&20&19&36&3\\
512111&1 of 1&1&22&15&36&1\\
521111&1 of 1&2&24&15&38&1\\
\bottomrule
\end{tabular}
\caption{Charts that are not empty, out of all charts of the type, and the number of their pieces that are not recognized as empty by the steps of Subsection~\ref{sub:elimination}. The last four columns belong to a piece for which the margin $F+d-b$ is smallest.}\label{tab:six}
\end{table}

\begin{proposition}\label{prop:211122}
No law of type $211122$ has an open orbit in $N_{10}$.
\end{proposition}
\begin{proof}
This type is in Case A with $r=2$ and no $z_i$. The word of degree four is $p_0=[x,u_0]$. The words of degree five are $s_0=[x,p_0]$ and $s_1=[y,p_0]$. The words of degree six are two of the four brackets of $x,y$ with $s_0,s_1$, and at least one of them is a bracket with $x$.
So there are five charts. The program finds that three of them are empty. The others are the chart with $l_0=[x,s_0]$, $l_1=[y,s_0]$ and the chart with
\[ l_0=[x,s_0],\qquad l_1=[x,s_1]. \]
In the first one it solves the Jacobi equations by steps (1) to (3) and finds $[x,s_1]=\frac12l_1$. So $[x,s_0]$ and $[x,s_1]$ are linearly independent, and every law in the first chart lies in the second one too.

In the second chart the steps (1) to (3) solve all Jacobi equations. Write $v,u,p$ for $v_0,u_0,p_0$. The laws of this chart depend on five parameters $\alpha,\beta,\gamma,\delta,\varepsilon\in\C$. They are the laws $\mu_0$ in the following family $\mu_t$:
\begin{gather*}
 [x,y]=v,\quad [x,v]=u,\quad [x,u]=p,\quad [x,p]=s_0,\quad [y,p]=s_1,\quad [x,s_0]=l_0,\quad [x,s_1]=l_1,\\
 [y,v]=\alpha p+\beta s_0+\gamma s_1+\delta l_0+\varepsilon l_1,\qquad [y,u]=\alpha s_0+\beta l_0+(\gamma+t\delta)l_1,\\
 [v,u]=-s_1+\alpha l_0+t\beta l_1,\qquad [v,p]=(t\alpha-1)l_1,\qquad [y,s_0]=(2-t\alpha)l_1,\qquad [x,l_0]=t\,l_1 .
\end{gather*}
All other brackets of basis vectors are zero. The program checks that the Jacobi identity holds for $\mu_t$ as an identity of polynomials in $t,\alpha,\beta,\gamma,\delta,\varepsilon$. In the order $x,y,v,u,p,s_0,s_1,l_0,l_1$ the bracket of two basis vectors is a combination of later ones. So $\mu_t$ is nilpotent.
For $t\ne0$ we have $(\ad x)^6y=t\,l_1\neq0$, so the class of $\mu_t$ is at least seven. The class of $\mu_0$ is six. By Lemma~\ref{lem:edit} the orbit of $\mu_0$ is not open.
\end{proof}

The program \texttt{six.py} uses exact rational arithmetic and no random choices. It checks that the types in this section are all types of class six that are left for $n=9,10,11$ and are different from $(r,1^5)$.

\begin{theorem}\label{thm:six}
Let $n\in\{9,10,11\}$, and let $w$ be a type of class six with $\sum w_i=n$ that is left in Section~\ref{sec:types} and different from $(r,1^5)$. Then no law of type $w$ has an open orbit in $N_n$. These types are the $55$ types of Proposition~\ref{prop:sixempty}, the type $211122$, and
\begin{align*}
n=9:\quad&311121,\ 312111,\ 321111;\\
n=10:\quad&212122,\ 212311,\ 311122,\ 312121,\ 312211,\ 321121,\ 322111,\ 331111,\\
&411121,\ 412111,\ 421111;\\
n=11:\quad&312122,\ 312221,\ 312311,\ 321122,\ 322121,\ 322211,\ 323111,\ 331121,\\
&332111,\ 411122,\ 412121,\ 412211,\ 421121,\ 422111,\ 431111,\ 511121,\\
&512111,\ 521111.
\end{align*}
\end{theorem}
\begin{proof}
This is the content of Propositions~\ref{prop:sixempty}, \ref{prop:sixcount} and~\ref{prop:211122}.
\end{proof}
\section{Class seven and eight}\label{sec:seven}

This section treats the types of class seven in dimensions ten and eleven and of class eight in dimension eleven, except those of the form $(r,1,\dots,1)$. Proposition~\ref{prop:test} leaves $67$ sequences. Five of them are excluded by a count that uses only the type.
For the others we list the associated graded Lie algebras. There are few of them, and they show that $36$ of the sequences are types of no Lie algebra. For each graded algebra in the list we count the laws that degenerate to it.
The computations are done by the program \texttt{seven.py} in exact rational arithmetic.

\subsection{A surjective third differential}\label{sub:s7onto}

We first extend Lemma~\ref{lem:count} to other filtrations. Let $F_1\supseteq F_2\supseteq\dots\supseteq F_c\supseteq F_{c+1}=0$ be subspaces of $F_1=\C^n$, put $F_i=0$ for $i>c$, and define $C^k$ and $d^k_\mu$ by these subspaces as in Section~\ref{sec:tools}.

\begin{lemma}\label{lem:s7filt}
Let $\mu\in C^2$ be a law with an open orbit in $N_n$. Suppose that every $h\in\GL_n(\C)$ with $h\cdot\mu\in C^2$ preserves all $F_i$. Then \eqref{eq:count} holds.
\end{lemma}
\begin{proof}
All laws in $C^2$ are nilpotent. By assumption $T_Y(\mu)$, where $Y$ is the set of laws in $C^2$, has dimension $\dim C^1$. The second paragraph of the proof of Lemma~\ref{lem:count} does not use the type, so it gives $\dim_\mu Y\ge\dim C^2-\dim C^3+\rank d^3_\mu$. Now use Lemma~\ref{lem:orbit}.
\end{proof}

\begin{lemma}\label{lem:s7onto}
Let $\mu\in C^2$ be a law, let $\dim F_1/F_2=2$, and let $x,y$ be a basis of $F_1$ modulo $F_2$. Suppose that
\begin{itemize}
\item[(a)] $F_m=[x,F_{m-1}]+[y,F_{m-1}]$ for all $m\ge3$;
\item[(b)] there is a basis of $\C^n$ that consists of $x$, $y$ and elements of $F_2$ and contains a basis of every $F_i$ with $i\ge2$, such that every set of four basis vectors of total degree at most $c$ contains $x$ and $y$.
\end{itemize}
Here the degree of a basis vector $v$ is the largest $i$ with $v\in F_i$. Then $d^3_\mu\colon C^3\to C^4$ is surjective.
\end{lemma}
\begin{proof}
An element of $C^4$ is given by its values on sets of four basis vectors. Its value on a set of total degree $m$ is in $F_m$, and this is zero for $m>c$. So we have to consider the sets $\{x,y\}\cup A$, where $A=\{a_1,a_2\}$ consists of basis vectors in $F_2$. Let $|A|$ be the sum of their degrees, and let $e\in F_m$ with $m\ge|A|+2$.
By (a) we can write $e=[x,u]+[y,v]$ with $u,v\in F_{m-1}$. Let $\varphi$ be the alternating map with $\varphi(y,a_1,a_2)=u$ and $\varphi(x,a_1,a_2)=-v$ that vanishes on all other sets of three basis vectors. It is in $C^3$.

We compute $d^3_\mu\varphi(x,y,a_1',a_2')$ for a set $A'=\{a_1',a_2'\}$ of basis vectors in $F_2$. The terms in which a bracket is applied to a value of $\varphi$ are
$[x,\varphi(y,a_1',a_2')]-[y,\varphi(x,a_1',a_2')]$ and two terms with values $\varphi(x,y,\cdot)=0$. Together they give $e$ if $A'=A$ with the same order, and $0$ if $A'\ne A$.
In the other terms one argument of $\varphi$ is a bracket of two of the four vectors. If this bracket is $[x,y]$, then the three arguments are in $F_2$, and the term is zero. If it is $[a_1',a_2']$, then $x$ and $y$ are both arguments, and the term is zero.
If it is the bracket of $x$ or $y$ with some $a_i'$, then its degree is larger than that of $a_i'$, so the term can be different from zero only if $|A'|<|A|$.
So $d^3_\mu\varphi$ has the value $e$ on $\{x,y\}\cup A$, and its other values belong to sets $A'$ with $|A'|<|A|$. By induction on $|A|$ every element of $C^4$ is in the image.
\end{proof}

If $d^3_\mu$ is surjective, then its rank is $\dim C^4$. Let $v_j=\dim F_j/F_{j+1}$, $f_j=\dim F_j$, and let $V=\bigoplus V_j$ with $\dim V_j=v_j$. By Proposition~\ref{prop:der} the inequality \eqref{eq:count} fails if
\begin{equation}\label{eq:s7count}
 \sum_{j=1}^c\bigl(\dim(\Lambda^2V)_j-\dim(\Lambda^3V)_j+\dim(\Lambda^4V)_j-v_j\bigr)f_j+n+\max(2,r-1)>0 .
\end{equation}

\begin{proposition}\label{prop:s7five}
No law of type $2122112$, $21112211$, $21221111$, $3111221$ or $3122111$ has an open orbit in $N_{11}$.
\end{proposition}
\begin{proof}
Let first $r=2$. We take $F_i=\ga_i$. The assumption of Lemma~\ref{lem:s7filt} is verified in the proof of Lemma~\ref{lem:count}. Let $x,y$ be generators. For $m\ge3$ we have $\ga_m\subseteq[x,\ga_{m-1}]+[y,\ga_{m-1}]+\ga_{m+1}$, since $[\ga_2,\ga_{m-1}]\subseteq\ga_{m+1}$. We apply this to $m,m+1,\dots$ and obtain (a).
Since $w_2=1$, four basis vectors that do not include both $x$ and $y$ have total degree at least $1+2+3+3=9>c$. So (b) holds. The left side of \eqref{eq:s7count} is $3$, $3$ and $1$ for the three types.

Let now $r=3$. Then $w_2=1$ and $c=7$. The bracket induces an alternating form on $\g/\ga_2$ with values in the line $\ga_2/\ga_3$. It is not zero, and $\dim\g/\ga_2=3$, so its rank is two. Hence $Z=\{v\in\g:[v,\g]\subseteq\ga_3\}$ has codimension two, and $Z=\C z+\ga_2$ for some $z$.
Put $F_1=\g$, $F_2=Z$ and $F_i=\ga_i$ for $i\ge3$. We have $[Z,\g]\subseteq\ga_3$. By induction on $k$ and the Jacobi identity
\[ [Z,\ga_k]\subseteq[[Z,\g],\ga_{k-1}]+[\g,[Z,\ga_{k-1}]]\subseteq\ga_{k+2}\qquad(k\ge2). \]
In particular $[z,\ga_2]\subseteq\ga_4$, so $[F_2,F_2]\subseteq F_4$. Hence $\mu\in C^2$.

Let $h\cdot\mu\in C^2$ and $F_i'=h^{-1}F_i$. Then $[F'_i,F'_j]\subseteq F'_{i+j}$, so $\ga_i\subseteq F_i'$. For $i\ge3$ the dimensions agree, so $F_i'=\ga_i$. Then $[F_2',\g]\subseteq F_3'=\ga_3$, so $F_2'\subseteq Z$, and $F_2'=Z$ since the dimensions agree. So $h$ preserves all $F_i$.

Let $x,y$ be a basis of $\g$ modulo $Z$. For $m\ge3$ we have $[Z,\ga_{m-1}]\subseteq\ga_{m+1}$, hence $\ga_m\subseteq[x,\ga_{m-1}]+[y,\ga_{m-1}]+\ga_{m+1}$, and (a) follows as before. There are two basis vectors of degree two, $z$ and one in $\ga_2$. So four basis vectors that do not include both $x$ and $y$ have total degree at least $1+2+2+3=8>c$, and (b) holds.
We have $(v_j)=(2,2,1,1,2,2,1)$ and $(2,2,2,2,1,1,1)$. The left side of \eqref{eq:s7count} is $1$ and $2$. The five numbers are computed in part 1 of \texttt{seven.py}.
\end{proof}

\subsection{Graded algebras}\label{sub:s7graded}

Let $\g$ be a nilpotent Lie algebra of type $w=(w_1,\dots,w_c)$. The associated graded algebra $\bigoplus\ga_i/\ga_{i+1}$ is generated by its component of degree one, and its components have the dimensions $w_i$. In this section a \emph{graded law} of type $w$ is a Lie algebra $V=V_1\oplus\dots\oplus V_c$ with $[V_i,V_j]\subseteq V_{i+j}$ that is generated by $V_1$ and has $\dim V_i=w_i$.
An isomorphism of graded laws preserves the degrees.

Let $\mathfrak h$ be a graded law of class $c$. Let $U(\mathfrak h)$ be the space of alternating forms $f$ on $\mathfrak h$ with $f(\mathfrak h_i,\mathfrak h_j)=0$ for $i+j\ne c+1$ and
\begin{equation}\label{eq:s7closed}
 f([u,v],w)+f([v,w],u)+f([w,u],v)=0\qquad(u,v,w\in\mathfrak h).
\end{equation}
Let $V$ be a graded law of class $c+1$ with $V/V_{c+1}=\mathfrak h$. For a linear form $\eta$ on $V_{c+1}$ the map $(u,v)\mapsto\eta([u,v]_{c+1})$ is in $U(\mathfrak h)$, where the index denotes the component. This map $V_{c+1}^*\to U(\mathfrak h)$ is injective since $V_{c+1}$ is spanned by brackets.
Conversely, every subspace $W$ of $U(\mathfrak h)$ defines a graded law $\mathfrak h\oplus W^*$. It is generated by degree one: a form $f\in U(\mathfrak h)$ that vanishes on $\mathfrak h_1\times\mathfrak h_c$ is zero by \eqref{eq:s7closed} and induction. So the graded laws of type $(w_1,\dots,w_{c+1})$ over $\mathfrak h$ correspond to the subspaces of $U(\mathfrak h)$ of dimension $w_{c+1}$.
Subspaces that are conjugate under the group $A(\mathfrak h)$ of automorphisms of $\mathfrak h$ of degree zero give isomorphic laws. If $\dim U(\mathfrak h)<w_{c+1}$, there is no such law.

\begin{lemma}\label{lem:s7lines}
Let $\dim U(\mathfrak h)=2$, and let $\Delta$ be the space of derivations of $\mathfrak h$ of degree zero, acting on $U(\mathfrak h)$. If not all elements of $\Delta$ act as scalars, then every line in $U(\mathfrak h)$ is an eigenline of all elements of $\Delta$ or is conjugate to one fixed line that is not such an eigenline.
\end{lemma}
\begin{proof}
The group $A(\mathfrak h)$ is algebraic, and its Lie algebra is $\Delta$. Let $A^\circ$ be its identity component. It acts on the projective line of lines in $U(\mathfrak h)$. The fixed points are the common eigenlines. The orbit of any other point has dimension one, so it is open. Two nonempty open subsets of the projective line meet, so there is only one such orbit.
\end{proof}

The common eigenlines are the common zeros of the binary quadratic forms $p\mapsto\det(p,pM)$, where $M$ runs through the matrices of $\Delta$. In all our cases these zeros are rational.

So we can list graded laws by adding one component after the other. The list starts with the first three or four components. They are found by hand.

\begin{lemma}\label{lem:s7one}
Let $V$ be a graded law of class $c\ge3$ with $w_1=r$ and $w_2=1$. Then $V=\mathfrak h\times\C^{r-2}$, where $\C^{r-2}$ is in degree one and $\mathfrak h$ is a graded law with two generators of type $(2,1,w_3,\dots,w_c)$. We have $w_3\le2$. The generators $x,y$ of $\mathfrak h$ can be chosen such that, with $a=[x,y]$,
\begin{itemize}
\item[(L)] $[x,a]\ne0$ and $[y,a]=0$, if $w_3=1$;
\item[(P)] $[x,a],[y,a]$ are a basis of $V_3$, $[x,[x,a]]\ne0$, and $[x,[y,a]]=[y,[x,a]]=[y,[y,a]]=0$, or
\item[(Q)] $[x,a],[y,a]$ are a basis of $V_3$, $[x,[y,a]]=[y,[x,a]]\ne0$, and $[x,[x,a]]=[y,[y,a]]=0$, if $w_3=2$ and $w_4=1$.
\end{itemize}
\end{lemma}
\begin{proof}
Let $\omega$ be the alternating form on $V_1$ given by the bracket with values in the line $V_2$. Suppose that its rank is at least four, and let $0\ne v\in V_1$. The space $v^\perp$ has codimension at most one, and the restriction of $\omega$ to it has rank at least two. So there are $u,u'\in v^\perp$ for which $[u,u']$ spans $V_2$. Then $[v,[u,u']]=[[v,u],u']+[u,[v,u']]=0$.
So $V_3=[V_1,V_2]=0$, a contradiction. Hence the rank is two. Let $R$ be the radical of $\omega$ in $V_1$. It commutes with $V_1$. Since $V_1$ generates $V$, it is central. Its dimension is $r-2$, and a complement of $R$ in $V_1$ generates $\mathfrak h$.

Now $V_3$ is spanned by $[x,a]$ and $[y,a]$, so $w_3\le2$. If $w_3=1$, then $v\mapsto[v,a]$ is a nonzero linear map on $\mathfrak h_1$ with values in a line, and we choose $y$ in its kernel. Let $w_3=2$ and $w_4=1$. By the Jacobi identity $[u,[v,a]]-[v,[u,a]]=[[u,v],a]=0$ for $u,v\in\mathfrak h_1$.
So $(u,v)\mapsto[u,[v,a]]$ is a symmetric bilinear form on $\mathfrak h_1$ with values in the line $V_4$. It is not zero. In a suitable basis the corresponding quadratic form is the square of a linear form or the product of two independent ones. A change of basis of $\mathfrak h_1$ multiplies $a$ by a number. So we get (P) or (Q).
\end{proof}

\begin{lemma}\label{lem:s7two}
Let $V$ be a graded law with $w_1=r\in\{3,4\}$, $w_2=2$, $w_3=1$ and $w_4\ge1$. Then $V_1$ has a basis $x,y,z$ (if $r=3$) or $x,y,z,j$ (if $r=4$) such that $a=[x,y]$ and a vector $b$ are a basis of $V_2$, $[x,a]\ne0$, all other brackets of $x,y,z,j$ with $a$ and $b$ are zero, and the nonzero brackets of basis vectors of $V_1$ are $[x,y]=a$ and
\begin{itemize}
\item[(X)] $[x,z]=b$, or \quad \textup{(Y)} $[y,z]=b$, or
\item[(Z)] $[z,j]=b$, or \quad \textup{(XY)} $[x,z]=[y,j]=b$,
\end{itemize}
where \textup{(Z)} and \textup{(XY)} occur only for $r=4$.
\end{lemma}
\begin{proof}
Let $V_3=\C c$. We choose a linear form on $V_4$ whose composition with the bracket $V_1\times V_3\to V_4$ is not zero. Passing to a quotient we may assume $V_4=\C d$ and $[v,c]=\lambda(v)d$ with a linear form $\lambda\ne0$. Let $K=\{b\in V_2:[V_1,b]=0\}$. Then $\dim K\le1$.

Suppose that $K=0$. Let $a,b$ be a basis of $V_2$. Write $[v,a]=p(v)c$, $[v,b]=q(v)c$, $[u,v]=\alpha(u,v)a+\beta(u,v)b$ and $[a,b]=sd$. The linear forms $p,q$ are linearly independent, and so are the alternating forms $\alpha,\beta$.
The Jacobi identity for $u,v\in V_1$ and $a$ reads $[[u,v],a]=[u,[v,a]]-[v,[u,a]]$, that is, $-s\beta=\lambda\wedge p$. For $u,v$ and $b$ it reads $s\alpha=\lambda\wedge q$. If $s=0$, then $\lambda$ is a multiple of $p$ and of $q$, which is impossible.
So $s\ne0$. The Jacobi identity on $V_1$ gives $\alpha\wedge p+\beta\wedge q=0$. We multiply by $s$ and get $0=\lambda\wedge q\wedge p-\lambda\wedge p\wedge q=-2\,\lambda\wedge p\wedge q$. So $\lambda$ is in the span of $p$ and $q$. Then $\lambda\wedge p$ and $\lambda\wedge q$ are both multiples of $p\wedge q$, and $\alpha,\beta$ are linearly dependent, a contradiction.

So $K=\C b$. This is a central ideal of $V$. The quotient $V/K$ has the type $(r,1,1,w_4,\dots)$. By Lemma~\ref{lem:s7one} there is a subspace $R\subset V_1$ of dimension $r-2$ that is central in $V/K$, and there are $x,y$ that span a complement of $R$ with $[x,[x,y]]\ne0$ and $[y,[x,y]]=0$.
Since $K$ is zero in degree three, $[R,V_2]=0$. We put $a=[x,y]$. It is not in $K$. So $a,b$ are a basis of $V_2$, and only $[x,a]$ is different from zero among the brackets of $V_1$ and $V_2$. We have $[V_1,R]\subseteq K$.

Suppose first that $[R,R]\ne0$. Then $r=4$, and $R$ has a basis $z,j$ with $[z,j]=b$. We add elements of $R$ to $x$ and $y$ such that $[x,R]=[y,R]=0$. The new element $[x,y]$ is the old one plus a multiple of $b$. We take it as the new $a$, and the brackets of $V_1$ with $a$ do not change their form. This is case (Z).

Let now $[R,R]=0$. For $z\in R$ write $[x,z]=\theta_1(z)b$ and $[y,z]=\theta_2(z)b$. The map $\theta=(\theta_1,\theta_2)\colon R\to\C^2$ is not zero, since $b$ is a combination of brackets of $V_1$. If its rank is two, then $r=4$, and the basis $z,j$ of $R$ with $\theta(z)=(1,0)$ and $\theta(j)=(0,1)$ gives case (XY).
If its rank is one, let $j$ span the kernel if $r=4$, and let $\theta(z)\ne0$. If $\theta_2(z)=0$, we scale $z$ and have case (X). If $\theta_2(z)\ne0$, we subtract a multiple of $y$ from $x$ and get $[x,z]=0$. This does not change $[x,y]$ and $[x,a]$. We scale $z$ and have case (Y).
\end{proof}

\begin{lemma}\label{lem:s7three}
Let $V$ be a graded law with $w_1=w_2=3$, $w_3=1$ and $w_4\ge1$. Then $V_1$ has a basis $x,y,z$ with one of the following properties. We put $a=[x,y]$, $b=[x,z]$, $d=[y,z]$ and $V_3=\C c$.
\begin{itemize}
\item[(N)] $[x,a]=c$, and all other brackets of $x,y,z$ with $a,b,d$ are zero.
\item[(S)] $[x,d]=-2c$, $[y,b]=-c$, $[z,a]=c$, and all other brackets of $x,y,z$ with $a,b,d$ are zero.
\end{itemize}
\end{lemma}
\begin{proof}
As before we may assume $V_4=\C e$ and $[v,c]=\lambda(v)e$ with $\lambda\ne0$. Since $w_2=3$, we identify $V_2$ with $\Lambda^2V_1$. Write $[v,\omega]=B(v,\omega)c$ for $v\in V_1$, $\omega\in V_2$. For $u,v\in V_1$ and $\omega=u\wedge v$ we have
$0=[[u,v],\omega]=[u,[v,\omega]]-[v,[u,\omega]]$, hence
\[ B(v,u\wedge v)\lambda(u)=B(u,u\wedge v)\lambda(v). \]
Let $x$ be a vector with $\lambda(x)=1$, and let $v,k\in\ker\lambda$. For $u=x+k$ we get $B(v,(x+k)\wedge v)=0$. So $B(v,x\wedge v)=0$ and $B(v,k\wedge v)=0$ for all $v,k\in\ker\lambda$. Let $y,z$ be a basis of $\ker\lambda$.
The second equation gives $B(y,d)=B(z,d)=0$. The first one gives $B(y,a)=B(z,b)=0$ and $B(y,b)+B(z,a)=0$. Let $p=B(z,a)$, so $B(y,b)=-p$. The Jacobi identity for $x,y,z$ is $B(x,d)-B(y,b)+B(z,a)=0$, so $B(x,d)=-2p$. Only $B(x,a)$ and $B(x,b)$ are still free.

Let $p\ne0$. If we replace $x$ by $x+\kappa z$, then $B(x,a)$ becomes $B(x+\kappa z,(x+\kappa z)\wedge y)=B(x,a)-\kappa B(x,d)+\kappa B(z,a)=B(x,a)+3\kappa p$, since $z\wedge y=-d$ and $B(z,d)=0$. And $B(x,b)$ becomes $B(x,b)+\kappa B(z,b)=B(x,b)$.
If we replace $x$ by $x+\kappa y$, then $B(x,b)$ becomes $B(x,b)+\kappa B(x,d)+\kappa B(y,b)=B(x,b)-3\kappa p$, and $B(x,a)$ does not change. So we can make both zero. The other values keep their form, and after scaling $c$ we have (S).
Let $p=0$. Then $v\mapsto B(x,x\wedge v)$ is a linear form on $\ker\lambda$. It is not zero since $V_3\ne0$. We choose $y,z$ such that it is $1$ on $y$ and $0$ on $z$, and have (N).
\end{proof}

\begin{lemma}\label{lem:s7four}
Let $V$ be a graded law of type $(3,2,2,1,\dots)$. Then $V_1$ has a basis $x,y,z$ with $[y,z]=0$ such that $a=[x,y]$ and $b=[x,z]$ are a basis of $V_2$ and the following holds. There is a basis $c,d$ of $V_3$ such that the nonzero brackets of $x,y,z$ with $a,b$ are those in one of the lines
\begin{align*}
(0)\quad&[x,a]=c,\ [x,b]=d;\\
(1a)\quad&[x,a]=c,\ [y,a]=[z,b]=d;&(1b)\quad&[x,a]=c,\ [z,b]=d;\\
(1c)\quad&[x,a]=c,\ [y,b]=[z,a]=d;&(1d)\quad&[x,a]=c,\ [y,a]=d;\\
(1e)\quad&[x,a]=c,\ [y,a]=[x,b]=d;\\
(2a_{st})\quad&[y,a]=c,\ [z,a]=[y,b]=d,\ [x,b]=sc+td;\\
(2b_{st})\quad&[y,a]=c,\ [z,b]=d,\ [x,b]=sc,\ [x,a]=td
\end{align*}
with $s,t\in\{0,1\}$. In the cases $(0)$, $(1d)$ and $(1e)$ the basis can be chosen such that, with a basis $e$ of $V_4$, the brackets of $x,y,z$ with $c,d$ that are not zero are
\begin{align*}
(0)\quad&[x,c]=e\ \text{ or }\ [y,d]=-[z,c]=e;\\
(1d)\quad&[x,c]=e\ \text{ or }\ [y,c]=[x,d]=e\ \text{ or }\ [y,d]=e\ \text{ or }\ [x,c]=[y,d]=e;\\
(1e)\quad&[x,c]=e\ \text{ or }\ [y,c]=[x,d]=e\ \text{ or }\ [y,d]=-[z,c]=e.
\end{align*}
\end{lemma}
\begin{proof}
The kernel of $\Lambda^2V_1\to V_2$ is a line. Every element of $\Lambda^2\C^3$ is decomposable, so there is a plane $R=\langle y,z\rangle\subset V_1$ with $[y,z]=0$. Let $x\notin R$. Then $v\mapsto[x,v]$ is an isomorphism $R\to V_2$, and it maps $y,z$ to $a,b$. Let $P\cong V_3^*$ be the space of bilinear forms $\varphi$ on $V_1\times V_2$ obtained from linear forms on $V_3$.
The Jacobi identity for $x,y,z$ is $\varphi(z,a)=\varphi(y,b)$. So $\varphi$ is given by the linear form $l(v)=\varphi(x,[x,v])$ on $R$ and the symmetric bilinear form $q(u,v)=\varphi(u,[x,v])$ on $R$. We write $\varphi=(l;q)$.
We may replace $x$ by $x+u$ with $u\in R$. This does not change $a,b$ and $q$, and it replaces $l$ by $l+q(u,\cdot)$. We may change the basis of $R$, and we may scale $x$. We write $y^*,z^*$ for the basis of $R^*$ dual to $y,z$. The quadratic form of $q$ is a quadratic form in $y^*,z^*$. Let $\bar P$ be the space of all $q$ with $(l;q)\in P$.

\emph{Case $\bar P=0$.} Then $P$ consists of all $(l;0)$. This is $(0)$.

\emph{Case $\dim\bar P=1$.} Then $P$ contains an element $(l_1;0)$ with $l_1\ne0$, and we choose $y,z$ such that $l_1=y^*$. This choice remains valid if we scale $y,z$ or replace $y$ by $y+\kappa z$. Let $(l_2;q)$ be a second basis element of $P$. We may change $l_2$ by multiples of $y^*$, so only $l_2(z)$ matters.
If $q(z,\cdot)\ne0$, we choose $u$ with $q(u,z)=-l_2(z)$, and get $l_2=0$. If $q(z,z)\ne0$, we replace $y$ by $y+\kappa z$ and get $q(y,z)=0$. After scaling this is $(1a)$ or $(1b)$. If $q(z,z)=0$ and $q(y,z)\ne0$, then in the same way we get $q(y,y)=0$, and this is $(1c)$.
If $q(z,\cdot)=0$, then $q$ is a multiple of $(y^*)^2$. Depending on $l_2(z)$ we have $(1d)$ or, after scaling $z$, $(1e)$.

\emph{Case $\dim\bar P=2$.} Then $\bar P$ is the annihilator of a line in the space $S^2R$. This line is spanned by a square $v^2$ or by a product $vv'$ of linearly independent vectors. In the first case we take $z=v$. Then $\bar P$ consists of the forms $q$ with $q(z,z)=0$, and it is spanned by $(y^*)^2$ and $y^*z^*$.
In the second case we take $y=v$, $z=v'$. Then $\bar P$ consists of the forms $q$ with $q(y,z)=0$, and it is spanned by $(y^*)^2$ and $(z^*)^2$.

In the first case let $c,d$ be the basis of $V_3$ for which the dual basis is $(l_1;q_1),(l_2;q_2)$ with $q_1(y,y)=1$, $q_2(y,z)=1$ and all other values of $q_1,q_2$ equal to zero. For $u=u_1y+u_2z$ we have $q_1(u,\cdot)=u_1y^*$ and $q_2(u,\cdot)=u_2y^*+u_1z^*$. So we can choose $u$ with $l_1(y)=l_2(y)=0$. Put $s=l_1(z)$ and $t=l_2(z)$. This is $(2a_{st})$ with complex numbers $s,t$.
We replace $x,y,z$ by $\xi x,\eta y,\zeta z$. Then $s$ is multiplied by $\xi\zeta\eta^{-2}$ and $t$ by $\xi\eta^{-1}$. So we can make each of $s,t$ equal to $0$ or $1$.
In the second case we take $q_1(y,y)=1$, $q_2(z,z)=1$ and all other values zero. Then $q_1(u,\cdot)=u_1y^*$ and $q_2(u,\cdot)=u_2z^*$. We can choose $u$ with $l_1(y)=l_2(z)=0$. Put $s=l_1(z)$ and $t=l_2(y)$. This is $(2b_{st})$. Scaling multiplies $s$ by $\xi\zeta\eta^{-2}$ and $t$ by $\xi\eta\zeta^{-2}$, so again we can take $s,t\in\{0,1\}$.

It remains to choose the bracket $V_1\times V_3\to V_4$ in three cases. Let $\mathfrak h=V/\bigoplus_{i\ge4}V_i$. The solution of the linear equations \eqref{eq:s7closed} shows that in these cases $\dim U(\mathfrak h)=3$, and that an element $f$ of $U(\mathfrak h)$ has the following values on $V_1\times V_3$ with three parameters $p_1,p_2,p_3$:
\begin{align*}
(0)\quad&f(x,c)=p_1,\ f(x,d)=p_2,\ f(y,d)=-f(z,c)=p_3;\\
(1d)\quad&f(x,c)=p_1,\ f(x,d)=f(y,c)=p_2,\ f(y,d)=p_3;\\
(1e)\quad&f(x,c)=p_1,\ f(x,d)=f(y,c)=p_2,\ f(y,d)=-f(z,c)=p_3.
\end{align*}
All other values on basis vectors are zero. In each case we change $x$ to $x'=x+\kappa y+\kappa'z$ and keep $y,z$. Then $a,b$ do not change.

In case $(0)$ also $c$ and $d$ do not change, and $p_1,p_2$ become $p_1-\kappa'p_3$ and $p_2+\kappa p_3$. So for $p_3\ne0$ we reach $(0,0,1)$ up to a factor. If $p_3=0$, a change of basis of $R$ gives $(1,0,0)$.

In case $(1d)$ we take $\kappa'=0$. Then $c$ becomes $c+\kappa d$ and $d$ does not change. So $p_3$ is fixed, $p_2$ becomes $p_2+\kappa p_3$, and $p_1$ becomes $p_1+2\kappa p_2+\kappa^2p_3$. If $p_3\ne0$, we reach $p_2=0$, and by scaling $x$ and $y$ we reach $(0,0,1)$ or $(1,0,1)$ up to a factor. If $p_3=0$ and $p_2\ne0$, we reach $(0,1,0)$. Otherwise we have $(1,0,0)$.

In case $(1e)$ again $c$ becomes $c+\kappa d$, and $d$ does not change since $[y,b]=[z,b]=0$. Then $p_2$ becomes $p_2+\kappa p_3$, and $p_1$ becomes $p_1+2\kappa p_2+\kappa^2p_3-\kappa'p_3$. If $p_3\ne0$, we reach $(0,0,1)$. If $p_3=0$, we reach $(0,1,0)$ or $(1,0,0)$ as before.
\end{proof}

\subsection{The list}\label{sub:s7list}
Let $w$ be one of the $62$ types that are not in Proposition~\ref{prop:s7five}. Every graded law of type $w$ has one of the beginnings in Lemmas~\ref{lem:s7one}, \ref{lem:s7two}, \ref{lem:s7three} and \ref{lem:s7four}. In the case $w_2=1$ we continue with the factor $\mathfrak h$ of Lemma~\ref{lem:s7one}. The program then adds the components one by one.
In each step it computes $U(\mathfrak h)$. Let $k$ be the next number in $w$. If $\dim U(\mathfrak h)<k$, this branch ends. If $\dim U(\mathfrak h)=k$, there is exactly one continuation. In all other cases that occur we have $\dim U(\mathfrak h)=2$ and $k=1$. The program asserts this.
It then computes the derivations of degree zero and takes the representatives of Lemma~\ref{lem:s7lines}.

It remains to treat the steps in which all derivations of degree zero act on $U(\mathfrak h)$ as scalars. Let $u_1,u_2$ be a basis of $U(\mathfrak h)$. We then consider the line spanned by $u_1+\tau u_2$ for all $\tau\in\C$ at once, and the line spanned by $u_2$. This happens four times.
\begin{itemize}
\item For $3221111$ the step from $V_4$ to $V_5$ has this property for two laws: for $(1d)$ with $[x,c]=[y,d]=e$, and for $(2a_{01})$ with $[y,c]=e$. In both cases the extension by $u_1+\tau u_2$ has $U=0$ for every $\tau$, so it does not continue to class seven.
The program proves this by elimination over $\mathbb Q[\tau]$ in which only nonzero constants are used as pivots. Either no unknown is left, or one unknown is left and the greatest common divisor of its coefficients is $1$.
\item For $3211211$ and for $3221111$ the last step has this property once. Here the family of laws is kept in the list, and it is treated in Section~\ref{sub:s7laws} for all $\tau$.
\end{itemize}

\begin{proposition}\label{prop:s7void}
The following $36$ sequences are types of no Lie algebra:
\begin{align*}
&2111122,\ 2112112,\ 2112121,\ 2121121,\ 3111121,\ 3112111,\ 2111123,\ 2111231,\\
&2112122,\ 2121122,\ 3111113,\ 3111122,\ 3111131,\ 3111311,\ 3112112,\ 3112121,\\
&3112211,\ 3113111,\ 3121121,\ 3131111,\ 3211121,\ 3212111,\ 4111121,\ 4112111,\\
&21111212,\ 21111221,\ 21112112,\ 21121112,\ 21121121,\ 21121211,\ 21122111,\ 21211112,\\
&21211211,\ 31111112,\ 31111211,\ 31121111.
\end{align*}
\end{proposition}
\begin{proof}
For these sequences every branch ends before the last component is reached. For each branch the program prints the type at which it ends and the dimension of $U$. For $3131111$ there is no beginning, since $w_3\le2$ by Lemma~\ref{lem:s7one}.
\end{proof}

For example, in case (L) of Lemma~\ref{lem:s7one} the space $U$ of the algebra of type $211$ is a line. So $w_2=w_3=1$ implies $w_4\le1$, and this excludes all sequences that begin with $r112$ or $r113$.

\subsection{Laws with a given graded algebra}\label{sub:s7laws}

Let $V$ be a graded law of type $w$ with $r=w_1$. We write $[\,,]_0$ for its bracket and $F_i=\bigoplus_{j\ge i}V_j$. We choose a basis $e_1,\dots,e_n$ of homogeneous vectors such that $e_1,\dots,e_r$ are in $V_1$ and every $e_k$ of degree at least two is equal to $[e_s,e_j]_0$ for a pair $(s,j)$ with $s\le r<k$ and $\deg e_j=\deg e_k-1$.
We fix such a pair for every $k>r$ and call it the \emph{word} of $e_k$. Let $L(V)$ be the set of laws $\mu$ on the vector space $V$ with
\[ \mu(e_i,e_j)-[e_i,e_j]_0\in F_{\deg e_i+\deg e_j+1}\ \text{ for all }i,j,\qquad \mu(e_s,e_j)=e_k\ \text{ for the word $(s,j)$ of $e_k$.} \]

\begin{lemma}\label{lem:s7norm}
\begin{itemize}
\item[(a)] Every nilpotent Lie algebra whose associated graded algebra is isomorphic to $V$ is isomorphic to a law in $L(V)$.
\item[(b)] Let $\mu\in L(V)$ and let $a$ be the dimension of the space of derivations of $V$ of degree zero. Then $\dim T_{L(V)}(\mu)\le a+r(n-r)$.
\item[(c)] If $\mu\in L(V)$ and $\dim_\mu L(V)\ge D$ with
\[ D+n+\max(2,r-1)>a+r(n-r), \]
then the orbit of $\mu$ is not open in $N_n$.
\end{itemize}
\end{lemma}
\begin{proof}
(a) Let $\g$ be such an algebra. We identify $\bigoplus\ga_i/\ga_{i+1}$ with $V$. We choose elements $e_1',\dots,e_r'$ of $\g$ that represent $e_1,\dots,e_r$, and define $e_k'=[e_s',e_j']$ for the word $(s,j)$ of $e_k$, in the order of the degrees. Then $e_k'$ is in $\ga_{\deg e_k}$ and represents $e_k$. So the $e_k'$ are a basis of $\g$, and in this basis the law of $\g$ is in $L(V)$.

(b) For $\mu\in L(V)$ the words show that $F_i=\mu(F_1,F_{i-1})+F_{i+1}$ for $i\ge2$. Hence the lower central series of $\mu$ is $(F_i)$, and its associated graded algebra is $V$. Let $h\cdot\mu=\mu'\in L(V)$ and $g=h^{-1}$. Then $g(\mu'(u,v))=\mu(gu,gv)$. So $g$ is an isomorphism from $\mu'$ to $\mu$. It preserves all $F_i$, and it induces an automorphism $\bar g$ of $V$ of degree zero.
For the word $(s,j)$ of $e_k$ we have $ge_k=\mu(ge_s,ge_j)$. So $g$ is determined by $ge_1,\dots,ge_r$. The classes of these vectors modulo $F_2$ are given by $\bar g$, and the group of automorphisms of $V$ of degree zero has dimension $a$. The components in $F_2$ depend on at most $r(n-r)$ parameters. This proves (b).

(c) The set $L(V)$ is closed in $N_n$. If the orbit of $\mu$ is open, then Lemma~\ref{lem:orbit}, part (b) and Proposition~\ref{prop:der} give $D+n+\max(2,r-1)\le a+r(n-r)$.
\end{proof}

It remains to find $D$. The elements of $L(V)$ have the structure constants $c_{ij}^k$ with $i<j$, where $(i,j)$ is not a word and $\deg e_k>\deg e_i+\deg e_j$. We call them unknowns, and we call $\deg e_k-\deg e_i-\deg e_j\ge1$ the weight of $c_{ij}^k$. Then $L(V)$ is the zero set of the coefficients of the Jacobi sums in the affine space of the unknowns.
Each coefficient is a weighted homogeneous polynomial without constant term, since $[\,,]_0$ satisfies the Jacobi identity.

\emph{The algorithm.} We go through the weights $m=1,2,\dots$. Let the unknowns of smaller weight that were eliminated be replaced by their expressions. We bring the equations of weight $m$ into reduced echelon form as linear combinations of monomials, where the monomials that consist of one unknown come first. An unknown of weight $m$ does not occur in a product of weight $m$.
So each row whose pivot is an unknown expresses this unknown by a polynomial in other unknowns that are not eliminated. We eliminate it. Each other row is an equation between products of unknowns. We keep it only if it is not in the ideal generated by the equations that we kept before. This is a question of linear algebra in the space of polynomials of weight $m$.
At the end $L(V)$ is isomorphic to the zero set of $k$ polynomials in an affine space of dimension $N$, where $N$ is the number of unknowns that were not eliminated.

In some cases we improve this number. If $u$ is an unknown of weight one and $u^2$ is a linear combination of the equations of weight two, then $u=0$ on the zero set. We set such unknowns equal to zero in all equations, reduce the number of equations as before, and repeat this as long as possible. This changes $N$ and $k$, but not the zero set.

By the height theorem $\dim_\mu L(V)\ge D=N-k$ at \emph{every} point $\mu$ of $L(V)$. So this is a statement about all laws with the associated graded algebra $V$, not only about general ones. No point of $L(V)$ is chosen in the computation.

For the two families of graded laws $V_\tau$ we treat $\tau$ as a parameter. Let $e$ be the basis vector of the component of degree six. In both cases we choose the basis $u_1,u_2$ of $U(\mathfrak h)$ with $u_1(x,e)=u_2(y,e)=1$ and $u_1(y,e)=u_2(x,e)=0$. Another choice can change the numbers $D$ in Table~\ref{tab:s7}. The word of the last basis vector is a pair on which $u_1$ is $1$ and $u_2$ is $0$. We eliminate an unknown only if its coefficient in the equation is a nonzero constant and the equation does not contain this unknown in another term. All remaining equations are counted. So the number $D$ is valid for every $\tau$.
A derivation of $V_\tau$ of degree zero is determined by its restriction to degree one, so it is determined by the induced derivation of the quotient by the last component. Hence we can take for $a$ the dimension of the space of derivations of degree zero of this quotient.

\begin{proposition}\label{prop:s7table}
No law whose type is in Table~\ref{tab:s7} has an open orbit in $N_n$.
\end{proposition}
\begin{proof}
For every graded law in the list the program computes $a$ and $D$. Table~\ref{tab:s7} shows the results. Let $b_0=r(n-r)-n-\max(2,r-1)$. In each case $D>a+b_0$. The smallest value of $D-a-b_0$ is in the last column. By Lemma~\ref{lem:s7norm}(a) and (c) this proves the claim.
\end{proof}

\begin{table}[p]
\centering\footnotesize
\begin{tabular}{@{}lrrp{0.56\textwidth}r@{}}
\toprule
type&laws&$b_0$&$(a,D)$&min\\
\midrule
2111212&$2$&$4$&\raggedright $(3,8)$, $(2,8)$&$1$\\
2121112&$1$&$4$&\raggedright $(3,9)$&$2$\\
3111112&$1$&$9$&\raggedright $(6,16)$&$1$\\
3111211&$5$&$9$&\raggedright $(6,16)$, $(5,16)$, $(5,15)^{2}$, $(4,15)$&$1$\\
3121111&$2$&$9$&\raggedright $(6,18)$, $(5,17)$&$3$\\
3211111&$5$&$9$&\raggedright $(6,17)$, $(5,17)$, $(5,15)^{2}$, $(4,15)$&$1$\\
2121212&$3$&$5$&\raggedright $(3,11)$, $(2,10)^{2}$&$3$\\
3111212&$2$&$11$&\raggedright $(6,19)$, $(5,18)$&$2$\\
3121112&$1$&$11$&\raggedright $(6,22)$&$5$\\
3121211&$8$&$11$&\raggedright $(6,21)$, $(5,20)^{3}$, $(5,19)^{2}$, $(4,20)$, $(4,18)$&$3$\\
3211112&$2$&$11$&\raggedright $(6,20)$, $(5,20)$&$3$\\
3211211&$13$&$11$&\raggedright $(6,21)$, $(5,20)$, $(5,19)^{2}$, $(5,18)^{4}$, $(4,19)$, $(4,18)^{4}$&$2$\\
3221111&$36$&$11$&\raggedright $(6,20)$, $(6,19)$, $(5,20)$, $(5,19)$, $(5,18)^{2}$, $(5,17)$, $(4,19)^{3}$, $(4,18)^{3}$, $(4,17)^{3}$, $(3,19)$, $(3,18)^{3}$, $(3,17)^{2}$, $(3,16)^{5}$, $(2,18)^{2}$, $(2,16)^{5}$, $(1,16)^{2}$&$1$\\
3311111&$2$&$11$&\raggedright $(6,20)$, $(5,17)$&$1$\\
4111112&$1$&$14$&\raggedright $(11,27)$&$2$\\
4111211&$5$&$14$&\raggedright $(11,28)$, $(10,27)$, $(10,25)^{2}$, $(9,25)$&$1$\\
4121111&$2$&$14$&\raggedright $(11,29)$, $(10,28)$&$4$\\
4211111&$9$&$14$&\raggedright $(10,25)$, $(9,26)$, $(9,25)$, $(9,24)$, $(8,25)$, $(8,24)$, $(7,24)^{2}$, $(6,23)$&$1$\\
21111122&$1$&$5$&\raggedright $(3,9)$&$1$\\
21112121&$3$&$5$&\raggedright $(3,10)$, $(2,10)^{2}$&$2$\\
21211121&$2$&$5$&\raggedright $(3,11)$, $(2,10)$&$3$\\
21212111&$1$&$5$&\raggedright $(3,12)$&$4$\\
31111121&$2$&$11$&\raggedright $(6,19)$, $(5,18)$&$2$\\
31112111&$1$&$11$&\raggedright $(6,20)$&$3$\\
31211111&$1$&$11$&\raggedright $(6,21)$&$4$\\
32111111&$2$&$11$&\raggedright $(6,18)$, $(5,20)$&$1$\\
\bottomrule
\end{tabular}
\caption{The graded laws of class seven and eight. An exponent is the number of graded laws with the same pair $(a,D)$. A family with the parameter $\tau$ is counted once.}\label{tab:s7}
\end{table}

The program contains two controls. First, $N$ before the last reduction is compared with the dimension of the space of cocycles of $V$ that raise the degree, which is computed separately: the number $N$ plus $\sum_{k>r}\dim F_{\deg e_k+1}$ has to be this dimension.
Second, the same count is made for the type $21111$ in dimension six. The laws of maximal class are an open subset of $N_6$, and there are finitely many isomorphism classes, so one of them has an open orbit. The two graded laws give $D+n+2-a-r(n-r)=-1$ and $0$. So the count does not exclude an open orbit there, as it should be.

\begin{theorem}\label{thm:seven}
Let $\g$ be a nilpotent Lie algebra of dimension ten and class seven, or of dimension eleven and class seven or eight. Suppose that the type of $\g$ is not $(r,1,\dots,1)$. Then the orbit of $\g$ is not open in $N_n$.
\end{theorem}
\begin{proof}
If $S(w)>0$ for the type $w$ of $\g$, this is Proposition~\ref{prop:test}. Lemma~\ref{lem:abelian} does not apply in class seven and eight. The other types are the following $67$ sequences, which are listed by \texttt{division.py}.
\begin{itemize}
\item Proposition~\ref{prop:s7five}: $2122112$, $21112211$, $21221111$, $3111221$, $3122111$.
\item Proposition~\ref{prop:s7table}: $2111212$, $2121112$, $3111112$, $3111211$, $3121111$, $3211111$, $2121212$, $3111212$, $3121112$, $3121211$, $3211112$, $3211211$, $3221111$, $3311111$, $4111112$, $4111211$, $4121111$, $4211111$, $21111122$, $21112121$, $21211121$, $21212111$, $31111121$, $31112111$, $31211111$, $32111111$.
\item Proposition~\ref{prop:s7void}: the $36$ sequences listed there, which are types of no Lie algebra.\qedhere
\end{itemize}
\end{proof}
\section{Proof of the main theorem}\label{sec:final}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $8\le n\le11$, and let $\g$ be a nilpotent Lie algebra of dimension $n$, class $c$ and type $w$. We have $c\le n-1$. If $S(w)>0$, then the orbit of $\g$ is not open by Proposition~\ref{prop:test}. Let $S(w)\le0$.
\begin{itemize}
\item $c\le3$: The derived ideal is abelian by Lemma~\ref{lem:abelian}, and we use Theorem~\ref{thm:metabelian}.
\item $c=4$: This is Theorem~\ref{thm:four}.
\item $c\ge5$ and $w=(r,1,\dots,1)$: Here $r=n-c+1$. For $r=2$ and $r=3$ we have $c=n-1$ and $c=n-2$, and for $r\ge4$ we use part (3) of Theorem~\ref{thm:lines}. Parts (1) and (2) of the same theorem treat $r=2$ and $r=3$.
\item $c=n-2$ and $w$ is not of this form: This is part (2) of Theorem~\ref{thm:lines}. It includes class six for $n=8$, class seven for $n=9$, class eight for $n=10$ and class nine for $n=11$.
\item $c=5$, and $w$ is not of this form: This is Theorem~\ref{thm:s5five}.
\item $c=6$ and $n\ge9$, and $w$ is not of this form: This is Theorem~\ref{thm:six}.
\item $c=7$ and $n\ge10$, or $c=8$ and $n=11$, and $w$ is not of this form: This is Theorem~\ref{thm:seven}.
\end{itemize}
If $c=n-1$, then $w=(2,1,\dots,1)$. So these are all cases.
\end{proof}

\section*{Availability and use of AI}
\emph{Availability.} The programs are in the folder \href{https://github.com/paglijoh-code/gap-algebras-three-forms/tree/main/papers/small-dims/ancillary}{\texttt{papers/small-dims/ancillary}} of \url{https://github.com/paglijoh-code/gap-algebras-three-forms}. The command \texttt{sh run.sh} runs all of them in about a minute. They need Python 3, and \texttt{five.py} needs the package python-flint. The proof of Theorem~\ref{thm:main} depends on \texttt{division.py}, \texttt{four.py}, \texttt{lines.py}, \texttt{five.py}, \texttt{six.py} and \texttt{seven.py}.

\emph{Use of AI.} The results were discovered with AI research tools directed by the author. The text of this paper was written mainly by AI tools. AI systems also searched the literature and checked the proofs.
All of this was internal review by AI. It was not outside review.

\emph{Reading.} The author has read the abstract and the introduction, and relies on checks by AI systems for the rest. No person has checked the proofs line by line. There has been no peer review by a journal.

\emph{Formal proof.} The results of this paper have not been formalized.

\end{document}